\documentclass{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[cal=euler]{mathalpha}
\usepackage{cochineal}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{xcolor}

\newcommand{\akshay}[1]{\textcolor{red}{[#1]}}
\newcommand{\vac}[1]{\textcolor{blue}{[#1]}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{assumption}[theorem]{Assumption}

\newcommand{\R}{\mathbb{R}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\proj}{\Pi}

\makeatletter
\def\bvapx@title{}
\AtBeginDocument{\providecommand{\phantomsection}{}}
\let\bvapx@maketitle\maketitle
\def\maketitle{\global\let\bvapx@title\@title\bvapx@maketitle}
\newcommand{\appendixtitle}{%
  \clearpage
  \suppressfloats[t]%
  \phantomsection
  \begin{center}
    {\LARGE\bfseries Appendices\ifx\bvapx@title\@empty\else\space to ``\bvapx@title''\fi\par}%
  \end{center}
  \vspace{1.5\baselineskip}%
}
\makeatother

\title{How much evidence does it take to stop SGD? Exact accounting for anytime-valid stopping rules}
\author{Akshay Balsubramani \\ {\small \texttt{akshay@vac.bio}}}
\date{}

\makeatletter
\newcommand{\appendixletterskipI}{\renewcommand{\thesection}{\ifnum\value{section}>8 \@Alph{\numexpr\value{section}+1\relax}\else\@Alph{\value{section}}\fi}}
\makeatother

\providecommand{\akshay}[1]{}\renewcommand{\akshay}[1]{}\providecommand{\vac}[1]{}\renewcommand{\vac}[1]{}\begin{document}
\maketitle

\begin{abstract}
Stochastic gradient descent (SGD) can reach its target long before we know when to stop.
We bound the error with high confidence even if we check after every step.
On the forest-cover benchmark, the goal was to certify an average of the iterates with objective value within $10^{-3}$ of the minimum.
With minibatches of $256$, the best published rule needed a median of $5.4$ million gradient evaluations.
Our rule needed about $660{,}000$.
The gain came from recognizing success sooner.
For strongly convex objectives with bounded, unbiased gradients, we test each possible optimum against each sampled gradient.
For a class of such rules, we give a lower bound on the average evidence needed to rule out one fixed wrong optimum.
We compare this lower bound with the evidence used by each rule.
We also explain why published bounds can be too large and derive a tighter stopping rule for the momentum method Muon.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose we return a weighted average of the points visited by stochastic gradient descent.
We want to stop as soon as its objective value is within $10^{-3}$ of the minimum.
The minimum is usually unknown. We have to decide from the gradients observed during training.

On forest cover at minibatch size $256$, the best published rule certifies this accuracy after a median of $5.4$ million gradient evaluations and our rule after about $660{,}000$ (Section~\ref{sec:stopping}).
The two rules weight the iterates differently. In the recorded medians, the new average itself reaches the target no earlier.
The saving comes from recognizing success sooner.
These counts exclude the work of computing the certificates (Section~\ref{sec:consequences}).

A certificate of a stochastic gradient descent (SGD) run is an upper bound on an error of the run that is computed from the run alone and holds at every step at once with a prescribed probability.
Training can stop the first time the certificate falls below a tolerance, and the guarantee holds at that random time.
Four recent papers construct such certificates: for convex and smooth nonconvex objectives \cite{aolaritei2025stopping}, for strongly convex objectives \cite{aolaritei2026trajectory}, for many iterative algorithms through one recursion \cite{bonnerjee2026general}, and for momentum methods and Muon on smooth nonconvex objectives \cite{aolaritei2026muon}.
Where they have been measured, they end well above the truth.
The certificates of \cite{aolaritei2026trajectory}, the source from here on, come in a sub-Gaussian and an empirical-Bernstein form.
In three runs on forest cover, the empirical-Bernstein distance certificate, which bounds the squared distance to the optimizer, still ends $1.8\times10^{2}$ to $1.1\times10^{3}$ times above the truth (Figure~\ref{fig:covertype}).
The source leaves open whether a sharper analysis of the SGD dynamics can reduce that gap.

\paragraph{Evidence against one candidate.}
For strongly convex objectives with bounded, unbiased gradients, our test checks every candidate optimizer against each sampled gradient.
Consider first a guarantee on distance.
With high probability, the true optimizer stays among the candidates at every step.
We can therefore stop when every remaining candidate is close enough to the current iterate.

To measure the evidence against one candidate, fix a point distinct from the optimizer before the run.
At each query, we measure how far the gradient law is from the nearest law consistent with that candidate, in relative entropy.
The sum, in nats, depends on the unknown laws and serves to compare tests after the run.
A rule valid query by query must retain the true optimizer with probability at least $1-\alpha$ under every gradient law consistent with strong convexity at each query.
The mean gradients need not come from one function.
Let $\mu$ be the strong convexity constant and $G$ the gradient bound.
If $\mu$ times the domain diameter is less than $G$, exclusion with probability one at a finite stopping time requires at least $\log(1/\alpha)$ nats on average at level $\alpha$ (Theorem~\ref{thm:evidence}).
At $\alpha = 0.01$, this lower bound is $4.6$ nats.
On forest cover at minibatch size $256$, we tested points $0.15$ to $0.5$ from the optimizer along the two noisiest directions.
Across $32$ runs, the empirical-Bernstein certificate took $153$ to $184$ nats on average and the new candidate set $21$ to $27$.
A separate argument over all directions bounds the median stopping time from below for such rules checked between minibatches.
At a distance tolerance of $0.1$, the new rule takes about $7$ times as many steps as this lower bound.

\paragraph{Sources of delay.}

This paper accounts for the whole gap between such a certificate and the truth, for strongly convex SGD and for momentum methods on smooth objectives.
Each certificate comes from an exact recursion whose terms are bounded or dropped one after another.
Restoring every such term splits certificate minus truth into named components with no remainder, a slack ledger (Theorem~\ref{thm:recipe}).
The ledger is an identity on the realized path, so it holds for whatever gradients the run drew, biased or not.
An assumption on the distribution of the gradients enters once, in the probability that the certificate holds.
Unlike the certificate, the ledger reads the optimizer and the true gradients, so it is evaluated after the run, on problems where they are known by other means.
An earlier information accounting restored the terms that convergence bounds drop for SGD without projection and named part of the slack of the source's certificates \cite{balsubramani2026accounting}.
Here the split is complete and also covers momentum methods.

For strongly convex objectives, the gradient noise enters through one martingale, the only term that needs a probabilistic bound.
The source bounds it by a boundary, a curve that the martingale stays below at every step at once with the prescribed probability.
The scale of the boundary depends on the unknown distances to the optimizer, so the certificates put their own past values in place of those distances.
In the three forest-cover runs, this substitution accounts for $90$--$97\%$ of the gap of the empirical-Bernstein certificate.
It feeds on itself: in the sub-Gaussian certificate, past bounds that were $r$ times too large on average can make the boundary about $\sqrt r$ times too large now (Section~\ref{sec:ledger}).

\paragraph{The limit of a sharper analysis.}
For each candidate, we know the distances to the iterates.
If the candidate is the optimizer, a sum computed from the drawn gradients stays below the source's boundary at those distances with the prescribed probability, so a candidate whose sum has crossed that boundary is ruled out.
The exact certificate is the squared distance from the last iterate to the farthest candidate that is left.
Under the conditions of Theorem~\ref{thm:exact}, every certificate that is valid whenever the boundary holds is at least this large.
For the empirical-Bernstein boundary, the exact certificate ends $1.1$ to $7.6$ times below the source's, and on forest cover still $136$ to $263$ times above the realized error.
For the sub-Gaussian boundary, it ends $3.4$ times below the source's on one of nine runs, and only $1.14$ to $1.16$ times below it on the other eight.
On those eight, most of the substitution cannot be removed under that boundary.
This answers the source's question for its distance certificates: an analysis that keeps the boundary and adds no assumption can lower the certificate to the exact one and no further.
A larger gain needs a different test or a further assumption.
For strongly convex objectives whose sampled gradients are bounded and unbiased, one test per sampled gradient gives a certificate for any method that draws them at feasible points fixed before each draw, such as Adam (Theorem~\ref{thm:candidate}).
On the three forest-cover runs of Section~\ref{sec:candidate-measurements}, the new certificate holds at every step and ends at least $4.7$ times below every published certificate.
The same test bounds the suboptimality of an average of the iterates (Theorem~\ref{thm:suboptimality}).

\paragraph{Momentum and Muon.}

Momentum methods step along an average of past gradients, a biased estimate of the current one, and the run does not show the bias.
Their certificate has an exact ledger all the same, in which one component is the slack from a worst case over the bias (Theorem~\ref{thm:momentum}).
The run does confine the bias: the noise of a fresh minibatch has mean zero whatever the bias is.
Completing the square in the concentration bound of \cite{aolaritei2026muon} turns this fact into a ball that holds the whole sequence of true gradients with the prescribed probability.
The proof of the published certificate uses the true gradients in four inequalities only: this ball and three that follow from smoothness and the initial suboptimality.
The largest average norm allowed by the four is the smallest bound that can be drawn from them (Theorem~\ref{thm:momentum-exact}).
The ball alone gives a certificate for any method under the published one's noise model, Adam included, and it needs no smoothness constant or initial suboptimality.
For Muon on a matrix factorization of forest-cover data at minibatch size $512$, the published certificate ends $13.3$ times above the true average gradient norm, and the smallest bound ends $5.1$ to $5.3$ times above the true norm.
Most of the published certificate's gap comes from the worst case over the bias and from bounding an average norm by a root mean square.

\paragraph{Savings in steps.}
For Muon, we bound the average norm of the true gradients along the run. For both methods, we count steps and exclude the cost of the test.

Smaller certificates stop runs earlier (Section~\ref{sec:stopping}).
In the source's own stopping test on forest cover, the new suboptimality certificate stops SGD $8.1$ times earlier than the best published rule, from a gain of $8.7$ in width.
The gain in time can also be much larger than the gain in width.
In the main stopping test of \cite{aolaritei2026muon}, the smallest bound stops Muon $5.2$ times earlier than the published certificate, from a gain of $2.3$ in width.
At strict tolerances, it stops runs that the published certificate does not stop within their $10^{5}$ steps.

None of the four papers splits the gap between its certificate and the truth, or gives the smallest value allowed by the inequalities behind its certificate.
The split also covers certificates of \cite{bonnerjee2026general} for SGD and for temporal-difference learning (Section~\ref{sec:ledger}).

Sections~\ref{sec:setting} to~\ref{sec:experiments} treat strongly convex objectives and Section~\ref{sec:momentum} momentum methods and Muon.
Section~\ref{sec:stopping} compares stopping times, Section~\ref{sec:evidence} counts the evidence behind them, and Section~\ref{sec:consequences} draws the consequences for certificate design.
The appendices hold the further results, the proofs, the experiment detail and the related work.

\section{Setting}\label{sec:setting}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-covertype.pdf}
\caption{\textbf{On forest cover, most of the gap comes from using earlier bounds in place of unknown squared distances. At the two larger minibatch sizes, keeping the same boundary allows a reduction of at most $28\%$ of the empirical-Bernstein distance certificate.}
Columns: minibatch size $b=1$ (a $50{,}000$-example pool), then $b=256$ and $b=1024$ (the full pool); the $b = 1$ run uses $10^{5}$ gradient evaluations, the $b = 256$ run uses $5.1\times10^{6}$ and the $b = 1024$ run uses $1.02\times10^{7}$ ($b$ per iteration), against the source's budget of $10^{7}$.
Top and middle rows: the worst-case bound, the sub-Gaussian certificate (which overlaps it at $b=1$) and its empirical-Bernstein refinement against the realized error, on the distance side and on the averaged side.
In each of these panels, a bracket spans the gap between the empirical-Bernstein certificate and the realized error (the truth) at the horizon, and the factor between the two is printed.
The two bars in each bottom panel split the same bound. Here, nats measure half the squared distance for Gaussians with unit covariance (Section~\ref{sec:ledger}).
The left bar splits the certificate at the true optimizer $x^\star$ exactly into the realized error and the six components of Theorem~\ref{thm:recipe} (initialization and projection are too small to show).
The right bar splits it at the farthest candidate $\tilde x$ (Corollary~\ref{cor:exact-split}), with the bracket of the exact certificate of Theorem~\ref{thm:exact} cross-hatched.}
\label{fig:covertype}
\end{figure}

Let $\mathcal X \subseteq \R^d$ be closed and convex and let $f:\mathcal X\to\R$ be lower semicontinuous and $\mu$-strongly convex, so that for every $x, y \in \mathcal X$ and every subgradient $g \in \partial f(x)$,
\begin{equation}\label{eq:strong-convexity}
f(y) \;\ge\; f(x) + \ip{g}{y-x} + \frac{\mu}{2}\norm{y-x}^2
\end{equation}
The minimizer $x^\star$ is unique; write $Z_t = \norm{x_t - x^\star}^2$ and $D_t = f(x_t) - f(x^\star)$.
Projected SGD runs $x_{t+1} = \proj_{\mathcal X}(x_t - \eta_t \bar g_t)$ from $x_1 \in \mathcal X$, where $\bar g_t$ averages $b$ stochastic gradients $g_t^{(1)}, \dots, g_t^{(b)}$ that are conditionally independent given the past with common conditional mean $\tilde g_t \in \partial f(x_t)$, a fixed measurable selection, and $\eta_t$ is predictable.
Write $\bar\xi_t = \bar g_t - \tilde g_t$ for the gradient noise and $\mathcal F_t$ for the natural filtration.

Only the coverage of a certificate rests on this model of the gradients.
The ledgers of this paper are identities on the realized path, in the vectors $\bar g_t$ that were drawn.
If the oracle is biased, take any subgradient of $f$ at $x_t$ for $\tilde g_t$: then $\bar\xi_t$ holds the bias together with the noise, so every identity stands as it is.
The optimizer and the true gradients enter the ledgers. No certificate uses them.

The source certifies two errors: the last iterate's squared distance to the optimizer (the distance side) and the suboptimality of a linearly weighted average (the averaged side).
Its certificates are upper confidence sequences: with a prescribed probability, they hold at every step at once, so they hold at any data-dependent time.

The certificates of \cite{aolaritei2026trajectory} start at a deterministic step $t_0$, allow any predictable stepsizes before it, take $0 < \eta_t < 1/(2\mu)$ for $t \ge t_0$, and contract with $a_t = 1 - 2\mu\eta_t$, $A_t = \prod_{s=t_0}^t a_s^{-1}$.
Their sub-Gaussian construction assumes that each stochastic gradient's noise is conditionally sub-Gaussian with variance proxy $\sigma^2$: $\mathbb E\bigl[\exp(\tau\ip{z}{g_t^{(i)} - \tilde g_t}) \mid \mathcal F_{t-1}\bigr] \le \exp(\tau^2\sigma^2\norm{z}^2/2)$ for every $\tau \in \R$ and $z \in \R^d$.
The minibatch noise $\bar\xi_t$ then has proxy $\sigma^2/b$.
The construction covers the noise martingale with the dyadically stitched boundary
\begin{equation}\label{eq:stitched}
\mathfrak H_\alpha(v) \;=\; \sqrt{v_{\mathrm{eff}}\Bigl(\log\tfrac1\alpha + \log\bigl((m(v)+1)(m(v)+2)\bigr)\Bigr)},
\qquad v_{\mathrm{eff}} = \max\{v,1\},\; m(v) = \lceil \log_2 v_{\mathrm{eff}}\rceil
\end{equation}
a specialization of the stitching framework of \cite{howard2020b}, itself resting on Ville's inequality \cite{ville1939b}.
The observable distance certificate is the recursion
\begin{equation}\label{eq:Uhat}
\widehat U_{t+1} \;=\; \frac{1}{A_t}\Bigl[R_0 + \sum_{s=t_0}^t A_s\eta_s^2\norm{\bar g_s}^2 + 4\,\mathfrak H_\alpha\bigl(\widehat V_t\bigr)\Bigr],
\qquad
\widehat V_t = \frac{\sigma^2}{b}\sum_{s=t_0}^t A_s^2\eta_s^2 R_s
\end{equation}
with variance clock $\widehat V_t$ and envelopes $R_{t_0} = R_0 \ge Z_{t_0}$ and $R_s = \widehat U_s$ thereafter, valid with probability at least $1-\alpha$ simultaneously over $t$.
Here $R_s$ is the certified envelope, the certificate's own bound at an earlier step.
The boundary reads it through the variance clock $\widehat V_t$, the accumulated variance scale that enters the boundary's width.
The source's validity argument first shows that, with probability at least $1-\alpha$, the noise martingale (the noise sum $\bar X_t$ of Section~\ref{sec:ledger}) stays below $4\mathfrak H_\alpha(V_t)$ at every $t \ge t_0$, where the latent clock $V_t$ is $\widehat V_t$ with the true distance $Z_s$ in place of each $R_s$.
On that event, every envelope dominates its true distance, so $\widehat V_t \ge V_t$.
The empirical-Bernstein refinement replaces the proxy $\sigma^2$ by realized quantities through the boundary $\tfrac1b\mathfrak B_\alpha(v,h)$, with $\mathfrak B_\alpha(v,h) = 2\sqrt{v_{\mathrm{eff}}\Gamma} + 2h_{\mathrm{eff}}\Gamma$, of \cite{aolaritei2026trajectory}, built on an inequality of \cite{fan2015exponential} and stitched jointly over the realized quadratic process and a growing predictable range.
Here $h_{\mathrm{eff}} = \max\{h, 1\}$ and $\Gamma = \log\tfrac1\alpha + \log\bigl((m(v)+1)(m(v)+2)\bigr) + \log\bigl((m(h)+1)(m(h)+2)\bigr)$, with $m(h) = \lceil\log_2 h_{\mathrm{eff}}\rceil$ as in \eqref{eq:stitched}.
Its minibatch clock accumulates $4b\,A_s^2\eta_s^2\,\lambda_{\max}(\widehat\Sigma_s)\,R_s$ with $\widehat\Sigma_s = \tfrac1b\sum_{i=1}^b g_s^{(i)}g_s^{(i)\top}$ the within-minibatch second-moment matrix.
Its range process is $2G\max_s A_s\eta_s\sqrt{R_s}$ under the gradient bound $\norm{g_s^{(i)}}\le G$.
The recursion \eqref{eq:Uhat} is the sub-Gaussian certificate, and with this boundary, clock and range in place of $4\mathfrak H_\alpha(\widehat V_t)$, it is the empirical-Bernstein certificate.
Its validity also needs $\mathbb E[A_t\eta_t] < \infty$ at every $t \ge t_0$, which holds for deterministic stepsizes.
The averaged-side certificate takes $\eta_t = 2/(\mu(t+1))$ and the linearly weighted average $\bar x_t = S_t^{-1}\sum_{s=t_0}^t s\,x_s$ with $S_t = \sum_{s=t_0}^t s$ \cite{lacoste2012simpler}, substituting the distance envelopes at level $\alpha/2$.

Figure~\ref{fig:covertype} draws these certificates on the running example of this paper, the source's support-vector protocol on the forest-cover benchmark (Section~\ref{sec:substrates}): at minibatch size $b = 1$ on a $50{,}000$-example pool, and at $b = 256$ and $b = 1024$ on the full pool.
The worst-case bounds are those of the source: the sub-Gaussian certificates with every realized squared gradient replaced by its bound $G^2$, the replacement carried through their recursive envelopes.
Six synthetic runs use a quadratic and a ridge-regularized logistic regression on a finite pool of examples (the logistic pool), one run of each at $b = 1$, $32$ and $256$.
With the three forest-cover runs, they make up the nine decomposition runs.
The bottom row of Figure~\ref{fig:covertype} draws, in nats (Section~\ref{sec:ledger}), the ledger of that section and the split of Section~\ref{sec:exact}.
In that split, the removable part is the largest reduction open to a certificate with the same boundary, and the displacement is the amount added to the curvature and boundary components by measuring at the farthest candidate $\tilde x$, in place of $x^\star$.

\section{The distance ledger}\label{sec:ledger}

Every inequality in the derivation of \eqref{eq:Uhat} is an identity plus a slack term.
The one-step ledger names the slack terms of a single step.
Write $B_t = f(x^\star) - f(x_t) - \ip{\tilde g_t}{x^\star - x_t}$ for the Bregman gap of the selection, $y_t = x_t - \eta_t\bar g_t$ for the unprojected step, and $P_t = \norm{y_t - x^\star}^2 - \norm{\proj_{\mathcal X}(y_t) - x^\star}^2$ for the projection defect.

\begin{lemma}[One-step ledger]\label{lem:onestep}
For any vectors $\bar g_t$ and every $t$,
\begin{equation}\label{eq:onestep}
Z_{t+1} \;=\; Z_t - 2\eta_t\,(D_t + B_t) - 2\eta_t\ip{\bar\xi_t}{x_t - x^\star} + \eta_t^2\norm{\bar g_t}^2 - P_t
\end{equation}
and $P_t \ge 0$, while under \eqref{eq:strong-convexity} both $D_t \ge \tfrac{\mu}{2}Z_t$ and $B_t \ge \tfrac{\mu}{2}Z_t$.
\end{lemma}

The proof expands the square of the unprojected step and splits $\bar g_t = \tilde g_t + \bar\xi_t$ (Appendix~\ref{app:proofs}).

The certificate's contraction $a_tZ_t$ replaces $2\eta_t(D_t+B_t)$ by $2\mu\eta_t Z_t$ and so discards the curvature slack $\kappa_t = 2\eta_t(D_t + B_t - \mu Z_t) \ge 0$, which splits into a suboptimality excess $2\eta_t(D_t - \tfrac\mu2 Z_t)$ and a Bregman excess $2\eta_t\psi_t$ with $\psi_t = B_t - \tfrac{\mu}{2}Z_t$.
Telescoping with the certificate's own normalization gives the telescoped ledger.

\begin{theorem}[Telescoped ledger]\label{thm:telescoped}
With $X_s = 2A_s\eta_s\ip{\bar\xi_s}{x^\star - x_s}$ and $\bar X_t = \sum_{s=t_0}^t X_s$, for every $t \ge t_0$,
\begin{equation}\label{eq:telescoped}
A_t Z_{t+1} \;=\; Z_{t_0} + \sum_{s=t_0}^t A_s\eta_s^2\norm{\bar g_s}^2 + \bar X_t - \sum_{s=t_0}^t A_s\,(\kappa_s + P_s)
\end{equation}
\end{theorem}

The proof multiplies \eqref{eq:onestep} by $A_s$, uses $A_sa_s = A_{s-1}$ and sums over $s$ (Appendix~\ref{app:proofs}).

In \eqref{eq:telescoped}, the gradient noise enters only through the noise sum $\bar X_t$, a martingale whose increment $X_s$ has scale $2A_s\eta_s\sqrt{Z_s}$.
Every other term is observed ($A_s\eta_s^2\norm{\bar g_s}^2$), bounded by $R_0$ ($Z_{t_0}$), or nonnegative and subtracted ($\kappa_s$ and $P_s$).
So $\bar X_t$ is the only term that needs a probabilistic bound.
The certificates bound it with a time-uniform boundary, whose scale needs the unknown distances $Z_s$.
Both of the source's certificates read their own envelopes $R_s$ in place of the $Z_s$.
Sections~\ref{sec:exact} and~\ref{sec:candidate} avoid that substitution.

Subtracting \eqref{eq:telescoped} from a certificate partitions its gap.
With the true distances $Z_s$ in place of the $R_s$, the boundary becomes the latent boundary, and the difference between the two is the substitution.
The empirical-Bernstein boundary also reads the largest second moment of each minibatch over all directions, where only the one along $x_s - x^\star$ matters.
With the second moment along $x_s - x^\star$ as well, the latent boundary becomes the directional boundary.

One definition covers both certificates and the envelopes built for other algorithms.
A recursive envelope is a bound with the shape of \eqref{eq:Uhat}: the starting bound, plus the observed step costs, plus a noise term computed from the bound's own earlier values.
Precisely, an adapted sequence $(\widetilde R_s)_{s\ge t_0}$ with $\widetilde R_{t_0} = R_0 \ge Z_{t_0}$ is a recursive envelope if its boundary
\begin{equation}\label{eq:recipe-boundary}
\mathfrak U_t \;=\; A_t\widetilde R_{t+1} - R_0 - \sum_{s=t_0}^t A_s\eta_s^2\norm{\bar g_s}^2
\end{equation}
is a map $\mathfrak U_t = \mathcal T_t\bigl((\sqrt{\widetilde R_s})_{s=t_0}^{t}, (n_s)_{s=t_0}^{t}\bigr)$ of the square roots of the earlier envelopes and of observed factors $n_s \ge 0$.
The map $\mathcal T_t$ may depend on the remaining observables of the run but not on $x^\star$.
The latent boundary $\mathfrak U^{\mathrm{lat}}_t$ is $\mathcal T_t$ evaluated with $\sqrt{Z_s}$ in place of each $\sqrt{\widetilde R_s}$.
The directional boundary $\mathfrak U^{\mathrm{dir}}_t$ is $\mathcal T_t$ evaluated with $\sqrt{Z_s}$ in place of each $\sqrt{\widetilde R_s}$ and with factors $n^{\mathrm{dir}}_s \in [0, n_s]$ in place of each $n_s$.
The certificate \eqref{eq:Uhat} is a recursive envelope whose boundary $4\mathfrak H_\alpha(\widehat V_t)$ reads no factor, so that $\mathfrak U^{\mathrm{lat}}_t = \mathfrak U^{\mathrm{dir}}_t = 4\mathfrak H_\alpha(V_t)$.
The empirical-Bernstein certificate is also a recursive envelope, with factors $n_s = \sqrt{\lambda_{\max}(\widehat\Sigma_s)}$.
Its directional factor is $n^{\mathrm{dir}}_s = \bigl((x_s-x^\star)^\top\widehat\Sigma_s(x_s-x^\star)\bigr)^{1/2}/\norm{x_s-x^\star}$, with $n^{\mathrm{dir}}_s = 0$ when $x_s = x^\star$.

\begin{theorem}[Recursive-envelope ledger]\label{thm:recipe}
For every recursive envelope and every $t \ge t_0$,
\begin{equation}\label{eq:recipe}
\begin{split}
\widetilde R_{t+1} - Z_{t+1}
&= \underbrace{\frac{R_0 - Z_{t_0}}{A_t}}_{\textup{initialization}}
+ \underbrace{\frac{1}{A_t}\sum_{s=t_0}^t A_s\kappa_s}_{\textup{curvature}}
+ \underbrace{\frac{1}{A_t}\sum_{s=t_0}^t A_sP_s}_{\textup{projection}}\\
&\quad + \underbrace{\frac{\mathfrak U_t - \mathfrak U^{\mathrm{lat}}_t}{A_t}}_{\textup{substitution}}
+ \underbrace{\frac{\mathfrak U^{\mathrm{lat}}_t - \mathfrak U^{\mathrm{dir}}_t}{A_t}}_{\textup{directional}}
+ \underbrace{\frac{\mathfrak U^{\mathrm{dir}}_t - \bar X_t}{A_t}}_{\textup{boundary}}
\end{split}
\end{equation}
If $\mathcal T_t$ is nondecreasing in each argument, the substitution component is nonnegative on the coverage event $\{Z_s \le \widetilde R_s \text{ for all } t_0 \le s \le t\}$ and the directional component is nonnegative pointwise.
\end{theorem}

The proof subtracts \eqref{eq:telescoped} from \eqref{eq:recipe-boundary} and adds and subtracts the latent and directional boundaries (Appendix~\ref{app:proofs}).

Table~\ref{tab:recipe-components} (Appendix~\ref{sec:recipe}) lists each component's comparison, sign and vanishing condition.
The substitution component vanishes when the certified envelopes already equal the true distances.
While they exceed them, any boundary that grows with the envelopes leaves a positive component, whatever its constants.

For the certificate \eqref{eq:Uhat}, the directional component vanishes (Corollary~\ref{cor:distledger}, Appendix~\ref{app:closure}).
The nonnegativity of its substitution component is the domination step by which \cite{aolaritei2026trajectory} make the certificate observable: on the coverage event, the observable clock dominates the latent one.
The ledger measures the size of that domination.
Appendix~\ref{app:closure} writes that size exactly in terms of the certificate's past conservatism, its ratio to the realized error at the earlier steps: once the latent clock exceeds one, past values that were $r$ times too large on average make the boundary about $\sqrt r$ times too large now (Theorem~\ref{thm:selfinflation}).
Section~\ref{sec:exact} splits the substitution component, together with the initialization, projection and directional components, into the part removable by a certificate with the same boundary and the remainder.

The ledger has an information reading.
Under the Gaussian reading of SGD in \cite{balsubramani2026accounting}, the step moves the mean of a Gaussian belief $\mathcal N(x_t, I)$ about the optimizer.
Then $Z_t/2$ is the relative entropy $\mathrm{KL}\bigl(\mathcal N(x^\star, I)\,\|\,\mathcal N(x_t, I)\bigr)$ in nats, the comparator information of the optimizer.
Every term of Lemma~\ref{lem:onestep} is then twice a term of an information ledger: $\eta_t^2\norm{\bar g_t}^2$ is the cost of the step, $\kappa_t$ the curvature gain beyond the contraction $a_t$, and $P_t$ the information removed by the projection.
Each component of Theorem~\ref{thm:recipe} is a part of the gap $\widetilde R_{t+1} - Z_{t+1}$, in units of squared distance at time $t+1$.
So half the certificate is an upper confidence bound on the comparator information $Z_{t+1}/2$.
The ledger splits its excess over that information into the same components in nats, with the same factor for every component and every step.
A belief with covariance $cI$ divides every term by $2c$ instead, which leaves the shares unchanged.
The bar panels of Figures~\ref{fig:covertype} and~\ref{fig:slack-nats} and Figure~\ref{fig:exact} report certificates and components in nats with $c = 1$.
Those nats measure distance to the optimizer; the nats of Section~\ref{sec:evidence} measure evidence against a wrong one.

For the empirical-Bernstein certificate, with $\tfrac1b\mathfrak B_\alpha$ in place of $4\mathfrak H_\alpha$, both the substitution and the directional component are present.
The substitution enters its clock $4b\sum_s A_s^2\eta_s^2\lambda_{\max}(\widehat\Sigma_s)R_s$ and its range process.
The directional component compares $\lambda_{\max}(\widehat\Sigma_s)Z_s$, the spectral relaxation of the minibatch construction, with $(x_s-x^\star)^\top\widehat\Sigma_s(x_s-x^\star)$.
The boundary component is kept as one unit here.
Its coverage level rests on Ville's inequality, whose slack in crossing probability admits an exact accounting \cite{delapena2026exact}.

The ledger also partitions the envelopes that a recent recipe builds for SGD under the restricted secant inequality $\ip{\tilde g_s}{x_s - x^\star} \ge \mu Z_s$ and for temporal-difference learning, TD(0) \cite{bonnerjee2026general}, under the conditions of Proposition~\ref{prop:recipe-envelopes} (Appendix~\ref{sec:recipe}).
The averaged side admits an identity of the same kind for arbitrary weights and stepsizes (Theorem~\ref{thm:leak}, Appendix~\ref{sec:averaged}).

\section{The exact certificate}\label{sec:exact}

The substitution component compares the boundary at the certified envelopes with the boundary at the true distances, which are hidden from certificates.
Take instead a candidate, any point $x$ that might be the optimizer.
Its distances to the iterates are known.
If $x$ were the optimizer, a sum computed from the drawn gradients would stay below the source's boundary at those distances, with the prescribed probability.
A candidate whose sum crosses the boundary is discarded.
The farthest one that is left gives the smallest certificate allowed by the boundary.

For a candidate $x \in \R^d$, write $\Delta_s(x) = \mu\norm{x_s - x}^2 - \ip{x_s - x}{\bar g_s}$, $\Phi_t(x) = \sum_{s=t_0}^t 2A_s\eta_s\Delta_s(x)$ and $P_s(x) = \norm{y_s - x}^2 - \norm{x_{s+1} - x}^2$.

\begin{lemma}[The ledger at a candidate]\label{lem:candidate-ledger}
For every $x \in \R^d$ and every $t \ge t_0$,
\[
A_t\norm{x_{t+1} - x}^2 \;=\; \norm{x_{t_0} - x}^2 + \sum_{s=t_0}^t A_s\eta_s^2\norm{\bar g_s}^2 + \Phi_t(x) - \sum_{s=t_0}^t A_sP_s(x)
\]
and $\Phi_t(x^\star) = \bar X_t - \sum_{s=t_0}^t A_s\kappa_s$.
\end{lemma}

At $x = x^\star$, the lemma is Theorem~\ref{thm:telescoped}.
For the two boundaries of Section~\ref{sec:setting}, whose maps $\mathcal T_t$ are nondecreasing in each argument, the candidate boundary $\mathfrak U_t(x)$ is $\mathcal T_t$ evaluated with $\norm{x_s - x}$ in place of each $\sqrt{\widetilde R_s}$ and, for the empirical-Bernstein boundary, with $\bigl((x_s - x)^\top\widehat\Sigma_s(x_s - x)\bigr)^{1/2}/\norm{x_s - x}$, zero when $x = x_s$, in place of each factor $n_s$.
So $\mathfrak U_t(x^\star)$ is the directional boundary $\mathfrak U^{\mathrm{dir}}_t$ of Theorem~\ref{thm:recipe}.
A candidate $x$ passes the test at step $\tau$ if $\Phi_\tau(x) \le \mathfrak U_\tau(x)$.
By Lemma~\ref{lem:candidate-ledger}, $\Phi_\tau(x^\star) = \bar X_\tau - \sum_{s=t_0}^\tau A_s\kappa_s \le \bar X_\tau$, so the optimizer passes every test whenever the noise sum stays below the directional boundary.
The exact set and the exact certificate of an $\mathcal F_t$-measurable point $\hat x_t$ are
\[
E_t \;=\; \bigl\{x \in \mathcal X : \norm{x - x_{t_0}}^2 \le R_0,\ \Phi_\tau(x) \le \mathfrak U_\tau(x) \text{ for } t_0 \le \tau \le t\bigr\},
\qquad
\varepsilon_t(\hat x_t) \;=\; \sup_{x \in E_t}\norm{\hat x_t - x}^2
\]
with $\varepsilon_t(\hat x_t) = -\infty$ when $E_t$ is empty.

\begin{theorem}[Exact certificate]\label{thm:exact}
Let the boundary be the sub-Gaussian $4\mathfrak H_\alpha$ or the empirical-Bernstein $\tfrac1b\mathfrak B_\alpha$, and let $\widetilde R$ be its certificate (Section~\ref{sec:setting}).
\begin{itemize}
\item[(i)] Under the source's assumptions for that boundary, with probability at least $1-\alpha$, $x^\star \in E_t$ for every $t \ge t_0$, so $\norm{\hat x_t - x^\star}^2 \le \varepsilon_t(\hat x_t)$ for every $t \ge t_0$ and every $\mathcal F_t$-measurable $\hat x_t$.
\item[(ii)] On every run and at every $t \ge t_0$, every $x \in E_t$ satisfies $\norm{x_s - x}^2 \le \widetilde R_s$ for $t_0 \le s \le t+1$, so $\varepsilon_t(x_{t+1}) \le \widetilde R_{t+1}$.
\item[(iii)] Let the class consist of the $\mu$-strongly convex objectives on $\mathcal X$, with oracles whose noise is conditionally $\sigma^2$-sub-Gaussian, for the sub-Gaussian boundary, or whose $b$ gradients per step are conditionally independent with norm at most $G$, where $\mu\,\mathrm{diam}(\mathcal X) < G$, for the empirical-Bernstein one.
Let $c_t$ be a function of the observations up to $t$ with $Z_{t+1} \le c_t$ for every instance of the class and every observation sequence in its support with $Z_{t_0} \le R_0$ and $\bar X_\tau \le \mathfrak U_\tau(x^\star)$ for $t_0 \le \tau \le t$.
Then $c_t \ge \varepsilon_t(x_{t+1})$, and $\varepsilon_t(x_{t+1})$ is such a function.
\end{itemize}
\end{theorem}

Part (i) uses the event behind the source's certificate, that the noise sum stays below the directional boundary (Appendix~\ref{app:proofs}).

In nats (Section~\ref{sec:ledger}), $\varepsilon_t(x_{t+1})/2$ is the largest comparator information of any optimizer not ruled out by the observations and the boundary.
The instances behind (iii) are the isotropic quadratics $\tfrac\mu2\norm{\cdot - x}^2$ at the candidates $x \in E_t$: their curvature component vanishes and their noise sum is $\Phi_t(x)$.
Part (ii) needs the intersection over every step: a candidate that passes only the current step's test can lie outside the source's envelope.

\begin{corollary}[The source's certificate, split at the farthest candidate]\label{cor:exact-split}
Suppose $E_t$ is nonempty, and let $\tilde x$ be a point of its closure with $\norm{x_{t+1} - \tilde x}^2 = \varepsilon_t(x_{t+1})$, and write $\varepsilon_t = \varepsilon_t(x_{t+1})$.
Then
\[
\widetilde R_{t+1} - \varepsilon_t \;=\; \frac{1}{A_t}\Bigl[\bigl(R_0 - \norm{x_{t_0} - \tilde x}^2\bigr) + \sum_{s=t_0}^t A_sP_s(\tilde x) + \bigl(\mathfrak U_t - \mathfrak U_t(\tilde x)\bigr) + \bigl(\mathfrak U_t(\tilde x) - \Phi_t(\tilde x)\bigr)\Bigr]
\]
where the first three terms are nonnegative, and so is the sum of the third and the fourth, and
\[
\varepsilon_t - Z_{t+1} \;=\; \frac{1}{A_t}\sum_{s=t_0}^t A_s\kappa_s + \frac{\mathfrak U^{\mathrm{dir}}_t - \bar X_t}{A_t} + \frac{1}{A_t}\Bigl[\norm{x_{t_0} - \tilde x}^2 - Z_{t_0} + \Phi_t(\tilde x) - \mathfrak U^{\mathrm{dir}}_t - \sum_{s=t_0}^t A_s\bigl(P_s(\tilde x) - P_s\bigr)\Bigr]
\]
\end{corollary}

The first identity is the source's slack at the farthest candidate: its initialization, projection and substitution there, and the slack of the last step's test, which is zero when that test binds at $\tilde x$.
For the empirical-Bernstein boundary, the substitution term includes the directional relaxation.
A certificate with the same boundary can remove these terms and nothing more, so their sum is the removable part.
The second identity holds the curvature and boundary components of Theorem~\ref{thm:recipe}, unchanged, and the displacement in brackets.
Measuring at the farthest allowed optimum, in place of $x^\star$, adds the displacement beyond those two components.
By (iii), every certificate that is valid on that class whenever the boundary holds exceeds the realized error by at least the displacement plus the curvature and boundary components.
The displacement has no sign in general.
At the horizon, it is positive on each of the nine runs where it is computed (Section~\ref{sec:exact-measurements}).
The ledger's initialization, projection, substitution and directional components together equal the displacement plus the removable part.

On the forest-cover runs, the right bars of the bottom row of Figure~\ref{fig:covertype} draw this split, and Figure~\ref{fig:exact} draws both exact certificates (Section~\ref{sec:exact-measurements}).

\section{The candidate-indexed certificate}\label{sec:candidate}

The certificates of Section~\ref{sec:setting} and the recipe's envelopes of Appendix~\ref{sec:recipe} reach validity by putting their own past values in place of the unknown distances.
That step feeds on itself (Theorem~\ref{thm:selfinflation} and Corollary~\ref{cor:recipe}).
The exact certificate of Section~\ref{sec:exact} avoids the step under the source's boundary.
A certificate can also avoid it with a test of its own, by betting against every candidate optimum and inverting the tests (Theorem~\ref{thm:candidate}).
Betting confidence sequences for the mean of a bounded variable \cite{waudbysmith2024} invert such tests over candidate means; here the candidates are optima.
The betting certificate of \cite{bonnerjee2026general} bets against values of the distance, at scales set by its own earlier bounds.

Let $(\mathcal F_s)_{s\ge0}$ be a filtration.
At step $s \ge 1$, an algorithm draws a stochastic gradient $g_s$ at a query point $x_s$.
Its conditional mean is $\tilde g_s = \mathbb E[g_s \mid \mathcal F_{s-1}]$.
For the SGD of Section~\ref{sec:setting}, the query points are its iterates, $g_s = \bar g_s$, and $x^\star$ is the minimizer.
Nothing is assumed about how $x_s$ is chosen beyond the following conditions on the query points, the gradients and a point $x^\star$.

\begin{assumption}[Query model]\label{ass:query}
For every $s \ge 1$:
\begin{itemize}
\item[(Q1)] $x_s$ is $\mathcal F_{s-1}$-measurable and $g_s$ is $\mathcal F_s$-measurable;
\item[(Q2)] $\ip{x_s - x^\star}{\tilde g_s} \ge \mu\norm{x_s - x^\star}^2$ almost surely;
\item[(Q3)] $\norm{g_s} \le G_s$ almost surely, for an $\mathcal F_{s-1}$-measurable $G_s$.
\end{itemize}
\end{assumption}

Condition (Q2) is the restricted secant inequality at the query point, in conditional mean.
For the SGD of Section~\ref{sec:setting}, it is the inequality $D_s + B_s \ge \mu Z_s$ of Lemma~\ref{lem:onestep}, since $\ip{\tilde g_s}{x_s - x^\star} = D_s + B_s$.
For a candidate $x \in \R^d$, the increment of Section~\ref{sec:exact}, with $g_s$ in place of $\bar g_s$,
\begin{equation}\label{eq:candidate-increment}
\Delta_s(x) \;=\; \mu\norm{x_s - x}^2 - \ip{x_s - x}{g_s}
\end{equation}
is observable.
By (Q2), its conditional mean is nonpositive at $x = x^\star$.
With $\tilde g_s$ in place of $g_s$, the candidates with nonpositive increment form the ball of radius $\norm{\tilde g_s}/(2\mu)$ about $x_s - \tilde g_s/(2\mu)$, which contains $x^\star$.
A ball of this kind, from one exact gradient, is used by geometric descent to localize the optimizer of a strongly convex function \cite{bubeck2015geometric}.

The tests run on a region fixed before each step.
Let $\mathcal D_0$ be a bounded set that contains $x^\star$, such as a bounded $\mathcal X$ or the ball of radius $G_1/\mu$ about $x_1$, which contains $x^\star$ by (Q2) and (Q3) at $s = 1$, and for $s \ge 1$, let
\begin{equation}\label{eq:candidate-cap}
\Lambda_s \;=\; G_s\sup_{x\in\mathcal D_{s-1}}\norm{x_s - x},
\qquad
Y_s(x) \;=\; \Delta_s(x)/\Lambda_s
\end{equation}
with $Y_s(x) = 0$ when $\Lambda_s = 0$.
For $x \in \mathcal D_{s-1}$, Cauchy--Schwarz and (Q3) give $\Delta_s(x) \ge -\Lambda_s$, so $Y_s(x) \ge -1$.
Fix $\alpha \in (0,1)$, bets $\ell_k \in [0,1)$ and weights $\pi_k > 0$ with $\sum_k\pi_k \le 1$, and write $\varphi(\ell) = -\log(1-\ell) - \ell$.
The mixture and the confidence set are
\begin{equation}\label{eq:candidate-set}
K_t(x) \;=\; \sum_k \pi_k\exp\Bigl(\ell_k\sum_{s=1}^t Y_s(x) - \varphi(\ell_k)\sum_{s=1}^t Y_s(x)^2\Bigr),
\qquad
C_t \;=\; \bigl\{x \in \mathcal D_{t-1} : K_t(x) < 1/\alpha\bigr\}
\end{equation}
After step $t$, the region may be replaced by any bounded $\mathcal F_t$-measurable set $\mathcal D_t$ that contains $C_t$, for instance $\mathcal D_t = \mathcal D_{t-1}$.

\begin{theorem}[Candidate-indexed certificate]\label{thm:candidate}
Let Assumption~\ref{ass:query} hold, let $\mathcal D_0$ be a bounded $\mathcal F_0$-measurable set containing $x^\star$, and for every $t \ge 1$, let $\mathcal D_t$ be a bounded $\mathcal F_t$-measurable set containing $C_t$, with $\alpha$, the bets $\ell_k$ and the weights $\pi_k$ fixed in advance.
Then
\[
\textup{Pr}\bigl(x^\star \in C_t \text{ for every } t \ge 1\bigr) \;\ge\; 1 - \alpha
\]
and, on this event, $\norm{\hat x_t - x^\star} \le \sup_{x\in C_t}\norm{\hat x_t - x}$ for every $t \ge 1$ and every $\mathcal F_t$-measurable point $\hat x_t$.
\end{theorem}

The proof stops the mixture of bets at $x^\star$ when $x^\star$ first leaves $C_t$.
By (Q2), $Y_s(x^\star)$ has nonpositive conditional mean, so each factor $1 + \ell_kY_s(x^\star)$ has conditional mean at most one, and the stopped mixture of their products is a nonnegative supermartingale.
It dominates $K_t(x^\star)$ until then, by the inequality $\exp(\ell y - \varphi(\ell)y^2) \le 1 + \ell y$ for $y \ge -1$ and $\ell \in [0,1)$ of \cite{fan2015exponential}.
Ville's inequality \cite{ville1939b} bounds the probability that it ever reaches $1/\alpha$ (Appendix~\ref{app:proofs}).

The certificate avoids the two relaxations behind the substitution and directional components of Theorem~\ref{thm:recipe}.
The scale of each candidate's test is that candidate's own distance $\norm{x_s - x}$, which is known, so no certified envelope stands in for an unknown distance.
The variance term $\sum_s Y_s(x)^2$ contains the component of $g_s$ along $x_s - x$ itself, where the recipe's boundaries in the restricted-secant case use $\norm{\bar g_s}$.
The region enters each test only through the cap $\Lambda_s$, which keeps the bets admissible.
The certificate does not read the stepsizes or the rule that chose the query points.
Its validity argument uses (Q2) at $x^\star$ only.
Appendix~\ref{app:related} relates the certificate to a concurrent test of candidate minimizers under a known noise proxy \cite{chang2026sequential}, to candidate-indexed tests of other targets and to certificates of the optimal value.

The set lies in a ball about an observed center $x^\circ_t$, with radius $\bar r_t$ computed from moment sums of the run (Lemma~\ref{lem:radius}, Appendix~\ref{app:radius}).
On the event of Theorem~\ref{thm:candidate}, the squared distance of an output point $\hat x_t$ to $x^\star$ is therefore at most $(\norm{\hat x_t - x^\circ_t} + \bar r_t)^2$, the shell bound.
On forest cover, this bound ends within $18\%$ of the supremum over $C_t$ itself (Section~\ref{sec:candidate-measurements}).
Each tested gradient updates the moment sums in $O(d^2)$ operations.

For strongly convex objectives, the certificate needs what the source's empirical-Bernstein certificate needs of the problem: a closed convex feasible set, the source's gradient oracle and a bound on every gradient.
Of the method, it asks only that each query point be feasible and fixed before its gradient is drawn.
It therefore covers heavy-ball momentum \cite{boris1964some}, Nesterov momentum \cite{yurii1983method} at its look-ahead point, AdaGrad \cite{DuchiHazanSinger2011} and Adam \cite{diederik2014adam}, whose stepsizes may read the current gradient, whenever their query points are feasible (Corollary~\ref{cor:reach}).
The set also covers the one-step temporal-difference method TD(0) \cite{sutton1988learning} with linear features and transitions sampled independently from the stationary distribution.
With minibatches, the set can be indexed by steps, with one test per minibatch mean, or by gradient evaluations, with one test per sampled gradient (Corollary~\ref{cor:reach}).

\begin{corollary}[Reach]\label{cor:reach}
Assumption~\ref{ass:query} holds in each of the following cases.
\begin{itemize}
\item[(a)] The projected SGD of Section~\ref{sec:setting} with predictable stepsizes and the gradient bound $\norm{g_s^{(i)}} \le G$, with $g_s = \bar g_s$ and $G_s = G$.
\item[(b)] The same run, or a method of (c), indexed by gradient evaluations, each $g_s^{(i)}$ drawn at $x_s$ with the cap $\Lambda_s$ and the region updated at step boundaries.
\item[(c)] Heavy-ball momentum, Nesterov momentum at its look-ahead point, AdaGrad and Adam, with any stepsizes, when their query points lie in $\mathcal X$ and the oracle and gradient bound are those of Section~\ref{sec:setting}.
\item[(d)] TD(0) with linear features and transitions sampled independently from the stationary distribution, with $x^\star$ its fixed point, $\mu > 0$ at most the smallest eigenvalue of the symmetric part of its mean update matrix and $G_s$ a predictable bound on $\norm{g_s}$.
\end{itemize}
\end{corollary}

In each case, Theorem~\ref{thm:candidate} certifies every $\mathcal F_t$-measurable point, the last iterate and the running average of the iterates among them.
Indexed by transitions, the certificate does not cover sampling along a Markov chain, as in TD(0) along one trajectory.
There the conditional mean of $g_s$ given the past is the expected update direction at the chain's current state, which lies along that state's feature vector, so (Q2) can fail at the query points.
Section~\ref{sec:candidate-measurements} and Appendix~\ref{sec:adaptive-measurements} measure the certificate against the recipe's envelopes and on the methods of case~(c).

The same test also certifies the suboptimality of an average, with other weights than the source's.
With $\mu/2$ in place of $\mu$ in \eqref{eq:candidate-increment}, strong convexity makes the conditional mean of $\Delta_s(x^\star)$ at most $-(f(x_s) - f(x^\star))$.
So the suboptimality of every query point can be added to the sum that is tested at $x^\star$.
The test then bounds the total.

\begin{theorem}[Suboptimality certificate]\label{thm:suboptimality}
Let $f$, $\mathcal X$ and the minimizer $x^\star$ be as in Section~\ref{sec:setting}, let every $x_s$ lie in $\mathcal X$, let (Q1) and (Q3) hold with $\tilde g_s \in \partial f(x_s)$, and form $Y_s$, $K_t$, $C_t$ and $\mathcal D_t$ as in Theorem~\ref{thm:candidate}, with $\mu/2$ in place of $\mu$ in \eqref{eq:candidate-increment}.
Let $\Omega_t = \sum_s\Lambda_s^{-1}$ and $\bar x^{\Lambda}_t = \Omega_t^{-1}\sum_s\Lambda_s^{-1}x_s$, over the steps $s \le t$ with $\Lambda_s > 0$, and let $v_t$ be the supremum of the $v \ge 0$ for which some $x \in \mathcal D_{t-1}$ satisfies
\begin{equation}\label{eq:suboptimality-set}
\sum_k\pi_k\exp\Bigl(\ell_k\Bigl(v + \sum_{s=1}^tY_s(x)\Bigr) - \varphi(\ell_k)\sum_{s=1}^tY_s(x)^2\Bigr) \;<\; 1/\alpha
\end{equation}
with $v_t = 0$ if there is none.
Then, with probability at least $1-\alpha$, $f(\bar x^{\Lambda}_t) - f(x^\star) \le v_t/\Omega_t$ at every $t$ with $\Omega_t > 0$.
\end{theorem}

The theorem applies in cases (a) to (c) of Corollary~\ref{cor:reach}, so with minibatches, its certificate can be indexed by gradient evaluations.
Its average weights a query point by the inverse of the cap, where the source's average weights $x_s$ by $s$.
The moment sums that give the radius of $C_t$ also give a bound on $v_t$ (Appendix~\ref{app:radius}).

\section{Measurements}\label{sec:experiments}

\subsection{Test problems and certified optima}\label{sec:substrates}

Every component of the distance ledger is measured for the sub-Gaussian and empirical-Bernstein certificates, as is every averaged-side component for the sub-Gaussian certificate.
The synthetic problems are a ball-projected anisotropic quadratic with condition number $50$ and a finite-pool ridge-regularized logistic objective sampled with replacement, both with certified optima.
The constants of the synthetic problems, the stepsize cap, the minibatch sampling, the maximum example norms of forest cover and the certification of every optimum are given in Appendix~\ref{app:values}.
The support-vector protocol is that of \cite{aolaritei2026trajectory}: hinge loss plus $\tfrac{\mu}{2}\norm{x}^2$ with $\mu = 0.1$, projection ball of radius $\sqrt{2/\mu}$, $G = \sqrt{2\mu} + M$ for the maximum example norm $M$, $\sigma^2 = G^2$, $R_0 = 8/\mu$, the stepsize $2/(\mu(t+1))$, and level $\alpha = 0.01$, on the forest-cover benchmark \cite{blackard1999comparative} (covertype, $581{,}012$ examples) and on three synthetic pools of increasing class separability.
On each of these problems, the feasible set $\mathcal X$ is a ball, the projection ball.
With the preprocessing of Appendix~\ref{sec:sourcerepro}, the runs reproduce, within margins fixed beforehand, five of six numbers printed by the source for its forest-cover benchmark.
Every certificate holds at every checkpoint of every run at which it is recorded.

\subsection{The composition of the gap}\label{sec:composition}

When the distance-side gap is split at the true optimizer, the envelope substitution is its largest component at the horizon of every measured run.
In the $12$ runs, the nine decomposition runs of Figures~\ref{fig:covertype} and~\ref{fig:slack-nats} and one run on each of the three separability pools of Figure~\ref{fig:separability} (Appendix~\ref{sec:sourcerepro}), it accounts for between $81\%$ and $99\%$ of the distance-side empirical-Bernstein certificate-to-truth gap at the horizon.
At the horizon of every run, the boundary component exceeds curvature, initialization, and projection.
Each of those three is more than an order of magnitude smaller than the substitution.
The directional component stays below $6\%$ of the gap and exceeds the boundary component in three of the $12$ runs, among them the forest-cover run at $b = 1$.
For the sub-Gaussian certificate \eqref{eq:Uhat}, the boundary component is second only to the substitution at the horizon of every run.
On the averaged side, the substitution accounts for at least $98\%$ of the sub-Gaussian certificate-to-truth gap at the horizon of each synthetic run.
The ranking is a measurement at the problems, constants, and horizons stated.
The protocol's conservative $G$ and $R_0$ inflate the envelopes that feed the substitution.

On the eight of the nine decomposition runs whose farthest candidate lies inside the projection ball, most of the sub-Gaussian certificate's substitution is displacement in the split of Corollary~\ref{cor:exact-split}: no certificate with that boundary can remove this part (Appendix~\ref{app:synthetic-composition}).

In the three forest-cover runs, the distance-side empirical-Bernstein certificate ends $2.3$ and $2.8$ orders of magnitude below the worst-case bound at $b = 256$ and $b = 1024$, and $0.7$ orders below it at $b = 1$ on the $50{,}000$-example pool (Figure~\ref{fig:covertype}, top row).
In all three runs, the certificate still ends a factor $1.8\times10^{2}$ to $1.1\times10^{3}$ above the realized error.
At the horizon, the substitution's share of the certificate-to-truth gap is $97\%$, $90\%$ and $90\%$ at $b = 1$, $256$ and $1024$ (Figure~\ref{fig:covertype}, bottom row, left bars; Appendix~\ref{app:synthetic-composition} gives the other shares).

\subsection{The exact certificates on the recorded runs}\label{sec:exact-measurements}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-exact.pdf}
\caption{\textbf{On forest cover, the candidate-indexed certificate ends below both exact certificates, each of which ends below its own source certificate.}
The exact certificate of the source's sub-Gaussian boundary ends $1.14$ to $1.15$ times below the source's sub-Gaussian certificate.
Values are in nats (half the squared distance, unit covariance), at minibatch size $b=1$ on a $50{,}000$-example pool and at $b = 256$ and $b = 1024$ on the full pool.
Each panel draws the source's sub-Gaussian and empirical-Bernstein certificates (solid), their exact certificates (dashed, each the upper end of its shaded bracket) and the realized error.
Each panel also draws the supremum over the candidate-indexed confidence set, indexed by gradient evaluations (its bracket shaded; the dotted upper end is the shell bound).
The pale band between the empirical-Bernstein certificate and its exact certificate, together with the bracket below it, spans the largest reduction possible for a certificate with that boundary.}
\label{fig:exact}
\end{figure}

The exact certificates of Theorem~\ref{thm:exact} are computed on the nine decomposition runs of Figures~\ref{fig:covertype} and~\ref{fig:slack-nats}, each as a bracket from a lower to an upper end (Appendix~\ref{app:exact-runs}).
The exact certificate serves here as the limit on what a certificate with the source's boundary can gain (Theorem~\ref{thm:exact}(iii), whose condition $\mu\,\mathrm{diam}(\mathcal X) < G$ holds on every run).
As a stopping rule, it is costly: its set is the intersection of the sets from one test per step, so the work per evaluation grows with the number of steps.
At the horizon, the sub-Gaussian bracket is less than $1\%$ of the certificate wide on every run.
At the horizon, the displacement of Corollary~\ref{cor:exact-split} is positive on all nine runs for both boundaries.

At the horizon, the exact sub-Gaussian certificate ends $1.14$ to $1.16$ times below the source's on the eight runs whose farthest candidate lies inside the projection ball (Figure~\ref{fig:exact} for forest cover; Appendix~\ref{app:seven-sixths} gives a heuristic reading of the ratio).
On the quadratic at $b = 1$, where the projection ball determines the farthest candidate, the exact certificate ends $3.4$ times below the source's.

For the empirical-Bernstein boundary, the exact certificate ends $1.09$ to $1.80$ times below the source's at $b \ge 256$ and $2.10$ to $7.57$ times below at $b = 1$, each range spanning the brackets (Table~\ref{tab:exact} gives every run, those at $b = 32$ included).

The exact certificates themselves end well above the truth: on all nine decomposition runs, at least $11$ times the realized error.
On forest cover, the exact empirical-Bernstein certificate ends $136$ to $263$ times above the realized error, and the exact sub-Gaussian certificate at least $5.2\times10^{3}$ times.
Under the source's assumptions, no certificate that keeps either boundary can close that distance, which is the reason for a different test.

\subsection{The candidate-indexed certificate against the envelopes}\label{sec:candidate-measurements}

The candidate-indexed certificate of Theorem~\ref{thm:candidate} is computed on the three forest-cover runs of Figure~\ref{fig:covertype} and on the two published problems of the recipe \cite{bonnerjee2026general}, a ridge problem in dimension $5$ and TD(0) on the FrozenLake grid.
On both of those problems, it ends several times below every envelope of the recipe computed there (Figure~\ref{fig:recipe}, Appendix~\ref{sec:recipe-measurements}).
On forest cover, the recipe's envelopes are computed on the same runs, under the protocol's gradient bound $G$ and starting value $R_0 = 8/\mu$ (Table~\ref{tab:recipe-forest}, Appendix~\ref{sec:adaptive-measurements}).
The bets and weights of the candidate-indexed certificate, its regions and their updates, the shell grid of Lemma~\ref{lem:radius} and the constants of each run are given in Appendix~\ref{app:values}.

On forest cover, the certificate is indexed by gradient evaluations (Corollary~\ref{cor:reach}(b)).
At $b = 1$, it ends $30$ times below the empirical-Bernstein certificate, and about $5$ times below it at the two larger minibatch sizes (Table~\ref{tab:recipe-forest}, Appendix~\ref{sec:adaptive-measurements}).
In each run, it ends at $37$ to $40$ times the realized error, and at least $4.7$ times below every published certificate.
Indexed by steps, with one test per minibatch, it ends $11\%$ below the empirical-Bernstein certificate at $b = 256$ and $5.4$ times above it at $b = 1024$.
The empirical-Bernstein certificate reads every sampled gradient, but a test of minibatch means does not: the gain at these sizes comes from testing each gradient.
In every run on every problem, $x^\star$ stays in $C_t$ at every step.

The supremum over $C_t$ in Theorem~\ref{thm:candidate}, relaxed by the shell bound, is bracketed on the three forest-cover runs in the same way as the exact certificates of Section~\ref{sec:exact-measurements} (Figure~\ref{fig:exact}).
At the horizon, the shell bound of Lemma~\ref{lem:radius} stands at most $1.18$ times above the lower end of that bracket, so the certificate measured here is within $18\%$ of the supremum.
It ends $3.6$ to $7.1$ times below the exact empirical-Bernstein certificate, the range spanning the brackets.
Under the source's assumptions, no certificate that is valid whenever the source's empirical-Bernstein boundary holds can end below that exact certificate.
The exact certificate avoids the substitution and directional relaxations as well, so this further gain comes from the test.

The certificate also covers momentum methods and adaptive stepsizes when their query points are feasible (Corollary~\ref{cor:reach}(c)).
Over SGD and four such methods, Adam among them, the median over seeds of its ratio to the realized squared distance ends between $1.7$ and $7.5$ on the recipe's ridge problem.
On forest cover at $b = 256$, the median over seeds of that ratio ends between $8.5$ and $33$ (Appendix~\ref{sec:adaptive-measurements}).

\FloatBarrier

\section{Certificates for momentum and Muon}\label{sec:momentum}

The source's certificates follow projected SGD, whose step is a stochastic gradient at the current iterate.
Momentum methods step along an average of gradients drawn at different iterates.
Muon passes that average through a matrix map.
The average is a biased estimate of the current gradient, but the run does not show the bias.
The average gradient norm of such methods has a certificate on smooth objectives that need not be convex \cite{aolaritei2026muon}.
That certificate has an exact ledger as well.

\subsection{The momentum ledger}\label{sec:momentum-ledger}

Let $f:\R^d\to\R$ be differentiable with an $L$-Lipschitz gradient, and let a bound $D_0 \ge f(x_1) - \inf f$ be known.
From $m_0 = 0$, the method draws a minibatch mean $\bar g_s$ at $x_s$ and sets
\begin{equation}\label{eq:momentum}
m_s = (1-\omega_s)\,m_{s-1} + \omega_s\,\bar g_s, \qquad x_{s+1} = x_s - \eta_s d_s
\end{equation}
with predictable stepsizes $\eta_s \ge 0$ and predictable weights $\omega_s \in (0, \tfrac12]$ such that $1/\omega_{s+1} - 1/\omega_s \le \tfrac12$.
The direction $d_s$ is a fixed function of $m_s$: $m_s$ itself for SGD with momentum, and its orthogonal polar factor for Muon \cite{keller2024muon}, with matrices read as vectors.
The noise $\bar\xi_s = \bar g_s - \nabla f(x_s)$ has conditional mean zero and is conditionally sub-Gaussian with proxy $\sigma^2/b$, as in Section~\ref{sec:setting}.

The certified quantity is the average gradient norm $\mathcal N_t = \tfrac1t\sum_{s\le t}\norm{\nabla f(x_s)}$.
The certificate of \cite{aolaritei2026muon}, the published certificate from here on, reads $h_s = \bar g_s - m_{s-1}$ and $\hat g_s = m_s - L\eta_s d_s$ from the run.
It is $\widehat{\mathcal N}_t = \tfrac1t\sum_{s\le t}\norm{\hat g_s} + \sqrt{[Q_t]_+/t}$ with the squared radius
\begin{equation}\label{eq:momentum-certificate}
Q_t = 2LD_0 + \frac{4\sigma^2}{b}\log\frac1\alpha + \sum_{s\le t}\Bigl[\bigl(\omega_s^2 + 2(1-\omega_s)^2\bigr)\norm{h_s}^2 - 2L\eta_s\ip{m_s}{d_s} + 2L^2\eta_s^2\norm{d_s}^2\Bigr]
\end{equation}
A second squared radius $Q'_t$ takes the place of $Q_t$ where it is smaller (Appendix~\ref{app:momentum-second}).

Write $p_s = m_{s-1} - \nabla f(x_s)$, which is fixed before $\bar g_s$ is drawn.
The bias of $m_s$ as an estimate of $\nabla f(x_s)$ is $(1-\omega_s)p_s$.
The run shows $h_s = \bar\xi_s - p_s$, the noise minus $p_s$, and neither one alone.

\begin{theorem}[Momentum ledger]\label{thm:momentum}
On every run of \eqref{eq:momentum}, for any vectors $\bar g_s$ and at every $t$,
\begin{equation}\label{eq:momentum-ledger}
\begin{split}
Q_t - \sum_{s\le t}\norm{\nabla f(x_s) - \hat g_s}^2
&= \underbrace{2LD_0 + L^2\sum_{s\le t}\eta_s^2\norm{d_s}^2 - 2L\sum_{s\le t}\eta_s\ip{\nabla f(x_s)}{d_s}}_{\textup{smoothness}}
+ \underbrace{\tfrac12\sum_{s\le t}\norm{p_s + 2(1-\omega_s)h_s}^2}_{\textup{worst-case bias}}\\
&\quad + \underbrace{\frac{4\sigma^2}{b}\log\frac1\alpha + \tfrac12\sum_{s\le t}\norm{p_s}^2 - 2\sum_{s\le t}\ip{p_s}{\bar\xi_s}}_{\textup{boundary}}
\end{split}
\end{equation}
The first two components are nonnegative.
Under the noise model above, with probability at least $1-\alpha$, the third is nonnegative at every $t$.
\end{theorem}

The proof completes one square per step (Appendix~\ref{app:proofs}).
The proof of \cite{aolaritei2026muon} writes and discards the same square; the ledger keeps it, together with the terms dropped by the smoothness, triangle and Jensen inequalities.
The event of the third component is the noise event of \cite{aolaritei2026muon}, on which $Q_t$ is shown there to bound the sum on the left.
The ledger names everything left over by this bound.
Every term is a quantity of the realized run, so the identity needs no assumption on the bias.

The certificate reads $h_s$, which leaves $p_s$ unknown.
Added to the sum of squares on the left of \eqref{eq:momentum-ledger}, the smoothness component leaves the squared error $\norm{p_s + \omega_sh_s}^2$ of $m_s$ at each step and known terms.
In the boundary component, $p_s$ enters through $\tfrac12\norm{p_s}^2$ and $-2\ip{p_s}{\bar\xi_s}$, where $\bar\xi_s = p_s + h_s$.
The certificate takes the largest value of the sum of these three terms over all $p_s$.
That value is reached at the observed point $p_s = -2(1-\omega_s)h_s$.
The second component is half the squared distance from that point to the true $p_s$.
It comes from not separating the bias from the noise.
So it remains when the bias is zero, where it equals $2\sum_{s\le t}(1-\omega_s)^2\norm{\bar\xi_s}^2$ and grows with the minibatch noise.
The bias also enters the third component, through the one martingale covered by the boundary.

If the oracle itself is biased, the identity stands as it is, and only the probability needs a further assumption, a known bound on that bias (Proposition~\ref{prop:momentum-bias}, Appendix~\ref{app:momentum-bias}).
In units of $2\sigma^2/b$, every squared norm in \eqref{eq:momentum-ledger} is a relative entropy in nats between two Gaussian laws of a minibatch gradient with covariance $(\sigma^2/b)I$.
The ledger is therefore an information ledger, as in Section~\ref{sec:ledger}.
With this boundary, the confidence level costs $2\log(1/\alpha)$ nats.
As a forecast of the next minibatch gradient, the momentum has the observed total loss $\sum_{s\le t}\norm{h_s}^2$ in these units.
Up to a term of mean zero, that loss is $\sum_{s\le t}\norm{\bar\xi_s}^2$ from the noise plus $\sum_{s\le t}\norm{p_s}^2$, the redundancy of the forecast.
For Muon on forest cover at $b = 512$, the loss is $1{,}989$ nats after $10^{5}$ steps, of which $1{,}070$ are noise and $919$ redundancy (medians over the seeds of Section~\ref{sec:momentum-measurements}).

With $Q^\star_t = \sum_{s\le t}\norm{\nabla f(x_s) - \hat g_s}^2$, and where $Q_t$ is the smaller of the two squared radii and is positive, the whole gap is
\begin{equation}\label{eq:momentum-gap}
\begin{split}
\widehat{\mathcal N}_t - \mathcal N_t
&= \frac1t\sum_{s\le t}\bigl(\norm{\hat g_s} + \norm{\nabla f(x_s) - \hat g_s} - \norm{\nabla f(x_s)}\bigr)
+ \Bigl(\sqrt{Q^\star_t/t} - \frac1t\sum_{s\le t}\norm{\nabla f(x_s) - \hat g_s}\Bigr)\\
&\quad + \frac{Q_t - Q^\star_t}{\sqrt t\,\bigl(\sqrt{Q_t} + \sqrt{Q^\star_t}\bigr)}
\end{split}
\end{equation}
The first term is the slack of a triangle inequality, the second is the slack from replacing an average of norms by a root mean square (Jensen), and the third holds the three components of \eqref{eq:momentum-ledger}, each with the same factor.

\subsection{The exact momentum certificate}\label{sec:momentum-exact}

Completing the square in $\nabla f(x_s)$ turns the event of Theorem~\ref{thm:momentum} into a ball about observed centers.
The boundary component is nonnegative at every $t$ exactly when
\begin{equation}\label{eq:momentum-ball}
\sum_{s\le n}\norm{\nabla f(x_s) - g^\circ_s}^2 \le \varrho_n^2 \quad\text{for every } n, \qquad g^\circ_s = \frac{m_{s-1} + 2\bar g_s}{3}, \quad \varrho_n^2 = \frac49\sum_{s\le n}\norm{h_s}^2 + \frac{8\sigma^2}{3b}\log\frac1\alpha
\end{equation}
The centers and the radii are observed, so this is a confidence set for the whole sequence of true gradients.
In the proof of \cite{aolaritei2026muon}, the noise event alone, with neither $L$ nor $D_0$, puts that sequence in a ball about the momenta $m_s$.
The ball \eqref{eq:momentum-ball} lies inside that one, since the proof drops the square kept by the ledger.
In Section~\ref{sec:exact}, the candidates were optima; here they are sequences of gradients.

A run constrains the unknown bias through this ball.
The noise $\bar\xi_s$ has conditional mean zero given the past, which fixes $p_s$, so $\sum_s\ip{p_s}{\bar\xi_s}$ is a martingale.
If this sum were zero, the stacked true gradients would lie on the sphere whose diameter runs from the stacked momenta $m_{s-1}$ to the stacked minibatch gradients $\bar g_s$.
The concentration boundary allows for the values that this sum may take on a run, so its ball has another center and a larger radius.

\begin{theorem}[Exact momentum certificate]\label{thm:momentum-exact}
Let $\mathcal G_t$ be the set of sequences $(u_1,\dots,u_t)$ in $\R^d$ that satisfy four inequalities with $u_s$ in place of $\nabla f(x_s)$: for every $n \le t$ the ball \eqref{eq:momentum-ball} and the descent bound $\sum_{s\le n}\eta_s\ip{u_s}{d_s} \le D_0 + \tfrac L2\sum_{s\le n}\eta_s^2\norm{d_s}^2$, the bound $\norm{u_1}^2 \le 2LD_0$ on the first gradient, and the smoothness bound $\norm{u_n - u_{n-1}} \le L\norm{x_n - x_{n-1}}$ between consecutive iterates, for $2 \le n \le t$.
Let $\bar\varepsilon_t = \sup_{u\in\mathcal G_t}\tfrac1t\sum_{s\le t}\norm{u_s}$.
\begin{itemize}
\item[(i)] Under the noise model of Section~\ref{sec:momentum-ledger}, with probability at least $1-\alpha$, $\mathcal N_t \le \bar\varepsilon_t$ at every $t$.
\item[(ii)] On every run and at every $t$ at which $\mathcal G_t$ is nonempty, $\bar\varepsilon_t \le \widehat{\mathcal N}_t$.
\item[(iii)] The ball alone gives $\bar\varepsilon_t \le \tfrac1t\sum_{s\le t}\norm{g^\circ_s} + \varrho_t/\sqrt t$.
\end{itemize}
\end{theorem}

A derivation that uses the true gradients only through these four inequalities holds for every sequence in $\mathcal G_t$, so its bound cannot be below $\bar\varepsilon_t$.
The published certificate comes from one such derivation.
An upper end of $\bar\varepsilon_t$ is computed from the run alone, so it is a certificate too (Appendix~\ref{app:momentum-compute}).
The ball comes from one concentration boundary.
Other boundaries give other balls, some of them smaller on a long run (Proposition~\ref{prop:momentum-boundaries}, Appendix~\ref{app:momentum-boundaries}).
The bound of part (iii), the ball certificate, needs the noise proxy $\sigma^2/b$ but does not read $L$, $D_0$ or the rule for the steps.
It certifies the average gradient norm of any method that draws its gradients under this noise model, on any differentiable objective.
For another method, any vector fixed by the past, such as Adam's first-moment estimate, can take the place of $m_{s-1}$.
If $\nabla f$ is $L$-Lipschitz and $D_0$ is known, part (i) holds for that method too, with its steps $x_s - x_{s+1}$ in place of $\eta_sd_s$ (Appendix~\ref{app:proofs}).
The squared radius $\varrho_t^2$ gains $\tfrac49\norm{h_t}^2$ at step $t$, so under persistent noise, the ball certificate stays above a positive level, and there the published certificate can end lower (Appendix~\ref{app:momentum-second}).

\subsection{Measured tightness}\label{sec:momentum-measurements}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-momentum.pdf}
\caption{\textbf{For Muon on forest cover at $b = 512$, the published certificate ends $13.3$ times above the truth; the smallest bound allowed by the inequalities behind it ends $5.1$ to $5.3$ times above the truth.}
Left: Muon on the forest-cover problem at $b = 512$, medians over seeds, whose range is narrower than a line: the true average gradient norm, the published certificate, the ball certificate, and the exact momentum certificate (the upper end of its bracket) at three steps.
Middle: each certificate over the truth after $10^{5}$ steps, for the four methods at both minibatch sizes on forest cover, medians over seeds and their range.
Right: the terms of \eqref{eq:momentum-gap} and \eqref{eq:momentum-ledger} as shares of the gap $\widehat{\mathcal N}_t - \mathcal N_t$ of the published certificate after $10^{5}$ steps, for the same runs, means over seeds.}
\label{fig:momentum}
\end{figure}

The three certificates are measured on the test problem of \cite{aolaritei2026muon}, symmetric matrix factorization: $f(W) = \tfrac14\norm{WW^\top - \Sigma}^2$ over matrices $W$ with five columns.
Here $\Sigma$ is the second-moment matrix of the forest-cover examples or the synthetic matrix of that paper.
The objective has a closed form, so its true gradient is known at every iterate.
Its gradient is Lipschitz on bounded sets only, so the certificates are used in their local form, on a ball that contains every run (Appendix~\ref{app:momentum-local}).
Four methods run for $10^{5}$ steps at $b = 512$ and $b = 64$, on 10 seeds each and at level $\alpha = 0.05$: SGD with momentum, Muon, Muon with Newton--Schulz iterations in place of the exact polar factor, and steepest descent in the operator norm with momentum (Appendix~\ref{app:momentum-protocol}).
On all $160$ runs, the published and the ball certificate lie above the truth at every step, and the exact momentum certificate at the three steps where it is computed.
Below, ratios between certificates and to the truth are medians over the seeds, and shares of a gap are means.

For Muon on forest cover, the published certificate ends $13.3$ times above the truth at $b = 512$ and $15.7$ times above it at $b = 64$ (Figure~\ref{fig:momentum}).
The ball certificate ends $8.8$ and $13.6$ times above the truth.
The exact momentum certificate ends $5.1$ to $5.3$ times above the truth at $b = 512$ and $4.9$ to $5.1$ times above it at $b = 64$.
It is computed as a bracket at most $8\%$ wide, and each range given for it spans the brackets.
At every recorded step of every run, the ball certificate lies below the published one, although it does not use $L$ or $D_0$.
For the two forms of Muon, over both problems and both minibatch sizes, the exact momentum certificate lies $2.5$ to $5.3$ times below the published certificate and $2.8$ to $5.4$ times above the truth.
Over all 16 cases, the published certificate ends between $3.5$ and $52.1$ times above the truth and the exact momentum certificate between $1.96$ and $8.4$ times above the truth (Table~\ref{tab:momentum}).

After $10^{5}$ steps, on each of the $160$ runs, at least $41\%$ of the published certificate can be removed without a further inequality.
The ball certificate uses only the ball at the last step.
The balls at the earlier steps and the other three inequalities lower it to the exact momentum certificate.
A bound below $\bar\varepsilon_t$ needs a fact about the gradients that is left out of the four inequalities, such as smoothness between iterates that are not consecutive, or another concentration boundary.

In the ledger \eqref{eq:momentum-ledger} at the last step, the worst-case bias makes up between $56\%$ and $99\%$ of $Q_t - Q^\star_t$ and is the largest component in every case.
Of the whole gap for Muon on forest cover, the Jensen term is $54\%$ at $b = 512$ and $27\%$ at $b = 64$, and the worst-case bias is $27\%$ and $66\%$.
For the two forms of Muon, over both problems and both minibatch sizes, this worst case is $26$ to $92\%$ of the gap, and most of the remaining gap is the Jensen term.
The boundary component is at most $10\%$ of the gap in every case; it is the slack of the concentration inequality at the true gradients.
So most of the gap comes from the worst case that stands in for the unknown bias and from the root mean square that replaces an average of norms.

\FloatBarrier

\section{Certified stopping times}\label{sec:stopping}

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-stopping.pdf}
\caption{\textbf{At the tolerances of the published stopping tests, the certificates of this paper stop SGD $8.1$ times earlier than the best published rule, and Muon $5.0$ times earlier on forest cover and $5.2$ on the synthetic problem.}
Top: the first step at which each certificate, or the error itself (truth), is at most the tolerance, one line per seed, for SGD at $b = 256$ and for the average gradient norm of Muon at $b = 512$.
For the suboptimality, truth is taken at the source's average.
Published are the worst-case, sub-Gaussian and empirical-Bernstein certificates of \cite{aolaritei2026trajectory}, the betting envelope of \cite{bonnerjee2026general} and, for Muon, the sub-Gaussian certificate of \cite{aolaritei2026muon}.
Bottom: gains in time (solid) and in width (dashed) over the published rule that stops first, for the candidate-indexed (black), exact (orange) and ball (pink) certificates.
Dotted lines mark the tolerances of the stopping tests in \cite{aolaritei2026trajectory} and \cite{aolaritei2026muon}.
Numbers are median gains in time there (a gain of $3.3$ for the ball certificate) and, for Muon, at the strictest tolerance that the published rule reaches on every seed.}
\label{fig:stopping}
\end{figure}

A certificate that holds at every step at once gives a stopping rule: stop at the first step at which it is at most a chosen tolerance \cite{aolaritei2025stopping,aolaritei2026trajectory,aolaritei2026muon}.
With probability at least $1-\alpha$, the error is then at most the tolerance when the rule stops.
A smaller certificate stops no later.
The saving in steps depends on how fast the certificates fall.
If they fall like $1/t$, a certificate twice as small stops a run about twice as early.
If they fall like $t^{-1/2}$, it stops the run about four times earlier, and a certificate that levels off above the tolerance never stops the run.

Write the \emph{gain in time} over a published rule for the ratio of the two stopping steps, which leaves aside the cost of a certificate, and the \emph{gain in width} for the ratio of the two certificates at the step where the published rule stops.
Steps and gains are medians over the seeds run.
For SGD, the certified errors are the distance of the iterate to the optimum (the root of the squared distance of Section~\ref{sec:experiments}) and the suboptimality of an average, with weights $s$ in the source's rules and $\Lambda_s^{-1}$ in the new one (Theorem~\ref{thm:suboptimality}).
At strict tolerances, the candidate-indexed certificate of the distance falls about like $t^{-1/2}$, so the gain in time is about the square of the gain in width.
The new certificate of the suboptimality falls about like $1/t$.
There the two gains come together as the tolerance becomes strict.
On every run of SGD and of the momentum methods, at every tolerance up to $1$ reached by a published rule, the certificates of the distance and of the average gradient norm gain more in time than in width.

\paragraph{SGD.}
The source tests its stopping rules on forest cover at $b = 256$, with a tolerance of $10^{-3}$ on the suboptimality.
In our runs of that test, its worst-case, sub-Gaussian and empirical-Bernstein certificates stop SGD after $1.6\times10^{9}$, $2.7\times10^{8}$ and $5.4\times10^{6}$ gradient evaluations (Figure~\ref{fig:stopping}; Appendix~\ref{sec:sourcerepro} compares such counts with the source's).
The certificate of Theorem~\ref{thm:suboptimality} stops it after $6.6\times10^{5}$, a gain of $8.1$ in time from $8.7$ in width.
At $b = 32$ and $1024$, the gain in time at this tolerance is $11.4$ and $6.1$, and at $b = 1$, no published certificate reaches it within $10^{7}$ gradient evaluations, while the new one stops after $6.1\times10^{5}$ (Table~\ref{tab:stopping-sgd}).
At $b = 256$ and a tolerance of $0.1$ on the distance, the candidate-indexed certificate gains $5.2$ in time from $2.3$ in width.
No published rule stops SGD first at any tolerance on any run (Appendix~\ref{app:stopping}).

\paragraph{Muon.}
The main stopping test of \cite{aolaritei2026muon} is on its synthetic problem at $b = 512$, with a tolerance of $0.1$.
There the published certificate stops Muon after $21{,}363$ steps, the ball certificate after $6{,}487$ and the exact momentum certificate, evaluated here at steps $10\%$ apart (Appendix~\ref{app:stopping}), after $4{,}078$.
Gains of $1.3$ and $2.3$ in width become gains of $3.3$ and $5.2$ in time.
Toward strict tolerances, the exact momentum certificate gains more time, because the published one falls more slowly there.
At the strictest tolerance that the published certificate reaches on every seed within $10^{5}$ steps, the exact momentum certificate stops Muon $7.6$ to $14.8$ times earlier over the two problems and minibatch sizes, from gains of $2.5$ to $3.2$ in width.
At stricter tolerances, the published certificate leaves first some and then all of these runs unstopped.
On the synthetic problem at $b = 64$, it stays above $0.2$ throughout every run of Muon, while the exact momentum certificate reaches $0.2$ after $2{,}093$ steps and $0.05$ after $71{,}173$.

\paragraph{The earliest possible stop.}
No rule that rests on the four inequalities behind the published certificate stops earlier than the exact momentum certificate, up to the width of its bracket and the spacing of the steps at which it is evaluated.
At any step at which $\bar\varepsilon_t$ is above the tolerance, some gradient sequence satisfies all four and has an average norm above the tolerance (Theorem~\ref{thm:momentum-exact}).
In the main test of \cite{aolaritei2026muon}, the average gradient norm of Muon meets the tolerance $2.8$ times earlier still.
An earlier stop needs a further fact about the gradients or another concentration boundary (Section~\ref{sec:momentum-measurements}).

\FloatBarrier

\section{The evidence that a stop takes}\label{sec:evidence}

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-evidence.pdf}
\caption{\textbf{To rule out a wrong optimum $0.15$ to $0.5$ away in the two noisiest directions of forest cover on every run, the best published certificate takes $153$ to $184$ nats on average, the candidate-indexed one $21$ to $27$, and any rule that is valid query by query at least $4.6$.}
All at $\alpha = 0.01$, left and right at $b = 256$.
Left: the evidence held when each certificate rules out a fixed point, by its distance from the optimizer, averaged over the runs and the four points at that distance in the two noisiest directions, with $95\%$ intervals narrower than the marks.
A curve ends where some run never rules some point out.
The sub-Gaussian certificate, which rules out none, is drawn at its closed form (Appendix~\ref{app:evidence-published}).
Middle: the evidence at the farthest point of the candidate-indexed set (marks) and its account, one column per run: the level, the code with the closed form (the costs of mixing bets and testing with two sums) and the loss from fixed bets (Proposition~\ref{prop:evidence-account}).
The luck of the draws runs from the top of a column to its mark.
Right: the gradient evaluations at which each rule stops SGD, by the tolerance on the distance, and the bound of Proposition~\ref{prop:evidence-time} (green).
A rule that is valid query by query and stops between minibatches does so in the shaded part on at most half of the runs ($97\%$ confidence).}
\label{fig:evidence}
\end{figure}

A certificate rules out a candidate once the sampled gradients hold enough evidence against the candidate.
Index the steps by sampled gradients, as in Corollary~\ref{cor:reach}(b), with $\norm{g_s} \le G$, and let $\mathsf P_s$ be the law of $g_s$ given the past.
The evidence of step $s$ against $x$ is the relative entropy from $\mathsf P_s$ to the nearest law, among those on gradients of norm at most $G$, under which $x$ could be the optimizer:
\begin{equation}\label{eq:evidence}
\mathsf i_s(x) \;=\; \min_{\mathsf Q\,:\;\mathbb E_{\mathsf Q}\Delta_s(x)\,\le\,0}\mathrm{KL}(\mathsf P_s\,\|\,\mathsf Q)
\;=\; \max_{0\,\le\,\ell\,\le\,1/\mathsf c_s(x)}\mathbb E_{\mathsf P_s}\log\bigl(1+\ell\,\Delta_s(x)\bigr)
\end{equation}
with $\mathsf c_s(x) = G\norm{x_s-x} - \mu\norm{x_s-x}^2$, which is positive for $0 < \norm{x_s-x} < G/\mu$, and $\mathsf i_s(x) = 0$ at $x = x_s$.
The right side, the known dual of this projection \cite[Theorem~2]{honda2015nonasymptotic}, is the growth rate of the best bet against $x$.
After $t$ gradients, the run holds the evidence $\mathsf I_t(x) = \sum_{s\le t}\mathsf i_s(x)$, in nats.

Let every query point lie in $\mathcal X$ and be a fixed function of the past gradients and a random seed, and let the gradients of one minibatch be independent draws from one law given the past.
Let sets $(\mathcal C_t)$ be computed from the seed and the gradients drawn by step $t$.
They are \emph{valid query by query} at level $\alpha$ if, for every $z \in \mathcal X$ and every such law of the gradients that satisfies Assumption~\ref{ass:query} with $z$ in place of $x^\star$ and $G_s = G$, all of them contain $z$ with probability at least $1-\alpha$.
Such sets use strong convexity at one query at a time: their guarantee does not need the mean gradients at two queries to come from one function.
The distance certificates compared here are of this kind (Appendix~\ref{app:evidence}).

\begin{theorem}[The evidence a stop takes]\label{thm:evidence}
Let $\mathcal X$ be bounded with $\mu\,\mathrm{diam}(\mathcal X) < G$, let Assumption~\ref{ass:query} hold with $x^\star \in \mathcal X$ and $G_s = G$, let $(\mathcal C_t)$ be valid query by query at level $\alpha$, and let the stopping time $\tau$ be finite with probability one.
Let $x \in \mathcal X$ be fixed in advance, and write $\mathrm{kl}(p,q) = p\log\frac pq + (1-p)\log\frac{1-p}{1-q}$.
\begin{itemize}
\item[(i)] If $p = \textup{Pr}(x \notin \mathcal C_\tau) \ge \alpha$, then $\mathbb E\,\mathsf I_\tau(x) \ge \mathrm{kl}(p,\alpha)$, which is $\log(1/\alpha)$ at $p = 1$.
\item[(ii)] If $\alpha \le \frac12$, $\mathcal C_\tau$ lies within distance $\varepsilon$ of an $\mathcal F_\tau$-measurable point and $\norm{x - x^\star} > 2\varepsilon$, then $\mathbb E\,\mathsf I_\tau(x) \ge \mathrm{kl}(1-\alpha,\alpha)$.
\end{itemize}
\end{theorem}

In the proof, the gradients are drawn from the minimizing laws of \eqref{eq:evidence} instead, each of which allows $x$ to be the optimizer, so the rule excludes it with probability at most $\alpha$ (Appendix~\ref{app:proofs}).
The same argument bounds from below the samples taken by best-arm identification \cite{kaufmann2016journal,garivier2016optimal} and the expected time at which a confidence sequence for a mean is narrow enough \cite{shekhar2024nearoptimality}; there the draws follow one of finitely many laws, here every query point has its own.

The evidence depends on $\mathsf P_s$, which a rule does not know; on forest cover, each gradient comes from a row drawn from a finite pool, so the evidence can be computed.
At $b = 256$, for wrong optima at distances of $0.15$ to $0.5$ in the two noisiest directions, the empirical-Bernstein certificate takes $153$ to $184$ nats on average and the candidate-indexed set $21$ to $27$ ($27$ to $33$ when read as a ball, as the others are).
A rule that is valid query by query needs on average at least $\log(1/\alpha)$ nats to rule such an optimum out on every run, $4.6$ at $\alpha = 0.01$ (the least average in Figure~\ref{fig:evidence}, left).
The betting envelope takes $2{,}348$ nats at $0.5$, and the sub-Gaussian certificate, which uses the bound $G^2$ in place of the variance of the noise, takes about $6{,}600$ in closed form for the noisiest direction.
In four directions drawn at random, every certificate of Table~\ref{tab:evidence-fixed} takes more, in the same order.
At the farthest point of its set, at each of the four minibatch sizes, most of the evidence that the candidate-indexed certificate holds beyond $\log(1/\alpha)$ is the loss from its fixed bets, $10$ to $16$ nats against the best bet of each step (middle).

A rule that stops has to exclude every candidate beyond its tolerance, which bounds the stopping time itself (Proposition~\ref{prop:evidence-time}).
For SGD at $b = 256$, a rule that is valid query by query and stops between minibatches needs, on at least half of the runs, more than $1.7\times10^5$ gradient evaluations until all candidates left lie within $0.1$ of the iterate (right; $97\%$ confidence over $32$ recorded runs).
The candidate-indexed certificate takes $1.2\times10^6$ and the empirical-Bernstein one $6.5\times10^6$ at the median.
To certify the iterate earlier than the bound on most runs, a rule that stops between minibatches has to use one objective across its queries or a further assumption on the gradients.

\FloatBarrier

\section{Consequences for certificate design}\label{sec:consequences}

A tighter concentration boundary lowers a certificate twice, directly and through the past values that enter the certificate's own clock.
The square root of past conservatism then becomes a smaller factor on the boundary but remains, as in any recursive envelope whose boundary grows as the square root of its clock (Corollary~\ref{cor:recipe}).
Under the source's assumptions, Theorem~\ref{thm:exact} bounds the gain of any analysis that keeps one of the source's boundaries, and for the sub-Gaussian boundary that gain is small on eight of the nine runs measured (Section~\ref{sec:exact-measurements}).

For a strongly convex objective with bounded, unbiased gradients, the candidate-indexed certificate, indexed by gradient evaluations, is the distance certificate to run among those measured.
On each problem tested, every envelope measured on the same runs ends higher at the horizon, and none of those timed in Section~\ref{sec:stopping} stops a run earlier at any tolerance.
It needs the constant $\mu$ of (Q2), a predictable bound on each gradient and moment sums with $O(d^2)$ entries, all updated by each tested gradient.
At the farthest point of its set, most of the evidence that it holds beyond $\log(1/\alpha)$ is the loss from its fixed bets (Section~\ref{sec:evidence}), so a test of this kind can gain most from bets that follow the gradients of the run.
Where the noise is known to be sub-Gaussian but the gradients have no known bound, Theorem~\ref{thm:candidate} gives no guarantee, and the source's sub-Gaussian certificate still applies.

For momentum methods, the published certificate, the ball certificate and the upper end of the exact momentum certificate hold on one event, so a run may keep the smallest of those computed.
The ball certificate needs two running sums and a noise proxy $\sigma^2/b$ known in advance.
The upper end of the exact momentum certificate is never above the other two, but computing it takes time and memory linear in the number of steps times the number of parameters, so it suits chosen steps of a run.
At steps $10\%$ apart, all its evaluations together cost at most $11$ times the last one.

The source's empirical-Bernstein distance certificate can also compare stepsize schedules along a realized run.
It separates the $c/(\mu t)$ schedules from constant and square-root stepsizes, but within that family, its order can be the reverse of the order of the realized errors (Appendix~\ref{sec:schedules}).

Appendix~\ref{app:related} relates the ledger to worst-case anytime bounds and to exact accountings of other procedures.

\section*{Acknowledgments}

We acknowledge the use of large language models in preparing this work.

\bibliographystyle{plainnat}
\bibliography{certificate_slack_ledger}

\appendix
\appendixletterskipI
\appendixtitle

\section{The recipe's envelopes}\label{sec:recipe}

This appendix extends Section~\ref{sec:ledger}.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Five of the six components of a recursive envelope's gap are nonnegative, two of them under a stated condition.}}
\label{tab:recipe-components}
\small
\begin{tabular}{@{}lp{0.29\textwidth}p{0.27\textwidth}p{0.23\textwidth}@{}}
\toprule
Component & Compares & Sign & Vanishes when \\
\midrule
initialization & the starting bound $R_0$ with $Z_{t_0}$ & nonnegative, since $R_0 \ge Z_{t_0}$ & the starting envelope is exact \\
\midrule
curvature & $D_s + B_s$ with $\mu Z_s$ & nonnegative, by Lemma~\ref{lem:onestep} & strong convexity is tight at every step \\
\midrule
projection & the distance to $x^\star$ before and after each projection & nonnegative, since $x^\star \in \mathcal X$ & no step leaves $\mathcal X$ \\
\midrule
substitution & the boundary at the envelopes with the boundary at the true distances & nonnegative on the coverage event when $\mathcal T_t$ is nondecreasing & $\widetilde R_s = Z_s$ at every step \\
\midrule
directional & the boundary at the factors $n_s$ with the boundary at $n^{\mathrm{dir}}_s$ & nonnegative when $\mathcal T_t$ is nondecreasing & the boundary reads no factor, or $n^{\mathrm{dir}}_s = n_s$ at every step \\
\midrule
boundary & the directional boundary at the true distances with the noise sum $\bar X_t$ & not sign-definite & the directional boundary equals the realized noise \\
\bottomrule
\end{tabular}
\end{table}

The conditions in the last column of Table~\ref{tab:recipe-components} differ in kind.
The exactness of the starting envelope, the tightness of the curvature and the inactivity of the constraint do not depend on the concentration inequality, while the boundary component shrinks with every tightening of the inequality.
The directional component vanishes when the boundary reads no factor, a property of the boundary's form, or when every factor it reads equals its directional factor at every step, a property of the run.

Every nonnegative sequence computed from the run's observables, with $\widetilde R_{t_0} = R_0 \ge Z_{t_0}$, has a map $\mathcal T_t$ of the kind that defines a recursive envelope, since $\mathcal T_t$ may ignore its arguments.
A recursive envelope is therefore a sequence together with a chosen map.
The components of Theorem~\ref{thm:recipe} depend on that choice.
The ledger is an identity for every choice, with no validity assumed; only the signs of its components need $\mathcal T_t$ nondecreasing and the coverage event, on which every envelope dominates its true distance.

The recipe of \cite{bonnerjee2026general} builds data-adaptive envelopes for many iterative algorithms.
Each of its envelopes comes from one unrolled recursion, an inequality, with a boundary obtained by mixing, stitching or betting.
The recipe's restricted-secant case bounds the last iterate's squared distance under stochastic gradient descent.
It assumes a bound $G$ on every $\norm{\bar g_s}$ and the restricted secant inequality, which gives $\ip{\tilde g_s}{x_s - x^\star} \ge \mu Z_s$ at the iterates.
Under strong convexity, this is the inequality $D_s + B_s \ge \mu Z_s$ of Lemma~\ref{lem:onestep}.
In the restricted-secant case, the recipe's recursion is \eqref{eq:onestep} with $2\eta_t(D_t + B_t)$ replaced by $2\mu\eta_tZ_t$ and $P_t$ dropped.
Its boundary bounds the noise sum $\bar X_t$, whose increment $X_s = \ip{\bar\xi_s}{2A_s\eta_s(x^\star - x_s)}$ has scale $2A_s\eta_s\sqrt{Z_s}$.
The boundary reads that scale with the envelope's past value in place of $Z_s$, as the certificate of \cite{aolaritei2026trajectory} does.

In the restricted-secant case, the recipe's betting, discrete-mixture and stitching envelopes read the gradient norms $n_s = \norm{\bar g_s}$.
Their directional factor is the component of $\bar g_s$ along $x_s - x^\star$, $n^{\mathrm{dir}}_s = \lvert\ip{\bar g_s}{x_s - x^\star}\rvert/\norm{x_s - x^\star}$, with $n^{\mathrm{dir}}_s = 0$ when $x_s = x^\star$.
In this case, the discrete-mixture and stitching envelopes come in two forms, with the variance sums stated in the recipe's text or with sub-gamma sums.
The stitching envelope has a third form, with a running maximum in the sub-gamma sums.
The proof of Proposition~\ref{prop:recipe-envelopes} writes out every form.

\begin{proposition}[The recipe's envelopes]\label{prop:recipe-envelopes}
For stochastic gradient descent in the restricted-secant case, with stepsizes $0 < \eta_s < 1/(2\mu)$, every $\norm{\bar g_s}$ at most $G$ and a starting value $R_0 \ge Z_{t_0}$, the recipe's betting envelope and its discrete-mixture and stitching envelopes in each of their forms are recursive envelopes with $\mathcal T_t$ nondecreasing in each argument.
Suppose TD(0) uses linear features and transitions sampled independently from the stationary distribution, with $\mu > 0$, stepsizes $0 < \eta_s < 1/(2\mu)$, every update direction of norm at most $G$ and a starting value $R_0 \ge Z_{t_0}$.
Then the recipe's betting envelope and its stitching envelope in each of its three forms are recursive envelopes with $\mathcal T_t$ nondecreasing in each argument.
\end{proposition}

Theorem~\ref{thm:recipe} therefore partitions each of them.
The partition uses no convexity.
It holds for any conditional mean $\tilde g_s$ of $\bar g_s$, with the curvature slack taken as $\kappa_s = 2\eta_s(\ip{\tilde g_s}{x_s - x^\star} - \mu Z_s)$, which is the slack of Section~\ref{sec:ledger} when $\tilde g_s \in \partial f(x_s)$ and is nonnegative under the restricted secant inequality.
For TD(0) with linear features and transitions sampled independently from the stationary distribution, the update direction has conditional mean equal to a fixed matrix applied to $x_s - x^\star$, with $x_s$ the parameter and $x^\star$ its fixed point.
The restricted secant inequality holds there when $\mu$ is at most the smallest eigenvalue of that matrix's symmetric part.
On an unprojected TD(0) run, the partition has no projection component.
For the recipe's envelopes in the restricted-secant case, the natural weights in the clock ratio of Corollary~\ref{cor:recipe} (Appendix~\ref{app:closure}) are $\nu_s = \norm{\bar g_s}^2$, the factor of their variance sums.
Section~\ref{sec:recipe-measurements} measures the partition and the corollary's factor $\zeta$ for the recipe's envelopes on its own ridge problem.

\subsection{The recipe's envelopes on its own problems}\label{sec:recipe-measurements}

The recipe is measured on its two published problems \cite{bonnerjee2026general}.
The first is projected SGD on a ridge problem in dimension $5$ with stepsize $2.2/(\mu(t+32))$.
The second is TD(0) with tabular features on the slippery $4\times4$ FrozenLake grid under the uniform policy, with transitions drawn independently from the stationary distribution of the chain that restarts from the start state after each episode.
Each optimum has a closed form or solves a linear system.
On the ridge problem, the recipe's envelopes for SGD (betting over a window of $32$ past iterates, a discrete mixture, and stitching) are computed on $20$ seeds to $10^{6}$ iterations and on $4$ of them to $10^{7}$.
At $t = 10^{3}$, $10^{4}$, $10^{5}$ and $10^{6}$, the seed medians of the betting envelope lie within $8\%$ of the values printed by the recipe (Table~\ref{tab:recipe-ridge}).
At $t = 10^{7}$, the betting envelope's median over the four longer runs lies within $1\%$ of the printed value.
No envelope falls below the realized error at any step of any seed.
At every step, the betting envelope is the smallest of the three.

Each envelope's gap to the realized error partitions as in Theorem~\ref{thm:recipe}.
From $t = 10^{4}$ on, the substitution component accounts for between $76\%$ and $97\%$ of each gap.
The medians of that share over the $20$ seeds and the checkpoints lie between $88\%$ and $92\%$ for the five envelope constructions: the betting envelope, the mixture envelope and the stitching envelope, the last two with the sums of the recipe's text and with sub-gamma sums.
The directional and boundary components share the remainder.
The curvature and projection components vanish, since the problem's curvature is isotropic and its projection ball never binds (Appendix~\ref{app:values}).
From $t = 10^{4}$ on, the initialization component stays below $10^{-6}$ of each gap, since it decays as $1/A_t$.
Each boundary is the latent one times a factor $\zeta$ and the square root of a clock ratio (Appendix~\ref{app:closure}).
With the weights $\nu_s = \norm{\bar g_s}^2$, the factor $\zeta$ of Corollary~\ref{cor:recipe} lies between $0.67$ and $1.2$ at every checkpoint of every seed from $t = 10^{4}$ on, for each of the five constructions, so each boundary inflates by the square root of its own clock ratio to within that factor.
Table~\ref{tab:recipe-ridge} gives both ranges at each reported checkpoint.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{On the ridge problem of the recipe, the betting envelope reproduces the printed values within $8\%$, as do the mixture and stitching envelopes under sub-gamma sums.}
The last two rows give the range, over seeds and the five envelope constructions, of the substitution component's share of each envelope's gap and of the factor $\zeta$ of Corollary~\ref{cor:recipe}.}
\label{tab:recipe-ridge}
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Iteration $t$ & $10^{3}$ & $10^{4}$ & $10^{5}$ & $10^{6}$ & $10^{7}$ \\
\midrule
realized error & $2.97\times10^{-3}$ & $3.60\times10^{-4}$ & $4.45\times10^{-5}$ & $3.20\times10^{-6}$ & $3.02\times10^{-7}$ \\
betting envelope & $6.69$ & $0.0931$ & $1.95\times10^{-3}$ & $1.45\times10^{-4}$ & $1.50\times10^{-5}$ \\
betting envelope, printed & $6.79$ & $0.0869$ & $1.89\times10^{-3}$ & $1.44\times10^{-4}$ & $1.49\times10^{-5}$ \\
mixture, sums of the recipe's text & $6.75$ & $0.0994$ & $2.82\times10^{-3}$ & $1.81\times10^{-4}$ & $1.61\times10^{-5}$ \\
mixture, sub-gamma sums & $7.47$ & $0.120$ & $3.49\times10^{-3}$ & $2.00\times10^{-4}$ & $1.67\times10^{-5}$ \\
mixture, printed & $6.93$ & $0.116$ & $3.40\times10^{-3}$ & $1.97\times10^{-4}$ & $1.65\times10^{-5}$ \\
stitching, sums of the recipe's text & $7.99$ & $0.116$ & $3.45\times10^{-3}$ & $2.19\times10^{-4}$ & $1.92\times10^{-5}$ \\
stitching, sub-gamma sums & $8.33$ & $0.144$ & $4.30\times10^{-3}$ & $2.43\times10^{-4}$ & $1.99\times10^{-5}$ \\
stitching, printed & $8.23$ & $0.141$ & $4.19\times10^{-3}$ & $2.39\times10^{-4}$ & $1.97\times10^{-5}$ \\
candidate-indexed certificate & $0.414$ & $7.64\times10^{-3}$ & $3.56\times10^{-4}$ & $2.80\times10^{-5}$ & $2.66\times10^{-6}$ \\
substitution share of each gap & $96$--$99\%$ & $92$--$97\%$ & $81$--$94\%$ & $77$--$92\%$ & $79$--$90\%$ \\
factor $\zeta$ & $0.65$--$1.16$ & $0.68$--$1.18$ & $0.83$--$1.09$ & $0.95$--$1.03$ & $1.00$--$1.02$ \\
\bottomrule
\end{tabular}

\end{table}

On FrozenLake, every TD(0) update direction has norm at most $1$, with equality attained (Appendix~\ref{app:values}).
The betting and stitching envelopes are therefore computed under $G = 1$ to $t = 10^{6}$.
The betting envelope is also computed under $G = 21.9$, the constant of the recipe's mixture envelope.
No envelope falls below the realized error at any step of the $10$ seeds under either bound (Table~\ref{tab:recipe-td}).
The recipe draws one run of its FrozenLake envelopes in a figure and states no gradient bound for its betting and stitching envelopes.
Its text puts the betting envelope $52\%$ below the stitching envelope at $t = 10^{4}$.
At $t = 10^{4}$ and under $G = 1$, the betting envelope lies $39\%$ below the stitching envelope under sub-gamma sums, in seed medians.
Under the looser running-maximum form of those sums, also stated by the recipe (Appendix~\ref{app:proofs}), it lies $46\%$ below in seed medians and $43$ to $52\%$ below over the $10$ seeds.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{On TD(0), at $t = 10^{3}$, the seed median of every recipe envelope computed exceeds $11$, a bound on the squared distance known before the run.}
Under $G = 21.9$, the betting envelope stays above that bound through $t = 10^{5}$.}
\label{tab:recipe-td}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Iteration $t$ & $10^{3}$ & $10^{4}$ & $10^{5}$ & $10^{6}$ \\
\midrule
realized error & $0.130$ & $7.04\times10^{-3}$ & $4.82\times10^{-4}$ & $5.02\times10^{-5}$ \\
betting envelope, $G = 1$ & $29.2$ & $2.32$ & $0.101$ & $9.64\times10^{-3}$ \\
betting envelope, $G = 21.9$ & $637$ & $119$ & $12.2$ & $0.122$ \\
stitching, sub-gamma sums, $G = 1$ & $29.6$ & $3.80$ & $0.170$ & $0.0116$ \\
stitching, running-maximum sums, $G = 1$ & $29.9$ & $4.26$ & $0.191$ & $0.0129$ \\
candidate-indexed certificate & $9.24$ & $0.769$ & $0.0319$ & $2.61\times10^{-3}$ \\
\bottomrule
\end{tabular}

\end{table}

The candidate-indexed certificate is computed on the same trajectories (Figure~\ref{fig:recipe}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-recipe-envelopes.pdf}
\caption{\textbf{On both problems of the recipe and on forest cover, the candidate-indexed certificate ends several times below every recipe envelope measured.}
Left: the ridge problem of the recipe, seed medians with the $10$th to $90$th percentile band.
Middle: TD(0) on FrozenLake under the gradient bound $G = 1$, seed medians with the $10$th to $90$th percentile band.
Right: the forest-cover run at $b = 256$ of Figure~\ref{fig:covertype}, with the empirical-Bernstein certificate on the same trajectory and the candidate-indexed certificate indexed by gradient evaluations (solid) and by steps (dashed).
Each curve except the realized error bounds the squared distance of the last iterate from $x^\star$, at level $\alpha = 0.05$ on the left and middle and $\alpha = 0.01$ on the right.
On the left and right, the mixture and stitching curves use the sums of the recipe's text.
In the middle, the stitching curve uses sub-gamma sums.}
\label{fig:recipe}
\end{figure}

On the ridge problem, the certificate of the last iterate lies below the betting envelope at every checkpoint from $t = 10^{3}$.
The seed-median factors are $16$, $12$, $5.5$ and $5.2$ at $t = 10^{3}$, $10^{4}$, $10^{5}$ and $10^{6}$.
At $t = 10^{7}$, the median factor over the four longer runs is $5.6$.
At $t = 10^{6}$, the median over seeds of the ratio of the certificate to the realized error, the squared distance $Z_{t+1}$, is $9.4$.

On FrozenLake under $G = 1$, the seed-median factors are $3.2$, $3.0$, $3.3$ and $3.7$ at $t = 10^{3}$, $10^{4}$, $10^{5}$ and $10^{6}$.
At $t = 10^{3}$ and on every seed, the betting envelope stands above $11$, an a priori bound on $Z_s$ to which the envelopes are not confined, so there it certifies nothing beyond that bound (Appendix~\ref{app:values}).
The certificate's seed median there is $9.24$.
On $3$ of the $10$ seeds, it also stands above $11$.
On FrozenLake, the certificate does not read $G$: its cap $\Lambda_s$ uses its own predictable bound on each gradient, which is at least $1$.
With $G = 21.9$, the seed-median factors lie between $47$ and $384$.
Under that value of $G$, the betting envelope stands above $11$ through $t = 10^{5}$.
On both problems, the certificate's median falls by more than a factor of $10$ over each decade of $t$ between reported checkpoints (Tables~\ref{tab:recipe-ridge} and~\ref{tab:recipe-td}).

On the ridge problem, each entry of Table~\ref{tab:recipe-ridge} above the last two rows, apart from the three rows marked printed, is a median over $20$ seeds to $10^{6}$ and over $4$ of them at $10^{7}$.
The ridge envelopes start from the recipe's $R_0 = G^2/\mu^2$.
The recipe's printed ridge values come from one run.
Under the sums stated in the recipe's text, the mixture and stitching envelopes fall up to $18\%$ below the printed values.
On TD(0), each entry of Table~\ref{tab:recipe-td} is a median over $10$ seeds.

\FloatBarrier
\section{The averaged-side ledger}\label{sec:averaged}

This appendix extends Section~\ref{sec:ledger}.

The averaged side admits an identity for arbitrary weights and stepsizes.
It is the exact, pathwise form of the weighted telescoping behind averaged-side analyses \cite{lacoste2012simpler,guo2020revisiting}, and it keeps and names every term bounded or dropped in such an analysis, among them the per-step leak, the coefficient of $Z_s$ that these analyses bound above by zero.

\begin{theorem}[General-weights leak identity]\label{thm:leak}
Let $\{w_s\}_{s\ge t_0}$ be positive deterministic weights and $\{\eta_s\}$ positive predictable stepsizes, and set $\lambda_s = \frac{w_s(1-\mu\eta_s)}{2\eta_s} - \frac{w_{s-1}}{2\eta_{s-1}}$ with the convention $\frac{w_{t_0-1}}{2\eta_{t_0-1}} = 0$.
Then for every $T \ge t_0$,
\begin{equation}\label{eq:leak}
\sum_{s=t_0}^{T} w_sD_s
\;=\; \sum_{s=t_0}^{T} \lambda_sZ_s \;-\; \frac{w_T}{2\eta_T}Z_{T+1}
\;+\; \sum_{s=t_0}^{T} w_s\ip{\bar\xi_s}{x^\star - x_s}
\;+\; \frac12\sum_{s=t_0}^{T} w_s\eta_s\norm{\bar g_s}^2
\;-\; \sum_{s=t_0}^{T} w_s\psi_s
\;-\; \sum_{s=t_0}^{T} \frac{w_s}{2\eta_s}P_s
\end{equation}
\end{theorem}

\begin{corollary}[The zero-leak family]\label{cor:zeroleak}
Given stepsizes with $\mu\eta_s < 1$ for $s > t_0$, $\lambda_s = 0$ for all $s > t_0$ exactly when $w_s = w_{s-1}\,\frac{\eta_s}{\eta_{s-1}(1-\mu\eta_s)}$, which determines the weights up to scale.
For $\eta_s = 2/(\mu(s+1))$, the solution is $w_s \propto s$. For this stepsize and $w_s = s$, the initialization coefficient is $\lambda_{t_0} = \tfrac{\mu t_0(t_0-1)}{4}$.
\end{corollary}

The zero-leak recursion is the classical one: its solutions are the averaging weights of \cite{kulunchakov2020estimate} with $\mu\eta_s$ as the per-step contraction, chosen there so that the weighted sum telescopes.
At the stepsize $2/(\mu(s+1))$, they are the linearly increasing weights of \cite{lacoste2012simpler}.
At that stepsize and $w_s = s$, the identity \eqref{eq:leak} reduces to the averaged-side decomposition relaxed by the certificate of \cite{aolaritei2026trajectory}, with every relaxed term named.

The averaged-side certificate's gap has analogues of the initialization, projection, substitution and boundary components of the distance side, formed from the terms of \eqref{eq:leak} with $w_s = s$.
Its curvature component reduces to the Bregman part $S_t^{-1}\sum_s s\psi_s$.
The averaging (Jensen) term, a rounding term from replacing the gradient-energy weight $s/(s+1)$ by one, and the discarded terminal term have no distance-side analogue:
\[
S_t^{-1}\sum_s sD_s - \bigl(f(\bar x_t) - f(x^\star)\bigr)
\qquad
S_t^{-1}\sum_s \frac{\norm{\bar g_s}^2}{\mu(s+1)}
\qquad
\frac{\mu}{4S_t}\,t(t+1)Z_{t+1}
\]

\begin{corollary}[Uniform weights]\label{cor:uniform}
For $w_s \equiv 1$ and $\eta_s = 2/(\mu(s+1))$, the leak is constant: $\lambda_s = -\mu/4$ for every $s > t_0$.
The identity then reads $\sum_s D_s = \tfrac{\mu(t_0-1)}{4}Z_{t_0} - \tfrac{\mu}{4}\sum_{s>t_0} Z_s - \tfrac{\mu(T+1)}{4}Z_{T+1} + \sum_s\ip{\bar\xi_s}{x^\star-x_s} + \sum_s \tfrac{\norm{\bar g_s}^2}{\mu(s+1)} - \sum_s\psi_s - \sum_s\tfrac{\mu(s+1)}{4}P_s$.
Its gradient-energy sum equals $\tfrac{1}{\mu}\,S_H$ times the mean of $\norm{\bar g_s}^2$ with weights $(s+1)^{-1}$, where $S_H = \sum_{s=t_0}^{T}(s+1)^{-1} = \log T + O(1)$.
\end{corollary}

As in the classical analysis of uniform averaging \cite{lacoste2012simpler}, the logarithmic factor enters through the harmonic gradient-energy sum, an observable term.
The constant leak is the term bounded by zero and dropped in weighted analyses \cite{guo2020revisiting}; the identity keeps its accumulation $-\tfrac{\mu}{4}\sum_s Z_s$ as a favorable latent term.

The derivation of the averaged-side certificate of \cite{aolaritei2026trajectory} drops the negative terminal summand $-\tfrac{\mu}{4S_t}\,t(t+1)Z_{t+1}$; any computable lower bound on $Z_{t+1}$ restores part of that summand with validity intact.

\begin{proposition}[Terminal recovery]\label{prop:terminal}
Suppose $f$ is differentiable with $L$-Lipschitz gradient on $\mathcal X$ and $x^\star$ lies in the interior of $\mathcal X$.
Let $\widehat U^{\mathrm{sub}}_t$ be an upper confidence sequence for the weighted-average suboptimality whose derivation from the case $w_s = s$, $\eta_s = 2/(\mu(s+1))$ of \eqref{eq:leak} discards the negative terminal term $-\tfrac{\mu}{4S_t}t(t+1)Z_{t+1}$.
Then $\mathrm{LB}_t = \norm{\nabla f(x_{t+1})}^2/L^2$ satisfies $0 \le \mathrm{LB}_t \le Z_{t+1}$.
The corrected sequence $\widehat U^{\mathrm{sub}\prime}_t = \widehat U^{\mathrm{sub}}_t - \tfrac{\mu}{4S_t}\,t(t+1)\,\mathrm{LB}_t$ is again an upper confidence sequence on the same event, pointwise no larger.
\end{proposition}

The recovery needs a smoothness constant, an interior optimizer, and the exact gradient at $x_{t+1}$, which can be evaluated on a finite pool or for a known objective.
Its gain stays small while the envelope substitution is much larger than the discarded terminal term: on the observable certificates measured, the recovery returns at most $4.5\%$ of the averaged-side gap.
Section~\ref{sec:terminalmap} maps where the recovery is worth applying.
Where exact gradients can be evaluated, strong convexity also bounds the weighted-average suboptimality without a confidence sequence: $f(\bar x_t) - f(x^\star) \le \norm{\nabla f(\bar x_t)}^2/(2\mu)$.

\subsection{The terminal-recovery regime map}\label{sec:terminalmap}

The grid of Figure~\ref{fig:terminalmap} spans three smooth problems (the quadratic, the logistic pool, and ridge logistic on the full forest-cover pool), the minibatch sizes $b \in \{32, 256\}$ and two starting envelopes, $R_0 = 8/\mu$ (protocol) and $R_0 = G^2/\mu^2$ (loose).
Every run uses the matched stepsize $2/(\mu(s+1))$, at which the linear weights $w_s = s$ have zero leak (Corollary~\ref{cor:zeroleak}), over $40{,}000$ steps on the two synthetic problems and $20{,}000$ on ridge logistic.
Across the grid, with three seeds per configuration, the fraction of the averaged-side gap that the recovery of Proposition~\ref{prop:terminal} returns on the observable certificates never reaches $5\%$.
The maximum over all runs and checkpoints is $4.45\%$, for the empirical-Bernstein certificate on the logistic pool at $b = 256$.
The sub-Gaussian certificate never recovers more than $0.33\%$.
Substituting the true distance into the boundary, an oracle construction that removes the envelope substitution, lifts the same recovery to as much as $18.0\%$ of the gap at the recorded checkpoints and $11.9\%$ at the horizon on the logistic pool.
On the other two problems, it reaches no more than $2.3\%$ at the recorded checkpoints.
The recovery costs no validity wherever it applies, but its worth is concentrated where the lower bound $\mathrm{LB}_t$, computed here from the exact gradient of each problem's objective, tracks the true distance.
At the recorded checkpoints, the per-problem medians of the ratio of that lower bound to the true distance are $0.95$ on the logistic pool against $0.02$ on the quadratic and $0.27$ on forest-cover ridge logistic, the last two held loose by the $L^2$ conditioning penalty in the bound.
Raw and corrected coverage hold at every checkpoint, on every run and certificate variant.
The hinge protocol itself sits outside the proposition's smoothness hypothesis, so the regime map's real-data problem is ridge logistic on the same forest-cover pool.

\begin{figure}[h]
\centering
\includegraphics[width=0.9\textwidth]{figures/certificate-terminal-recovery.pdf}
\caption{\textbf{Terminal recovery is worth at most $4.5\%$ of the averaged-side gap on the observable certificates at every recorded checkpoint of the regime grid.}
With the true distance substituted into the boundary, which removes the envelope substitution, it is worth up to $18\%$ of the averaged-side gap at the recorded checkpoints.
Each marker is one seed's maximum recovered fraction of the averaged-side certificate-to-truth gap over its recorded checkpoints, for the observable sub-Gaussian and empirical-Bernstein (EB) certificates and for their oracle variants, which read the true distance.
On the quadratic rows, the seeds' markers nearly coincide.
The grid spans three smooth problems (the quadratic, the logistic pool, and ridge logistic on the forest-cover pool), two minibatch sizes, and two starting envelopes, $R_0 = 8/\mu$ (protocol) and $R_0 = G^2/\mu^2$ (loose), at the matched stepsize, over $40{,}000$ steps on the two synthetic problems and $20{,}000$ on ridge logistic.}
\label{fig:terminalmap}
\end{figure}

\FloatBarrier
\section{The conservatism relation and recursive envelopes}\label{app:closure}

This appendix states the relation between a certificate and its own past values, closes it into a prediction, extends it to every recursive envelope and measures it along a run.

\subsection{The relation}\label{sec:selfinflation}

For the certificate \eqref{eq:Uhat}, the directional component of Theorem~\ref{thm:recipe} vanishes, and the ledger has five components.

\begin{corollary}[Distance certificate ledger]\label{cor:distledger}
For every $t \ge t_0$,
\begin{equation}\label{eq:distledger}
\widehat U_{t+1} - Z_{t+1}
\;=\; \underbrace{\frac{R_0 - Z_{t_0}}{A_t}}_{\textup{initialization}}
+ \underbrace{\frac{1}{A_t}\sum_{s=t_0}^t A_s\kappa_s}_{\textup{curvature}}
+ \underbrace{\frac{1}{A_t}\sum_{s=t_0}^t A_sP_s}_{\textup{projection}}
+ \underbrace{\frac{4\,\mathfrak H_\alpha(\widehat V_t) - 4\,\mathfrak H_\alpha(V_t)}{A_t}}_{\textup{substitution}}
+ \underbrace{\frac{4\,\mathfrak H_\alpha(V_t) - \bar X_t}{A_t}}_{\textup{boundary}}
\end{equation}
The first three components are nonnegative; the substitution component is nonnegative on the certificate's coverage event $\{Z_s \le R_s \text{ for all } t_0 \le s \le t\}$.
\end{corollary}

The substitution component of \eqref{eq:distledger} has a fixed-point structure: the certificate's conservatism enters its own clock.
That structure is an exact identity, stated for the certificate \eqref{eq:Uhat} in Theorem~\ref{thm:selfinflation} and for every recursive envelope in Corollary~\ref{cor:recipe}.

The relation is stated in six ratios formed at a fixed $t$ with $Z_{t+1} > 0$ and $V_t > 0$: four divide a quantity of \eqref{eq:distledger} by the realized error, and two compare the certificate's clock and boundary with the latent ones.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Ratio & Definition & Reads as \\
\midrule
$\rho$ & $\widehat U_{t+1}/Z_{t+1}$ & the certificate's conservatism \\
$\gamma$ & (initialization $+$ curvature $+$ projection)$/Z_{t+1}$ & the problem-side slack \\
$\xi$ & $\bar X_t/(A_tZ_{t+1})$ & the realized noise \\
$\beta$ & $4\mathfrak H_\alpha(V_t)/(A_tZ_{t+1})$ & the boundary at the latent clock \\
$\bar\rho$ & $\widehat V_t/V_t$ & the clock ratio \\
$\zeta$ & $\mathfrak H_\alpha(\widehat V_t)/\bigl(\sqrt{\bar\rho}\,\mathfrak H_\alpha(V_t)\bigr)$ & the stitching correction \\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Conservatism relation]\label{thm:selfinflation}
With the ratios of the table above, at every $t$ with $Z_{t+1} > 0$ and $V_t > 0$,
\begin{equation}\label{eq:selfinflation}
\rho \;=\; 1 + \gamma - \xi + \zeta\,\sqrt{\bar\rho}\,\beta
\end{equation}
\end{theorem}

The proof divides \eqref{eq:distledger} by $Z_{t+1}$ (Appendix~\ref{app:proofs}).

The clock ratio $\bar\rho$ is a clock-weighted historical average of the per-step envelope ratios $R_s/Z_s$ whenever every $Z_s$ is positive, so \eqref{eq:selfinflation} says the boundary inflates by the square root of past conservatism, up to the explicitly computable correction $\zeta$.
The product $\zeta\sqrt{\bar\rho}$, the boundary over the latent boundary, is the feedback factor.
If $\mathfrak H_\alpha(v)$ were proportional to $\sqrt v$, $\zeta$ would equal $1$; the floor $v_{\mathrm{eff}} = \max\{v,1\}$ and the logarithmic stitching terms of \eqref{eq:stitched} move it away from $1$.

Any construction that reaches validity by substituting its own envelope into its variance clock feeds on itself in this way, if its boundary grows as the square root of that clock up to logarithmic factors.
Where its past values were $r$ times too large on average, its boundary is about $\sqrt r$ times too large now.

\subsection{Closure and recursive envelopes}\label{sec:relationclosure}

\begin{proposition}[Closure and drift]\label{prop:closure}
Assume $q = 1+\gamma-\xi \ge 0$ and let $\hat\rho$ be the largest nonnegative solution of $x - \zeta\beta\sqrt{x} - q = 0$, so $\sqrt{\hat\rho} = \tfrac12\bigl(\zeta\beta + \sqrt{\zeta^2\beta^2 + 4q}\bigr)$.
Write $\omega = \rho/\bar\rho$ for the clock drift and $u = 4q/(\zeta\beta)^2$.
Then
\begin{equation}\label{eq:closure}
\frac{\hat\rho}{\rho\,\omega} \;=\; \Bigl(1 - \frac{q}{\rho}\Bigr)^{2} \;+\; 2\,\theta(u)\,\frac{q}{\rho}\,\frac{\bar\rho}{\rho},
\qquad \theta(u) = \frac12 + \frac{1}{\sqrt{1+u}+1} \in \Bigl(\tfrac12,\, 1\Bigr]
\end{equation}
so in the boundary-dominant regime, where $q/\rho \to 0$ with $\bar\rho/\rho$ bounded, the closed prediction differs from the truth by exactly the drift: $\hat\rho/(\rho\omega) \to 1$.
\end{proposition}

The closed form is the fixed point solved by inductive high-probability analyses of SGD when a bound's own value enters the variance of the martingale controlled by that bound \cite{rakhlin2011making}, a self-reference known as the chicken-and-egg phenomenon \cite{harvey2019tight}.
In those analyses, the fixed point turns a worst-case inequality into an explicit bound.
Along a realized run, the same fixed point turns the identity \eqref{eq:selfinflation}, with $\bar\rho$ replaced by $\rho$, into the prediction $\hat\rho$ of Proposition~\ref{prop:closure}.

Dividing \eqref{eq:recipe} by $Z_{t+1}$ gives the conservatism relation of every recursive envelope.
Its clock ratio is formed with weights $\nu_s \ge 0$ fixed by the observed run,
\[
\bar\rho \;=\; \frac{\sum_{s=t_0}^t \nu_sA_s^2\eta_s^2\widetilde R_s}{\sum_{s=t_0}^t \nu_sA_s^2\eta_s^2 Z_s}
\]

\begin{corollary}[Conservatism relation of a recursive envelope]\label{cor:recipe}
At every $t \ge t_0$ at which $Z_{t+1}$, $\mathfrak U^{\mathrm{lat}}_t$ and both sums in $\bar\rho$ are positive, a recursive envelope satisfies \eqref{eq:selfinflation} with $\rho = \widetilde R_{t+1}/Z_{t+1}$, with $\gamma$ and $\xi$ as in Theorem~\ref{thm:selfinflation}, and with $\beta = \mathfrak U^{\mathrm{lat}}_t/(A_tZ_{t+1})$, $\bar\rho$ as above and $\zeta = \mathfrak U_t/\bigl(\sqrt{\bar\rho}\,\mathfrak U^{\mathrm{lat}}_t\bigr)$.
\end{corollary}

With $\nu_s \equiv \sigma^2/b$, the certificate \eqref{eq:Uhat} gives back Theorem~\ref{thm:selfinflation}.
The relation holds for any weights, because $\zeta$ absorbs the difference between the growth of the boundary and the square root of the clock ratio.
Its content for a given construction is the size of $\zeta$.
A boundary that reads only observable processes, with no certified envelope in its clock or in a range process, has no substitution component, so Corollary~\ref{cor:recipe} gives \eqref{eq:selfinflation} with the feedback factor $\zeta\sqrt{\bar\rho} = 1$.
Such boundaries exist for observed increments, but those of the noise sum are unobserved (Appendix~\ref{app:related}).

\subsection{The conservatism relation along a run}\label{sec:relationrun}

\begin{figure}[t]
\centering
\includegraphics[width=0.75\textwidth]{figures/certificate-self-inflation.pdf}
\caption{\textbf{The substitution component tracks the conservatism relation with $\zeta = 1$ over three decades.}
The sub-Gaussian certificate's measured substitution component (solid) against $(\sqrt{\bar\rho}-1)$ times the boundary at the latent clock (dashed, the relation with $\zeta = 1$) on the quadratic (left) and the logistic pool (right) at $b=32$, with their ratio below.
From $t=40$ on, the last three decades of each run, the ratio stays within $1.014$--$1.028$ and $1.008$--$1.031$ respectively; before $t=40$ (shaded), it reaches $1.045$ and $1.133$.
The excess over one comes from the stitching correction $\zeta$ of Theorem~\ref{thm:selfinflation}.}
\label{fig:selfinflation}
\end{figure}

The closure of Proposition~\ref{prop:closure}, supplied with the measured drift, recovers the measured conservatism to three decimals at the median.
At the recorded checkpoints of the runs of Figure~\ref{fig:selfinflation} from $t=40$ on, the ratio $\hat\rho/(\rho\omega)$ has median $1.000$ on both problems and interdecile range $[0.961, 1.000]$ on the quadratic, while the drift itself spans $0.56$--$101$ there, so nearly all of the closure's error is the drift.
Over the same checkpoints, the sub-Gaussian certificate's substitution component stays within a few percent of $(\sqrt{\bar\rho}-1)$ times the boundary at the latent clock; the stitching correction $\zeta$ accounts for the excess (Figure~\ref{fig:selfinflation}).

The relation's exactness is strictly in sample.
A direct test, its protocol and thresholds fixed before any run, checks whether the closure also forecasts.
Fitting the closure inputs on a run prefix, extrapolating them to the horizon, and solving the fixed point predicts the final conservatism ratio poorly.
Across $59$ runs of the sub-Gaussian certificate, spanning both synthetic problems, the forest-cover protocol, four minibatch sizes, and three schedules of the $c/(\mu t)$ family, the prediction's median error at the $10\%$ prefix is $0.47$ decades.
At that prefix, the persistence forecast, the ratio read off at the prefix end, beats the extrapolation on $79.7\%$ of runs (Table~\ref{tab:forecast}).
The thresholds fixed in advance count the closure's forecast as failing at a median error above half a decade at the $10\%$ prefix, or when persistence is ahead on most runs.
The second condition is met and the first is not.
The relation itself holds at every checkpoint; in sample, the per-run median closure ratios all lie in $[0.995, 1.001]$.
The failure lies in the inputs: extrapolated from the $10\%$ prefix, $q = 1+\gamma-\xi$ is negative on $30$ of the $59$ runs (there the forecast sets it to zero), so the log-linear trends fitted on a prefix do not extend to the horizon.
The drift, another fitted input, ranges from $0.294$ to $177$ across runs and checkpoints.
With the binary indicators standardized as well, both failure conditions are met (Appendix~\ref{app:values}).

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At every prefix fraction, the sub-Gaussian certificate's conservatism ratio read at the prefix end forecasts its final value with the smallest median error.}
It beats the closure with fitted drift on most runs at each prefix fraction.
For each prefix forecaster, one row gives the median over runs of $\lvert\log_{10}(\rho_{\mathrm{pred}}/\rho_T)\rvert$, in decades, with $\rho$ the certificate divided by the realized squared distance.
The row beneath gives the interquartile range of the same error.}
\label{tab:forecast}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Prefix fraction & $2\%$ & $5\%$ & $10\%$ & $20\%$ \\
\midrule
closure $+$ fitted drift & $0.91$ & $0.51$ & $0.47$ & $0.34$ \\
\quad interquartile range & $0.39$--$1.37$ & $0.18$--$0.91$ & $0.19$--$0.74$ & $0.17$--$0.50$ \\
persistence (read $\rho$ at the prefix) & $0.15$ & $0.19$ & $0.18$ & $0.21$ \\
\quad interquartile range & $0.06$--$0.36$ & $0.09$--$0.34$ & $0.09$--$0.29$ & $0.10$--$0.34$ \\
closure without drift & $1.18$ & $0.77$ & $0.52$ & $0.45$ \\
\quad interquartile range & $0.68$--$1.78$ & $0.38$--$1.59$ & $0.16$--$1.08$ & $0.24$--$0.76$ \\
\midrule
runs where the closure with fitted drift beats persistence & $8\%$ & $27\%$ & $20\%$ & $36\%$ \\
\bottomrule
\end{tabular}

\end{table}

The closure without drift has a larger median error than the closure with fitted drift at every prefix fraction.
Neither extrapolating variant approaches persistence.
Nine of the $59$ runs are on forest cover.
On those, the closure with fitted drift is ahead on seven at the $20\%$ prefix, with median error $0.10$ decades against $0.11$ for persistence.
At the shorter prefixes, it trails persistence.
With the binary indicators standardized as well, it trails at every prefix (Appendix~\ref{app:values}).

\enlargethispage{\baselineskip}
The ledger itself runs as a monitor.
Along a run whose optimizer and mean gradients are known, every component of \eqref{eq:distledger} is a number at each checkpoint.
Because \eqref{eq:selfinflation} holds among them, a run can attribute its certificate's conservatism while it accrues.

\section{Further measurements}\label{app:measurements}

This appendix extends Section~\ref{sec:experiments}.

\subsection{Reproduction of the source's measurements}\label{sec:sourcerepro}

On forest cover, the source appends a bias term and standardizes the dense features to zero mean and unit variance.
The runs here do the same, reading the dense features as the $10$ non-binary ones and leaving the $44$ binary indicators as they are.
Unless stated otherwise, every forest-cover value of this paper is measured with this preprocessing, and Appendix~\ref{app:values} gives values with the binary indicators standardized as well.

Five of six forest-cover numbers printed by the source reproduce under the ledger's own instrumentation, within margins fixed before the runs.
Three are stopping counts at $b = 256$, for the two certificates and for the worst-case bound.
A stopping count is the number of gradient evaluations, $b$ per iteration, at which a bound on the averaged side first certifies a suboptimality of $10^{-3}$.
The source calls these evaluations lookups.
Three are log-gap shares after $10^{7}$ gradient evaluations, at $b = 1$, $32$, and $1024$ \cite{aolaritei2026trajectory}.
The source's log-gap share is the fraction of the logarithmic gap between the worst-case bound and the realized suboptimality that is recovered by the empirical-Bernstein certificate.
At $b = 256$, the source reports stopping counts of $5.1\times10^{6}$ for the empirical-Bernstein certificate, $2.6\times10^{8}$ for the sub-Gaussian certificate, and $1.6\times10^{9}$ for the worst-case bound.
The counts measured here are $5.37\times10^{6}$, $2.70\times10^{8}$, and $1.6\times10^{9}$.
The empirical-Bernstein count is the median over three seeds, whose counts agree to within $0.2\%$; the sub-Gaussian count is read from one run, and the worst-case count from the worst-case bound's recursion, which involves no sampling.
The two certificates' counts lie $4$ to $5\%$ above the source's, inside their margin of $10\%$.
The worst-case count agrees to its two printed digits.
Each measured share is the median over three seeds.
At $b = 1$ and $b = 1024$, it lies within $0.004$ of the source's.
At $b = 32$, it misses its margin of $0.025$, at $0.405$ against the source's $0.436$.
The source's value comes from a single trajectory.
A follow-up over $102$ seeds, the three included, puts that share between $0.383$ and $0.461$, with eight seeds at or above the source's value.
The source reports improvements of two to three orders of magnitude over its own worst-case bounds at its larger minibatch sizes \cite{aolaritei2026trajectory}.
The same holds on the forest-cover runs of Figure~\ref{fig:covertype} at $b = 256$ and $1024$ (Section~\ref{sec:composition}).
The source's separability ordering under a shared worst-case bound reproduces as well.
On the averaged side at the horizon of $20{,}000$ iterations at $b = 256$, the most separable pool is certified $12.2$ times more tightly than the least by the empirical-Bernstein certificate (Figure~\ref{fig:separability}).
The ledger's component shares are therefore measured on the source's own construction.
With the binary indicators standardized as well, the worst-case count does not reproduce: at $1.6\times10^{9}$ gradient evaluations, the worst-case bound still certifies a suboptimality of $0.96$.
One run at each of $b = 1$, $32$, and $1024$ then gives a log-gap share more than $0.11$ above the source's (Appendix~\ref{app:values}).

Table~\ref{tab:loggap} gives the log-gap share at each minibatch size $b$, as reported by the source and as measured under the ledger's instrumentation.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At $10^{7}$ gradient evaluations, the median measured log-gap share lies within $0.025$ of the source's value at $b = 1$ and $b = 1024$ and outside that margin at $b = 32$.}
A dash marks a minibatch size not run or not reported.
The last row is read at each decomposition run's own budget: $10^{5}$, $5.1\times10^{6}$ and $1.02\times10^{7}$ gradient evaluations at $b = 1$, $256$ and $1024$.}
\label{tab:loggap}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Minibatch size $b$ & $1$ & $32$ & $256$ & $1024$ \\
\midrule
reported by the source at $10^{7}$ gradient evaluations & $0.248$ & $0.436$ & -- & $0.538$ \\
measured at $10^{7}$ gradient evaluations, median of three seeds & $0.249$ & $0.405$ & -- & $0.542$ \\
measured at $10^{7}$ gradient evaluations, range over the three seeds & $0.235$--$0.261$ & $0.383$--$0.422$ & -- & $0.518$--$0.561$ \\
measured in the forest-cover decomposition runs & $0.191$ & -- & $0.506$ & $0.567$ \\
\bottomrule
\end{tabular}

\end{table}

The $b=1$ run of Figure~\ref{fig:covertype} ends at $10^{5}$ gradient evaluations, $1\%$ of the source's budget.
Its pool is $50{,}000$ of the full pool's $581{,}012$ examples, drawn uniformly without replacement.
Across the $102$ seeds of the follow-up at $b = 32$, the averaged-side empirical-Bernstein certificate varies by $0.2\%$ at the end of the budget and the realized suboptimality by a factor $6.5$, so the spread of the share is that of the realized suboptimality.

\begin{figure}[h]
\centering
\includegraphics[width=\textwidth]{figures/certificate-separability.pdf}
\caption{\textbf{Under one shared worst-case bound, the empirical-Bernstein certificates and the realized errors order the three separability pools identically at the horizon.}
Certificates and realized errors for the distance (left) and averaged-side (right) measures on pools of increasing class separability, shading darkening with separability, with the shared worst-case bound.}
\label{fig:separability}
\end{figure}

\subsection{The composition of the gap run by run}\label{app:synthetic-composition}

On the three forest-cover runs of Figure~\ref{fig:covertype}, with $b = 1$, $256$ and $1024$ in this order, the substitution takes most of the gap between the empirical-Bernstein distance certificate and the truth at the horizon (Section~\ref{sec:composition}).
Among the other components, the boundary's share is $1\%$, $5\%$ and $5\%$.
The directional component's share is $2\%$, $3\%$ and $3\%$.
Curvature's share is $2\%$ and $3\%$ at the two larger minibatch sizes and below $1\%$ at $b = 1$.

In the split of Corollary~\ref{cor:exact-split} at the farthest optimum not excluded by the observations, most of the sub-Gaussian certificate's substitution is displacement on the eight of the nine decomposition runs whose farthest candidate lies inside the projection ball (Figure~\ref{fig:slack-nats}, top row, right bars; Figure~\ref{fig:exact}).
There the removable part is $12\%$ to $14\%$ of the sub-Gaussian certificate.
The empirical-Bernstein removable part is $9\%$ to $44\%$ of the empirical-Bernstein certificate at minibatch sizes of $256$ and above and $52\%$ to $87\%$ at $b = 1$, each range spanning the brackets of the exact certificate (Table~\ref{tab:exact} gives every run, those at $b = 32$ included).
At $b = 1$, and on the logistic pool at $b = 32$, most of the empirical-Bernstein certificate's substitution is removable.
On the quadratic at $b = 1$, the projection ball determines the farthest candidate, which passes every step's test.
There $71\%$ of the source's sub-Gaussian certificate is removable.

\begin{figure}[h]
\centering
\includegraphics[width=\textwidth]{figures/certificate-slack-nats.pdf}
\caption{\textbf{In the columns where the projection ball does not stop the farthest candidate, most of the sub-Gaussian certificate's substitution is displacement: a certificate with the same boundary can remove $13\%$ to $14\%$ of that certificate.}
Columns: the quadratic and the logistic pool at $b\in\{1,32,256\}$, over $120{,}000$, $40{,}000$ and $12{,}000$ steps, at the stepsize $2/(\mu(t+1))$.
Top and middle rows: the final sub-Gaussian and empirical-Bernstein distance certificates in nats (half the squared distance, unit covariance), each as two bars of equal height.
The left bar splits the certificate at the true optimizer $x^\star$ into the realized error and the components of Theorem~\ref{thm:recipe} (initialization and projection are too small to show).
The right bar splits it at the farthest candidate $\tilde x$ (Corollary~\ref{cor:exact-split}), with the bracket of the exact certificate of Theorem~\ref{thm:exact} cross-hatched (too thin to see for the sub-Gaussian certificate).
On the quadratic at $b=1$, the projection ball stops the farthest candidate of the sub-Gaussian test.
Bottom row: the distance certificates and the worst-case bound against the realized error; the sub-Gaussian certificate and the worst-case bound overlap at $b=1$.
Each left bar sums to its certificate exactly, by Theorem~\ref{thm:recipe}.}
\label{fig:slack-nats}
\end{figure}

\subsection{The exact certificates run by run}\label{app:exact-runs}

The exact certificates of Section~\ref{sec:exact-measurements} replay each decomposition run step by step from its seed.
Each step's test reads a candidate through quadratic forms in the candidate.
The supremum over the set of the last step's test, found along rays in a subspace of dimension at most three, gives the upper end of a bracket on the exact certificate.
The sub-Gaussian test and the projection ball read a candidate only through its distances to fixed points, so a farthest point from the last iterate lies in such a subspace through the last iterate.
For the empirical-Bernstein boundary, the computation of the upper end first enlarges the set of the last step's test to one whose membership depends on a candidate only through its distances to fixed points.
It bounds the clock, a quadratic in the candidate, by an isotropic quadratic with the largest eigenvalue of its curvature, and it bounds the range process by the triangle inequality through the distance to one point.
The farthest point of the exact set along a ray gives a lower end: it lies in the projection ball and passes every step's test, the last one included.
The supremum over the candidate-indexed set $C_t$ is bracketed in the same way, from the moment sums of Appendix~\ref{app:radius}.
Table~\ref{tab:exact} gives, for each run and each boundary, the source's certificate over its exact certificate, the removable part, and the exact certificate over the realized error, each spanning the bracket.
Every exact set holds $x^\star$ at every recorded checkpoint.
No lower end exceeds its source's certificate (Theorem~\ref{thm:exact}(ii)).

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Wherever the projection ball does not determine the farthest candidate, the ratio of the sub-Gaussian certificate to its exact certificate barely varies across runs, while the empirical-Bernstein ratio is largest at $b = 1$ on each problem.}
Each entry spans the bracket of the exact certificate at the horizon.
In each half, the columns are the source's certificate over the exact one, the removable part, which is their difference as a share of the source's certificate, and the exact certificate over the realized error.
An entry whose two ends print alike appears once.
The forest-cover run at $b = 1$ uses the $50{,}000$-example pool.}
\label{tab:exact}
\small
\begin{tabular}{@{}llcccccc@{}}
\toprule
 &  & \multicolumn{3}{c}{Sub-Gaussian} & \multicolumn{3}{c}{Empirical-Bernstein} \\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
Problem & $b$ & Source/exact & Removable (\%) & Exact/realized & Source/exact & Removable (\%) & Exact/realized \\
\midrule
quadratic & $1$ & $3.43$ & $71$ & $6.3\times10^{5}$ & $2.10$--$2.11$ & $52$--$53$ & $4.7\times10^{3}$ \\
 & $32$ & $1.16$ & $14$ & $1.1\times10^{6}$ & $1.72$--$1.75$ & $42$--$43$ & $422$--$429$ \\
 & $256$ & $1.16$ & $14$ & $1.6\times10^{6}$ & $1.36$--$1.39$ & $27$--$28$ & $335$--$343$ \\
logistic pool & $1$ & $1.14$--$1.15$ & $13$ & $3.6\times10^{3}$ & $6.88$--$7.57$ & $85$--$87$ & $55$--$61$ \\
 & $32$ & $1.15$ & $13$ & $2.4\times10^{3}$ & $1.92$--$2.30$ & $48$--$57$ & $21$--$25$ \\
 & $256$ & $1.14$--$1.15$ & $13$ & $1.7\times10^{3}$ & $1.21$--$1.80$ & $17$--$44$ & $11$--$17$ \\
forest cover & $1$ & $1.15$ & $13$ & $5.3\times10^{3}$ & $4.20$--$4.35$ & $76$--$77$ & $253$--$263$ \\
 & $256$ & $1.14$--$1.15$ & $13$ & $8.8\times10^{3}$ & $1.15$--$1.39$ & $13$--$28$ & $156$--$189$ \\
 & $1024$ & $1.14$--$1.15$ & $12$--$13$ & $7.8\times10^{3}$--$7.9\times10^{3}$ & $1.09$--$1.33$ & $9$--$25$ & $136$--$165$ \\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier
\subsection{A reading of the source-to-exact ratio}\label{app:seven-sixths}

On the eight runs of Section~\ref{sec:exact-measurements} whose farthest candidate lies inside the projection ball, the ratio of the source's sub-Gaussian certificate to its exact certificate sits near $7/6$.
The algebra of Theorem~\ref{thm:selfinflation}, run at the farthest candidate $\tilde x$ in place of $x^\star$, gives the ratio $r$ of the two certificates with the clock ratio measured against $\tilde x$, $\tilde\rho = \sum_s A_s^2\eta_s^2\widetilde R_s/\sum_s A_s^2\eta_s^2\norm{x_s - \tilde x}^2$, in place of $\bar\rho$.
Suppose the envelope decays like $1/s$ over the steps where the weights $A_s^2\eta_s^2$ concentrate, the farthest candidate sits at a nearly constant distance from those iterates, and the boundary dominates both certificates.
Then $\tilde\rho$ approaches $r$ times the weighted mean of $t/s$, while the square-root boundary makes $r$ approach $\sqrt{\tilde\rho}$, so $r$ approaches that mean.
Under $\eta_s = 2/(\mu(s+1))$, the weights grow like $s^6$, so the mean tends to $7/6$.
The construction does not guarantee these conditions, so the reading is not a theorem.

\subsection{The candidate-indexed certificate on five methods and against the recipe}\label{sec:adaptive-measurements}

This subsection describes the runs behind the last paragraph of Section~\ref{sec:candidate-measurements} and gives its values on forest cover.
For methods that query the oracle of Section~\ref{sec:setting} at points of $\mathcal X$, under the gradient bound of that section, Theorem~\ref{thm:candidate} asks only that each query point be fixed before its gradient is drawn (Corollary~\ref{cor:reach}(c)).
On the ridge problem, the candidate-indexed certificate certifies the last iterates of SGD, AdaGrad-norm, Adam, heavy-ball momentum and Nesterov momentum on $20$ data streams other than those of Section~\ref{sec:recipe-measurements}, each fixed by a seed, to $10^{6}$ iterations, with $x^\star$ in $C_t$ at every step of every run.
AdaGrad-norm is AdaGrad with one stepsize shared by all coordinates.
Its stepsize is inversely proportional to the square root of the summed squared norms of the gradients drawn so far, the current one included.
Appendix~\ref{app:values} states the steps and constants of all five methods.
At $t = 10^{6}$, the median over seeds of the ratio of the certificate to the realized squared distance lies between $1.7$ and $7.5$ across the five methods.
The ratio is smallest for AdaGrad-norm and Adam, whose iterates end farther from $x^\star$.
On forest cover at $b = 256$ on five seeds, each seed fixing the examples sampled by all five methods, the certificate indexed by gradient evaluations (Corollary~\ref{cor:reach}(b)) holds $x^\star$ at every increment of the $25$ runs.
The median over seeds of its ratio to the realized squared distance ends between $8.5$ and $33$, about five times smaller than when indexed by steps for SGD and both momentum methods (Table~\ref{tab:recipe-adaptive}).

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{For every method of Section~\ref{sec:adaptive-measurements}, the candidate-indexed certificate holds $x^\star$ throughout; the median over seeds of its ratio to the realized squared distance ends between $1.7$ and $33$.}
Medians over seeds of the ratio of the certificate of the last iterate to the realized squared distance: on the ridge problem at $t = 10^{6}$, and on forest cover at $b = 256$ and $T = 2\times10^{4}$, indexed by gradient evaluations.
In the ridge and forest-cover columns, the values of the lowest and the highest seed follow each median in parentheses.
The last column is the median factor by which indexing by steps enlarges the forest-cover certificate.
On every forest-cover seed, the factor in the last column lies within $5\%$ of its median.}
\label{tab:recipe-adaptive}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Method & Ridge & Forest cover & Steps over evaluations \\
\midrule
SGD & $7.5$ ($2.9$--$31$) & $33$ ($27$--$45$) & $4.9$ \\
AdaGrad-norm & $1.7$ ($1.4$--$2.7$) & $11$ ($8.3$--$12$) & $1.2$ \\
Adam & $1.7$ ($1.4$--$3.4$) & $8.5$ ($6.3$--$9.4$) & $1.6$ \\
heavy-ball momentum & $7.5$ ($2.9$--$31$) & $32$ ($27$--$48$) & $4.8$ \\
Nesterov momentum & $7.5$ ($2.9$--$31$) & $32$ ($26$--$47$) & $4.9$ \\
\bottomrule
\end{tabular}

\end{table}

The recipe states no minibatch form, so on forest cover, its envelopes read each minibatch mean as one gradient.
Indexed by steps, the candidate-indexed certificate reads the same means and ends $6.5$ to $19$ times below the recipe's betting envelope; indexed by gradient evaluations, it ends $6.5$ to $490$ times below that envelope (Table~\ref{tab:recipe-forest}).

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{On the three forest-cover runs, indexed by gradient evaluations, the candidate-indexed certificate ends below the empirical-Bernstein certificate and every recipe envelope.}
Entries are the final squared distance of the last iterate to the optimizer (Realized) and the final bounds on that distance, for minibatch size $b$.
Values at the last iteration, $T = 10^{5}$, $2\times10^{4}$ and $10^{4}$ for $b = 1$, $256$ and $1024$, at level $\alpha = 0.01$.
EB is the empirical-Bernstein certificate; the candidate-indexed certificate is indexed by steps or by gradient evaluations.
The mixture and stitching columns use the variance sums of the recipe's text; under sub-gamma sums, they are $1$ to $22\%$ larger.
The recipe's envelopes use the protocol's gradient bound $G$ and starting value $R_0 = 8/\mu$.
They are confined to $[0, R_\star]$ with $R_\star = 8/\mu$, the squared diameter of the projection ball, in place of $G^2/\mu^2$ (Appendix~\ref{app:proofs}).}
\label{tab:recipe-forest}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
 & & & \multicolumn{3}{c}{Recipe envelopes} & \multicolumn{2}{c}{Candidate-indexed} \\
\cmidrule(lr){4-6}\cmidrule(lr){7-8}
Run & Realized & EB & Betting & Mixture & Stitching & Steps & Evaluations \\
\midrule
$b = 1$ & $3.14\times10^{-3}$ & $3.46$ & $0.756$ & $0.788$ & $0.901$ & $0.116$ & $0.116$ \\
$b = 256$ & $5.85\times10^{-5}$ & $0.0127$ & $0.162$ & $0.168$ & $0.177$ & $0.0113$ & $2.36\times10^{-3}$ \\
$b = 1024$ & $3.23\times10^{-5}$ & $5.85\times10^{-3}$ & $0.602$ & $0.605$ & $0.625$ & $0.0314$ & $1.22\times10^{-3}$ \\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier
\section{The empirical-Bernstein certificate as a schedule functional}\label{sec:schedules}

This appendix extends Section~\ref{sec:consequences}.

The source's empirical-Bernstein distance certificate is valid for every predictable stepsize sequence capped below $1/(2\mu)$ after $t_0$ with $\mathbb E[A_t\eta_t] < \infty$ at every $t \ge t_0$, including stepsizes chosen from the observed trajectory \cite{aolaritei2026trajectory}, so the certified envelope assigns a number to a schedule along a realized run.
The first crossing of a tolerance by the envelope is then a certified time-to-accuracy.
A greedy rule chooses $\eta_t$ each step to minimize the predicted next envelope of the empirical-Bernstein certificate from information available before the step.
The prediction replaces $\norm{\bar g_t}^2$ and $\lambda_{\max}(\widehat\Sigma_t)$ by their averages over up to $50$ preceding steps, which keeps the rule predictable.
Minimizing a worst-case one-step error recursion step by step is a classical route to stepsizes for strongly convex stochastic approximation; this route yields a recursive rule \cite{yousefian2012stochastic}.
In the present notation, that rule multiplies each stepsize $\eta$ by $1 - \mu\eta/c$ to obtain the next, with $c = 2$ for smooth objectives and $c = 1$ for nonsmooth objectives.
The reciprocal stepsize then grows by $\mu/c$ per step in the limit, so the stepsizes are asymptotic to $c/(\mu t)$.
Here the minimized quantity is the next value of the anytime-valid certificate itself.

Write $F(\eta)$ for the predicted envelope as a function of $\eta \in (0, \eta_{\mathrm{cap}}]$, where the cap $\eta_{\mathrm{cap}}$ lies below $\tfrac{1}{2\mu}$, with $a = 1-2\mu\eta$ and $S = a^2W + 4b\eta^2\widehat\lambda R$.
Here $R = R_t$ is the current envelope, $\widehat{g^2}$ and $\widehat\lambda$ are the predictor's averages of $\norm{\bar g_s}^2$ and $\lambda_{\max}(\widehat\Sigma_s)$, and $I_0, N_g, W, B_w$ are the certificate's normalized initialization, gradient-energy, clock, and range states, held from step $t-1$.
The range maximum inside the boundary switches from its held value $aB_w$ to the new increment $2G\eta\sqrt{R}$ at the branch point $\eta_{\mathrm{br}} = B_w/(2G\sqrt{R} + 2\mu B_w)$.
The boundary's logarithmic factor $\Gamma$ is a step function of $\eta$ that increases each time the next-step clock or range passes a power of two.
It is constant on the stitching intervals between those crossings.
Each interval contains its largest stepsize; for every interval but the last, which ends at the cap, we call that stepsize its stitching endpoint.

\begin{proposition}[Greedy stationarity]\label{prop:greedy}
Suppose the certificate's clock and range exceed one.
Then $F$ is differentiable except at $\eta_{\mathrm{br}}$ and at the finitely many stitching endpoints.
On each differentiable piece, every stationary point satisfies
\begin{equation}\label{eq:foc}
\eta\Bigl[\,\widehat{g^2} + \frac{4\widehat\lambda R\,\sqrt{\Gamma}}{\sqrt{S}}\Bigr]
\;=\; \mu\Bigl[(I_0 + N_g) + \frac{2aW\sqrt{\Gamma}}{b\sqrt{S}}\Bigr] + r,
\qquad
r = \frac{2\Gamma}{b}\begin{cases} +\,\mu B_w & \text{held branch} \\ -\,G\sqrt{R} & \text{new-increment branch}\end{cases}
\end{equation}
$F$ attains its minimum over $(0, \eta_{\mathrm{cap}}]$.
Every minimizer is a solution of \eqref{eq:foc} inside a piece on which the branch and $\Gamma$ are fixed, the branch point, a stitching endpoint, or the cap.
\end{proposition}

The rule runs as stated: every quantity in \eqref{eq:foc} is held by the certificate or computed by the predictor.
Each stitching endpoint solves $\eta/(1-2\mu\eta) = s$ for an $s$ computed from quantities of those two kinds, so the candidate stepsizes can be evaluated at each step with no schedule constant left to the user.
On the held branch $r > 0$ and on the new-increment branch $r < 0$: at a single step, growing the range maximum only widens the future boundary.
Along a benchmark run of $20{,}000$ steps on each synthetic problem, whose steps are those of the grid rule of Section~\ref{sec:schedulebench}, the exact rule would take the cap at the first four steps, because its predictor averages only over preceding steps of the certificate, which starts at $t_0 = 4$.
Of the other $19{,}996$ steps, the minimizer is the branch point at all but $18$ on the logistic pool and all but two on the quadratic, a stitching endpoint at the remaining steps, and a solution of \eqref{eq:foc} at none.
The minimizer is thus almost always the largest step whose range increment stays within the held range maximum.
Dropping the boundary terms from \eqref{eq:foc} leaves the radius-over-energy balance $\eta^\star = \mu(I_0+N_g)/\widehat{g^2}$ of the classical recursion, which sits a median factor of $1.2$ above the branch point on the logistic pool and $28$ above it on the quadratic along the same runs.
The branch point decays with fitted exponents of $-1.00$ on the logistic pool and $-1.03$ on the quadratic, so the certificate's greedy rule reaches the classical family through its range term.
Here and below, a fitted exponent is the least-squares slope of the logarithm of the stepsize in $\log t$ from step $2{,}000$ on.
Greedy stepping is myopic, so a finer per-step minimization need not end tighter (Section~\ref{sec:greedyevaluation}).
Because validity is schedule-free, greedy stepping can lose only tightness.

\subsection{Schedules under the empirical-Bernstein certificate}\label{sec:schedulebench}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-schedules.pdf}
\caption{\textbf{Over $20{,}000$ steps, minimizing the certificate step by step selects a schedule in the classical $c/(\mu t)$ family.}
Of the six schedules, only the three of that family bring the certified envelope below $1$.
Left: certified empirical-Bernstein envelopes (opaque) and realized errors (faint) for six predictable schedules at $b = 32$, from one seed, on the quadratic (top) and the logistic pool (bottom).
Right: the scaled stepsize $\mu t\eta_t$.
The constant stepsizes and the square-root stepsize leave the frame upward.
The greedy rule's sawtooth comes from its $40$-point grid of fixed stepsizes.}
\label{fig:schedules}
\end{figure}

Six predictable schedules are measured: $1/(\mu t)$, the matched schedule $2/(\mu(t+1))$, the constant stepsizes $0.03/\mu$ and $0.1/\mu$, a square-root stepsize and the greedy rule of Section~\ref{sec:schedules}, each capped at $\eta_{\mathrm{cap}} = 0.499/\mu$.
On them, the final empirical-Bernstein certificate, as a schedule functional, separates the three benchmarked members of the classical family, $1/(\mu t)$, $2/(\mu(t+1))$ and the greedy rule, from the other three schedules by orders of magnitude and from one another by factors.
The matched schedule is a stepsize at which linearly increasing weights have zero leak (Corollary~\ref{cor:zeroleak}).
The square-root stepsize $\eta_t = \eta_{\mathrm{cap}}\bigl(1+\sum_{s=t_0}^{t-1}\norm{\bar g_s}^2\bigr)^{-1/2}$ is that of global AdaGrad \cite{li2019convergence}.
Its decay uses no curvature constant.
Figure~\ref{fig:schedules} reports six predictable schedules under one implementation and seed at $b = 32$ over $T = 20{,}000$ steps, with the comparison replicated across $20$ seeds in Figure~\ref{fig:scheduleseeds}.
Along the plotted runs, the three schedules outside the classical family never bring the certified envelope to $3$ or below (Figure~\ref{fig:schedules}, left).
At the optimizer, the envelope substitution accounts for more than $83\%$ of the final empirical-Bernstein gap under every schedule.
On the quadratic, the median final certified envelope runs from $1.5\times10^{-2}$ for the greedy rule to $1.0\times10^{5}$ for the larger constant stepsize, with the square-root stepsize at $3.0\times10^{2}$: more than six orders of magnitude between the ends, and four between the greedy rule and the square-root stepsize.
The two constant stepsizes plateau in realized error while their certificates keep widening, because the boundary's logarithmic factor $\Gamma$ grows with the accumulated clock and range.
The square-root stepsize's certified separation from the three benchmarked members, at the scale $\eta_{\mathrm{cap}}$, measures the certified cost of running it when strong convexity holds.
At the horizon, the realized cost is smaller (Figures~\ref{fig:scheduleseeds} and~\ref{fig:covtypebench}).

\begin{figure}[h]
\centering
\includegraphics[width=\textwidth]{figures/certificate-schedule-seeds.pdf}
\caption{\textbf{The greedy rule certifies below the matched schedule on every seed of both problems, and below $1/(\mu t)$ only on the quadratic.}
On these seeds, it beats the matched schedule in realized error but does not separate from $1/(\mu t)$.
Left: final certified empirical-Bernstein (EB) envelope (schedule color, filled) and final realized error (gray, open) for the six schedules on the quadratic (top) and the logistic pool (bottom), one mark per seed with medians as bars.
Right: paired per-seed ratios of the greedy rule against the two classical schedules, certified (filled) and realized (open).
The realized ratios fall below one against $2/(\mu(t+1))$ on $18$ and $17$ of the seeds and lie on both sides of one against $1/(\mu t)$.}
\label{fig:scheduleseeds}
\end{figure}

Among the three benchmarked members of the classical family, the separations are small, yet $20$ seeds resolve all but one of them.
Along the plotted runs, the certified order of the three members changes before the horizon (Figure~\ref{fig:schedules}, left).
Early in the quadratic run the smaller constant stepsize certifies below all three.
The benchmarked greedy rule evaluates the predicted envelope on a $40$-point logarithmic grid spanning four decades below the cap and takes the grid minimizer.
We call this implementation the grid rule.
In this section and in Section~\ref{sec:covtypebench}, every result for the greedy rule uses this implementation.
Along a benchmark run on each synthetic problem, the predicted envelope at the grid minimizer lies within $0.01\%$ of its exact minimum under Proposition~\ref{prop:greedy} at the median step and within $4\%$ at every step after the first four.
The grid stepsize itself sits a median $10$ to $12\%$ below the exact minimizer, so the predicted envelope is flat near its minimum.
The greedy rule lands in the classical family on every seed, with fitted exponents between $-1.02$ and $-0.99$ that concentrate at $-1.016$ on the quadratic and $-1.000$ on the logistic pool.
At the recorded checkpoints of the last decade of the plotted runs, its scaled stepsize $\mu t\eta_t$ lies between $0.88$ and $1.11$ on the quadratic, with median $0.99$ (Figure~\ref{fig:schedules}, right).
On the logistic pool, it lies between $0.70$ and $1.00$, with median $0.80$.
On both problems, the stepsize reaches the grid's smallest value before the horizon and stays there, so $\mu t\eta_t$ rises late in the run (Section~\ref{sec:greedyevaluation}).
The greedy rule's certified margins depend on the problem and on how finely the greedy minimization is evaluated (Section~\ref{sec:greedyevaluation}).
On the quadratic, the greedy rule's final certificate is the tightest of the six on all $20$ seeds, $4$ to $6\%$ below the matched schedule $2/(\mu(t+1))$ and a factor $2.4$ below $1/(\mu t)$.
On the logistic pool, it certifies $17\%$ above $1/(\mu t)$ on every seed while staying a third below the matched schedule.
In realized error, the three members order differently.
Every test of a difference in realized error is two-sided and read at the $5\%$ significance level.
Seed by seed, the matched schedule $2/(\mu(t+1))$ ends with the larger realized error against each of the other two members on $17$ or more of $20$ seeds on both problems, a separation resolved by a sign test at this replication.
On the quadratic, the certified order of $1/(\mu t)$ and $2/(\mu(t+1))$ is therefore the reverse of the realized one.
At $20$ seeds, the greedy rule and $1/(\mu t)$ remain unseparated in realized error.
A replication on $200$ fresh seeds per synthetic problem, with its tests fixed in advance, sizes the difference.
The tests are a paired $t$ test on the logarithm of the per-seed ratio and an exact sign test.
Holm's adjustment for multiple comparisons is applied to the $t$ test across the two synthetic problems and forest cover (Section~\ref{sec:covtypebench}).
The geometric mean of the per-seed ratio of final realized errors, greedy rule over $1/(\mu t)$, is $0.984$ on the quadratic, with $95\%$ paired interval $[0.974, 0.995]$.
It is $0.971$ on the logistic pool, with $95\%$ paired interval $[0.955, 0.988]$.
On average, the two rules therefore end within $3\%$ of each other.
On the logistic pool, the greedy rule ends lower on $123$ of $200$ seeds, a difference resolved by both the paired $t$ test and the sign test.
On the quadratic, only the paired $t$ test resolves the difference.
The certified margin against $1/(\mu t)$ replicates on every fresh seed.
On the fresh seeds of the logistic pool, the certified order of the greedy rule and $1/(\mu t)$ is therefore the reverse of the realized order.

\subsection{The schedule benchmark on forest-cover data}\label{sec:covtypebench}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-covertype-schedule-benchmark.pdf}
\caption{\textbf{On the certificates' own forest-cover protocol, the final certified envelope is nearly three orders of magnitude lower under the three benchmarked members of the classical family than under the other three schedules.}
Among the three members, the certified margins hold on every seed.
Left: final certified empirical-Bernstein (EB) envelope (schedule color, filled) and final realized error (gray, open) for six predictable schedules at $b=256$ and $T=20{,}000$, one mark per seed with medians as bars and each certified median printed above its marks.
Right: paired per-seed ratios of the greedy rule against the two classical schedules, certified (filled) and realized (open); the certified ratios exclude one on every seed in both comparisons.
The realized ratios fall below one on every seed against $2/(\mu(t+1))$.
Against $1/(\mu t)$, the certified ratios exceed one on every seed and the realized ratios fall below one on most.}
\label{fig:covtypebench}
\end{figure}

The same six schedules are run on the forest-cover protocol itself, at $b = 256$ and $T = 20{,}000$ across $20$ seeds, with the pool's optimizer certified once by the dual solve (Figure~\ref{fig:covtypebench}).
Coverage holds on all $120$ runs.
The separation measured on the synthetic problems reproduces on real data.
The median final certified envelopes span more than four orders of magnitude, with all three benchmarked members of the classical family nearly three orders below the other three schedules (Figure~\ref{fig:covtypebench}).
The greedy rule's fitted decay exponents lie between $-1.02$ and $-0.99$ on all $20$ seeds, so its classical membership holds on real data under the grid evaluation.
Among the three benchmarked members, the certified margins are seed-stable.
The greedy rule certifies a factor $1.43$ below the matched schedule $2/(\mu(t+1))$ on every seed, with paired log-ratio seed interval $[-0.361, -0.348]$, the range of the central $95\%$ of the per-seed natural-log ratios.
It certifies $12.9\%$ above $1/(\mu t)$ on every seed, with paired log-ratio seed interval $[0.116, 0.127]$.
The ordering is the same on the logistic pool and differs on the quadratic, so the certified pick among the three remains per-problem.
The realized errors order the three differently.
The matched schedule ends with the larger realized error against $1/(\mu t)$ and against the greedy rule on all $20$ seeds, by median per-seed ratios of $1.78$ and $1.97$.
The greedy rule ends below $1/(\mu t)$ on $16$ of the $20$ seeds, the reverse of their certified order.
On $100$ fresh seeds, it ends lower on $78$, at a geometric-mean ratio of $0.945$ with $95\%$ paired interval $[0.930, 0.959]$, a difference resolved by both the paired $t$ test and the sign test.
With the binary indicators standardized as well, the geometric-mean ratio on the same $100$ seeds is $1.016$ with $95\%$ paired interval $[0.995, 1.037]$, a difference not resolved by either test.

\subsection{Grid and finer evaluations of the greedy rule}\label{sec:greedyevaluation}

Under a finer evaluation, the greedy rule's certified margins change on every problem.
In realized error, a change is resolved only on forest cover, where the finer evaluation ends lower.
The finer evaluation runs four fixed-point iterations of the stationarity condition \eqref{eq:foc} on each branch and takes the best of the two resulting stepsizes together with the branch point and the cap, which leaves out the stitching endpoints of Proposition~\ref{prop:greedy} and any further stationary point of a branch.
On one run of the finer evaluation on each synthetic problem, omitting the stitching endpoints costs the exact minimum at eight of the $19{,}996$ steps at which the evaluation minimizes on the logistic pool, by at most $0.14\%$ of the predicted envelope, and at none on the quadratic.
The finer evaluation's final certificate is looser than the grid rule's on the quadratic and on forest cover and tighter on the logistic pool (Table~\ref{tab:finer}).
The finer evaluation certifies above $1/(\mu t)$ on every problem, so the grid rule's certified lead over $1/(\mu t)$ on the quadratic is a property of the grid evaluation.
In realized error, compared by the geometric mean of per-seed ratios, the finer evaluation is level with $1/(\mu t)$ and with the grid rule on the synthetic problems.
On forest cover, it ends $14\%$ below $1/(\mu t)$ and $7.1\%$ below the grid rule, lower on $18$ of $20$ seeds in each comparison.
Against $2/(\mu(t+1))$, it ends between $29\%$ and $51\%$ lower in realized error on every problem.
Every greedy run of the fresh-seed replication reaches the grid's floor, its smallest stepsize $0.998/(\mu T)$ at $T = 20{,}000$, before the horizon (median checkpoints $17{,}797$ on the quadratic and $14{,}093$ on the logistic pool and on forest cover) and ends at the floor.
Extending the grid $20$ points below its floor changes the final certificate by at most $1.1\%$ on any of the $20$ seeds of each problem.
On forest cover, extending the grid below its floor raises the certificate on every seed, by $1.0\%$ in geometric mean, and lowers the realized error there by $6.7\%$.
Over $20{,}000$ steps, under every evaluation, the fitted decay exponents lie between $-1.06$ and $-0.94$ on all but two runs, with forest cover standardized as in the source (Table~\ref{tab:exponents}).
With the binary indicators standardized as well, the finer evaluation ends level with $1/(\mu t)$ in realized error on forest cover (Appendix~\ref{app:values}).
Its certificate there is then tighter than the grid rule's.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{On every problem, the finer evaluation's final certified envelope lies above that of $1/(\mu t)$.}
Each entry is the geometric mean, over the seeds of a problem, of the per-seed ratio of final certified envelopes.
Each per-seed ratio lies on the same side of one as its entry and within $2.1\%$ of that entry.}
\label{tab:finer}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Problem & Against the grid rule & Against $1/(\mu t)$ \\
\midrule
quadratic & a factor $3.00$ looser & a factor $1.26$ above \\
logistic pool & $2.4\%$ tighter & a factor $1.14$ above \\
forest cover & $2.3\%$ looser & a factor $1.16$ above \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Over $20{,}000$ steps and under every evaluation, the fitted decay exponents of the greedy rule lie between $-1.06$ and $-0.94$, apart from two forest-cover runs on the grid extended below its smallest stepsize.}}
\label{tab:exponents}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Evaluation & Lowest & Highest \\
\midrule
finer evaluation & $-1.02$ & $-1.00$ \\
floor-extended grid & $-1.06$ & $-0.84$ \\
grid rule, fresh seeds & $-1.03$ & $-0.94$ \\
\bottomrule
\end{tabular}

\end{table}

In Table~\ref{tab:exponents}, the highest exponent on the fresh seeds is set by a single logistic run.
The two highest values on the floor-extended grid, $-0.84$ and $-0.90$, are the two exceptions, both forest-cover runs; its other $58$ runs lie between $-1.06$ and $-1.00$.
Each of the two has one recorded checkpoint at which the stepsize lies far below $1/(\mu t)$, by factors of $198$ and $46$; without that checkpoint, each fit reads $-1.04$.

\subsection{Schedules for certificate design}\label{app:schedule-consequences}

The source's empirical-Bernstein distance certificate compares schedules with no further construction.
Validity under any predictable stepsize capped below $1/(2\mu)$, with $\mathbb E[A_t\eta_t] < \infty$ at every $t \ge t_0$, means runs of different schedules can be ranked by certified envelope, a quantity available online where realized error is not.
Short pilot runs have been used to choose the stepsize scale of mirror-descent stochastic approximation by the smallest online upper bound on the optimal value, with the chosen scale close to the best one on every test instance \cite{lan2012validation}.
The certified envelope adds validity at every step of its own run.
At the $20{,}000$-step horizon of the benchmarks, the ranking by the empirical-Bernstein certificate is decisive between the three benchmarked members of the $c/(\mu t)$ family and the other three schedules but less reliable among those three members.
At that horizon, the two constant stepsizes and the square-root stepsize measured certify orders of magnitude worse than those three members, on the synthetic problems and on the forest-cover protocol alike.
Where $\mu$ is known, a run of that length that must certify a fine tolerance under the empirical-Bernstein certificate should therefore prefer those three members to the other three schedules on each benchmark problem.
Much shorter pilot runs can rank the six schedules otherwise (Section~\ref{sec:schedulebench}).

At the $20{,}000$-step horizon, the three benchmarked members separate by median per-seed factors of at most $2.4$ in certificate and $2.0$ in realized error.
There the matched schedule $2/(\mu(t+1))$ trails the other two in realized error on every problem.
The certificate ranks that schedule last on the logistic pool and on forest cover but ahead of $1/(\mu t)$ on the quadratic.
In realized error at the $20{,}000$-step horizon, the certificate's own greedy rule, under the grid evaluation, sits with $1/(\mu t)$ on every problem.
On $200$ fresh seeds per synthetic problem and $100$ on forest cover, the geometric mean of its realized error relative to that of $1/(\mu t)$ lies within $6\%$ of one.
Of the three benchmarked members, the one to run for the last iterate at that horizon on these problems is therefore $1/(\mu t)$ or the greedy rule.

The rule also asks little of the user.
Under Proposition~\ref{prop:greedy}, every candidate stepsize but the cap comes from quantities held by the certificate and from the predictor's averages.
The user sets the cap below $1/(2\mu)$, the predictor's averaging window, and how the minimization is evaluated.
The certified margins depend on that evaluation, as does the realized error on forest cover (Section~\ref{sec:greedyevaluation}).
The grid rule cannot step below the smallest stepsize of its grid, so on that floor, it runs as a constant stepsize.
The greedy rule lands in the classical family on nearly every measured run.
In that family, the rate depends on the constant: with $\eta_t = c/(\mu t)$ and $c < 1/2$, the error can decay polynomially slower than $1/t$ \cite{arkadi2009robust}.
The exact minimizer needs no schedule constant.
For convex problems without strong convexity, parameter-free SGD removes the stepsize constant through a computable certificate of a candidate stepsize's efficiency \cite{carmon2022making} or through a distance-over-gradients formula \cite{ivgi2023dog}.

\section{The certified radius}\label{app:radius}

The confidence set of Theorem~\ref{thm:candidate} lies in a ball computed from weighted moment sums of the run.
The sum $\sum_{s\le t}Y_s(x)$ is an isotropic quadratic in $x$, minimized at an average $x^\circ_t$ of the points $x_s - g_s/(2\mu)$, and $\sum_{s\le t}Y_s(x)^2$ is a quartic in $x$.
On every sphere about $x^\circ_t$, the quartic is at most an explicit function of the radius, whose coefficients are moment sums of the query points and gradients.
The two facts bound $K_t$ from below over each shell about $x^\circ_t$, so the outer radius $\bar r_t$ of the last shell whose bound falls below $1/\alpha$ holds $C_t$.

Fix $t \ge 1$, let $\mathcal I_t = \{s \le t : \Lambda_s > 0\}$ be nonempty, and write $\Omega_t = \sum_{s\in\mathcal I_t}\Lambda_s^{-1}$ and
\[
x^\circ_t \;=\; \frac{1}{\Omega_t}\sum_{s\in\mathcal I_t}\frac{x_s - g_s/(2\mu)}{\Lambda_s}
\]
For $s \in \mathcal I_t$, let $e_s = \Delta_s(x^\circ_t)$ and $\chi_s = g_s - 2\mu(x_s - x^\circ_t)$, and for $r \ge 0$, let
\[
Q^{(0)}_t(r) = \sum_{s\in\mathcal I_t}\frac{(e_s + \mu r^2)^2}{\Lambda_s^2},
\qquad
Q^{(1)}_t(r) = \Bigl\lVert\sum_{s\in\mathcal I_t}\frac{(e_s + \mu r^2)\chi_s}{\Lambda_s^2}\Bigr\rVert,
\qquad
Q^{(2)}_t = \lambda_{\max}\Bigl(\sum_{s\in\mathcal I_t}\frac{\chi_s\chi_s^\top}{\Lambda_s^2}\Bigr)
\]
Let $0 = r_0 < r_1 < \dots < r_n$ with $r_n \ge \sup_{x\in\mathcal D_{t-1}}\norm{x - x^\circ_t}$.
For each shell $r_j \le \norm{x - x^\circ_t} \le r_{j+1}$, $0 \le j < n$, let
\[
\mathrm{lo}_j = \sum_{s=1}^tY_s(x^\circ_t) + \mu\Omega_t r_j^2,
\qquad
\mathrm{hi}_j = \max_{r\in\{r_j, r_{j+1}\}}Q^{(0)}_t(r) + 2r_{j+1}\max_{r\in\{r_j, r_{j+1}\}}Q^{(1)}_t(r) + r_{j+1}^2Q^{(2)}_t
\]
and $\underline K_j = \sum_k\pi_k\exp\bigl(\ell_k\,\mathrm{lo}_j - \varphi(\ell_k)\,\mathrm{hi}_j\bigr)$.

\begin{lemma}[Certified radius]\label{lem:radius}
For every $x \in \R^d$, with $r = \norm{x - x^\circ_t}$,
\[
\sum_{s=1}^t Y_s(x) = \sum_{s=1}^t Y_s(x^\circ_t) + \mu\Omega_t r^2,
\qquad
\sum_{s=1}^t Y_s(x)^2 \le Q^{(0)}_t(r) + 2rQ^{(1)}_t(r) + r^2Q^{(2)}_t
\]
If no $j$ has $\underline K_j < 1/\alpha$, then $C_t$ is empty.
Otherwise, with $J$ the largest $j$ such that $\underline K_j < 1/\alpha$ and $\bar r_t = r_{J+1}$, $C_t \subseteq \{x : \norm{x - x^\circ_t} \le \bar r_t\}$.
\end{lemma}

The bound of the lemma is not monotone in the radius, so a check at finitely many radii can miss part of $C_t$.
The lemma therefore bounds each shell as a whole, starting from the shell at $x^\circ_t$.
The center $x^\circ_t$, the sum $\sum_s Y_s(x^\circ_t)$ and the scalar, vector and matrix inside $Q^{(0)}_t$, $Q^{(1)}_t$ and $Q^{(2)}_t$ are computed from the sums over $s \in \mathcal I_t$ of $\Lambda_s^{-1}$ and $\Lambda_s^{-2}$ times $1$, $\Delta_s(0)$, $\Delta_s(0)^2$, $g_s - 2\mu x_s$, $\Delta_s(0)(g_s - 2\mu x_s)$ and $(g_s - 2\mu x_s)(g_s - 2\mu x_s)^\top$.
These sums have $O(d^2)$ entries and accumulate along the run, since each $\Lambda_s$ is fixed at step $s$.

The shells also bound the suboptimality certificate of Theorem~\ref{thm:suboptimality}.
Form the sums, the shells and $J$ with $\mu/2$ in place of $\mu$, and let $z_j$ be the supremum of the $z$ with $\sum_k\pi_k\exp(\ell_kz - \varphi(\ell_k)\,\mathrm{hi}_j) < 1/\alpha$.
Let $x$ lie in shell $j$ and satisfy \eqref{eq:suboptimality-set} for some $v \ge 0$.
Then $\underline K_j < 1/\alpha$, so $j \le J$, and $v + \mathrm{lo}_j \le z_j$.
So $v_t$ is at most the largest $z_j - \mathrm{lo}_j$ over $j \le J$, and $v_t = 0$ if no $j$ has $\underline K_j < 1/\alpha$.
This bound on $v_t$, divided by $\Omega_t$, is the value reported for the certificate.

\section{Further results on the momentum certificate and on stopping times}\label{app:momentum}

This appendix extends Sections~\ref{sec:momentum} and~\ref{sec:stopping}.
Write $e_s = m_s - \nabla f(x_s)$ for the error of the momentum, so that $e_s = p_s + \omega_sh_s$, and write
\begin{equation}\label{eq:momentum-parts}
\begin{split}
\mathcal S_t &= 2LD_0 + L^2\sum_{s\le t}\eta_s^2\norm{d_s}^2 - 2L\sum_{s\le t}\eta_s\ip{\nabla f(x_s)}{d_s}\\
\mathcal B_t &= \frac{4\sigma^2}{b}\log\frac1\alpha + \tfrac12\sum_{s\le t}\norm{p_s}^2 - 2\sum_{s\le t}\ip{p_s}{\bar\xi_s}
\end{split}
\end{equation}
for the smoothness and the boundary component of \eqref{eq:momentum-ledger}.

\subsection{The second radius and its ledger}\label{app:momentum-second}

With $x_0 = x_1$, the second radius of \cite{aolaritei2026muon} is
\begin{equation}\label{eq:momentum-second}
Q'_t = \Bigl(\frac{4}{\omega_1} - 2\Bigr)LD_0 + \frac{8\sigma^2}{b}\log\frac1\alpha + \sum_{s\le t}\Bigl[2\omega_s\norm{h_s}^2 + \frac{4L^2}{\omega_s^2}\norm{x_s - x_{s-1}}^2 - 2L\eta_s\ip{m_s}{d_s} + 2L^2\eta_s^2\norm{d_s}^2\Bigr]
\end{equation}
It weights $\norm{h_s}^2$ by $2\omega_s$, where $Q_t$ weights it by at least $\tfrac34$.
For Muon under its rate schedule, with weights of order $s^{-1/2}$ and steps of order $s^{-3/4}$, take a run whose momentum goes to zero in mean square while its minibatch gradients keep a positive mean square.
On such a run, the certificate with radius $Q'_t$ goes to zero and the one with radius $Q_t$ does not \cite{aolaritei2026muon}.
The squared radius $\varrho_t^2$ of the ball keeps $\tfrac49\norm{h_s}^2$ from every step, so there the ball certificate stays above a positive level as well, and the published certificate goes below that level.
Where $\mathcal G_t$ is nonempty, the exact momentum certificate lies below the certificate with either radius, so on such a run, it goes to zero with the published one.
Write $q_1 = 0$ and $q_s = \nabla f(x_{s-1}) - \nabla f(x_s)$ for $s \ge 2$, $e_0 = -\nabla f(x_1)$, and $k_s = 2/\omega_s - 2/\omega_{s+1} + 1$ for $s < t$ with $k_t = 2/\omega_t - 1$.

\begin{proposition}[Second momentum ledger]\label{prop:momentum-second}
On every run of \eqref{eq:momentum}, for any vectors $\bar g_s$ and at every $t$,
\begin{equation}\label{eq:momentum-second-ledger}
\begin{split}
Q'_t - \sum_{s\le t}\norm{\nabla f(x_s) - \hat g_s}^2
&= \mathcal S_t + 2\Bigl(\frac{1}{\omega_1} - 1\Bigr)\bigl(2LD_0 - \norm{\nabla f(x_1)}^2\bigr) + \sum_{s\le t}k_s\norm{e_s}^2\\
&\quad + \sum_{s\le t}\Bigl[\Bigl\lVert e_{s-1} - \Bigl(\frac{2}{\omega_s} - 3\Bigr)q_s\Bigr\rVert^2 + \Bigl(\frac{10}{\omega_s} - 6\Bigr)\norm{q_s}^2\Bigr]\\
&\quad + \sum_{s\le t}\frac{4}{\omega_s^2}\bigl(L^2\norm{x_s - x_{s-1}}^2 - \norm{q_s}^2\bigr) + 2\mathcal B_t
\end{split}
\end{equation}
Every term but the last is nonnegative.
\end{proposition}

The certificate takes the smaller of the two radii, and the event $\mathcal B_t \ge 0$ for every $t$ serves both.
On every run measured in Section~\ref{sec:momentum-measurements}, the smaller radius is $Q_t$ at every recorded time.
In the run that \cite{aolaritei2026muon} reports under its rate schedule, $Q'_t$ has become the smaller one by step $10^5$.

\subsection{Other concentration boundaries}\label{app:momentum-boundaries}

The ball \eqref{eq:momentum-ball} is one member of a family.

\begin{proposition}[A ball for every weight]\label{prop:momentum-boundaries}
Let $\theta > \tfrac12$ be fixed in advance.
Under the noise model of Section~\ref{sec:momentum-ledger}, with probability at least $1-\alpha$, for every $n$,
\begin{equation}\label{eq:momentum-family}
\sum_{s\le n}\norm{\nabla f(x_s) - (m_{s-1} + \theta h_s)}^2 \le \theta^2\Bigl(\sum_{s\le n}\norm{h_s}^2 + \frac{2\sigma^2}{(2\theta-1)\,b}\log\frac1\alpha\Bigr)
\end{equation}
\end{proposition}

The ball \eqref{eq:momentum-ball} is the case $\theta = \tfrac23$.
For Gaussian gradients, \eqref{eq:momentum-family} is the sequential likelihood-ratio confidence set with the forecast $m_{s-1}$, tempered to the power $2 - 1/\theta$ \cite{kirschner2025mixing}.
In the boundary component of \eqref{eq:momentum-ledger}, a weight $\theta$ gives $\norm{p_s}^2$ the coefficient $2 - 1/\theta$ in place of $\tfrac12$, the choice of \cite{aolaritei2026muon}, and this coefficient also sets the size of the worst-case bias.
For $\theta \le 1$, a smaller weight lowers the factor $\theta^2$ of the observed energy $\sum_s\norm{h_s}^2$ toward $\tfrac14$ and raises the constant, and a weight above one raises both.
The weight with the smallest ball depends on that energy in units of $\sigma^2/b$, which the run shows only as it goes.
So $J$ weights fixed in advance share the level: at level $\alpha/J$ each, all $J$ balls hold together with probability at least $1-\alpha$.
The smallest of the $J$ bounds that they give, as in Theorem~\ref{thm:momentum-exact}(iii), is then a certificate.
So is the largest average norm over the sequences that satisfy all $J$ balls and the other three inequalities of Theorem~\ref{thm:momentum-exact}.

On the runs of Section~\ref{sec:momentum-measurements}, the five weights $\theta = (1 + 3^{-j})/2$, $j = 1, \dots, 5$, take the place of $\theta = \tfrac23$, the first of them, at level $\alpha/5$ each.
After $10^{5}$ steps, they lower the ball certificate by $14$ to $21\%$ over the 16 cases, medians over seeds.
For Muon on forest cover, it then ends $7.0$ times above the truth at $b = 512$ and $10.9$ times above it at $b = 64$.
The gain grows with the length of the run: after $10^{3}$ steps, the ball certificate ends between $12\%$ lower and $5\%$ higher than with one boundary.
It can end higher because the five share the level.
For Muon on forest cover at $b = 512$, the exact momentum certificate with the five balls ends $4.3$ to $4.5$ times above the truth, where one ball gives $5.1$ to $5.3$.
After $10^{5}$ steps, over both problems and both minibatch sizes, the five balls and the other inequalities still allow an average norm at least $2.5$ times the truth for either form of Muon, in medians over seeds.
The five balls hold at every step of all $160$ runs.

\subsection{Computing the exact momentum certificate}\label{app:momentum-compute}

The supremum $\bar\varepsilon_t$ is bracketed: multipliers for the constraints give an upper end, and a sequence in $\mathcal G_t$ gives a lower end.

\begin{proposition}[Upper end]\label{prop:momentum-upper}
Let $\lambda_0, \dots, \lambda_t \ge 0$ and $\lambda_{t+1} = 0$.
Let $H$ be the symmetric tridiagonal $t \times t$ matrix with $H_{ss} = \tfrac32 + \lambda_s + \lambda_{s+1}$ and $H_{s,s-1} = -\lambda_s$, let $b_s = \tfrac32g^\circ_s - \tfrac{\lambda_0}2\eta_sd_s$ and $\bar u_s = \sum_{s'}(H^{-1})_{ss'}b_{s'}$, and let
\begin{equation}\label{eq:momentum-upper}
\begin{split}
\varrho_\lambda^2 &= \tfrac23\sum_{s\le t}\norm{h_s}^2 + \frac{4\sigma^2}{b}\log\frac1\alpha + \lambda_0\Bigl(D_0 + \tfrac L2\sum_{s\le t}\eta_s^2\norm{d_s}^2\Bigr) + 2\lambda_1LD_0\\
&\quad + L^2\sum_{s=2}^t\lambda_s\norm{x_s - x_{s-1}}^2 - \tfrac32\sum_{s\le t}\norm{g^\circ_s}^2 + \sum_{s\le t}\ip{b_s}{\bar u_s}
\end{split}
\end{equation}
Then $\varrho_\lambda^2 \ge 0$ whenever $\mathcal G_t$ is nonempty, and every $u \in \mathcal G_t$ satisfies $\sum_{s\le t}\norm{u_s} \le \sum_{s\le t}\norm{\bar u_s} + \varrho_\lambda\bigl(\mathbf 1^\top H^{-1}\mathbf 1\bigr)^{1/2}$.
\end{proposition}

The bound holds for all multipliers at once, so they may be chosen after the run.
Each choice combines the constraints into one, the sum of the ball with weight $\tfrac32$ and of the others with these multipliers, which defines an ellipsoid.
At $\lambda_0 = 2L$ and all other multipliers zero, the ellipsoid is a ball inside $\{\sum_s\norm{u_s - \hat g_s}^2 \le Q_t\}$, since $Q_t - \sum_s\norm{u_s - \hat g_s}^2$ exceeds the slack of the combined constraint by $\tfrac12\sum_s\norm{u_s - m_{s-1} - 2(1-\omega_s)h_s}^2$ for every $u$.
Where $\mathcal G_t$ is nonempty, the bound is then at most the certificate with radius $Q_t$.
At $\lambda_0 = L$, $\lambda_1 = 1/\omega_1 - 1$ and $\lambda_s = 2/\omega_s^2$ for $s \ge 2$, the ellipsoid lies inside $\{\sum_s\norm{u_s - \hat g_s}^2 \le Q'_t\}$, by \eqref{eq:momentum-second-ledger}.
Evaluating the bound solves a tridiagonal system with $d+1$ right-hand sides, in time and memory linear in $td$.
The upper end reported is the smallest value found by a search in the multipliers, capped at the bound of Theorem~\ref{thm:momentum-exact}(iii) and at the published certificate.
The search reads the run alone, so the upper end is a certificate.
With several balls (Appendix~\ref{app:momentum-boundaries}), the upper end uses the one whose bound is smallest at step $t$ and is capped at that bound alone.
The centers of that ball take the place of $g^\circ_s$, and $\tfrac32$ times its squared radius takes the place of the first two terms of \eqref{eq:momentum-upper}.

The lower end is the average norm of a sequence that satisfies every constraint, all the balls included, found on the segment from the true gradients to an approximate maximizer of the sum of norms over an ellipsoid of the search.
It reads the true gradients, so it belongs to the ledger and not to the certificate.

\subsection{A local form}\label{app:momentum-local}

The objective of Section~\ref{sec:momentum-measurements} has a Lipschitz gradient on bounded sets only.
The published certificate has a local form for such objectives \cite{aolaritei2026muon}.
The argument behind that form covers every certificate of this paper for momentum methods.

\begin{corollary}[Local form]\label{cor:momentum-local}
Let $K \subseteq \R^d$ be closed and convex, with $x_1 \in K$ and $x_1 - \nabla f(x_1)/L \in K$.
Let $\nabla f$ be $L$-Lipschitz on $K$, and let the noise model of Section~\ref{sec:momentum-ledger} hold at every step $s$ with $x_s \in K$.
Let $\tau$ be the first $t$ with $x_{t+1} \notin K$, and $\tau = \infty$ if there is none.
Then for each of the conclusions of Theorems~\ref{thm:momentum} and~\ref{thm:momentum-exact} and of Proposition~\ref{prop:momentum-boundaries}, with probability at least $1-\alpha$, it holds at every $t < \tau$ at once.
So for each of the published, ball and exact momentum certificates, set to infinity from step $\tau$ on, with probability at least $1-\alpha$, it holds at every $t$ at once.
\end{corollary}

\subsection{A biased oracle}\label{app:momentum-bias}

The ledgers hold for any vectors $\bar g_s$, so a bias of the oracle itself changes no identity.
It enters $\bar\xi_s = \bar g_s - \nabla f(x_s)$, which then holds noise and bias together, and it changes only the probability that $\mathcal B_t \ge 0$.
A known bound on the bias restores that probability.

\begin{proposition}[Biased oracle]\label{prop:momentum-bias}
Let $\tilde g_s$ be the conditional mean of $\bar g_s$ given the past, let $\bar g_s - \tilde g_s$ be conditionally sub-Gaussian with proxy $\sigma^2/b$, and let $\norm{\tilde g_s - \nabla f(x_s)} \le \delta_s$ for a known predictable $\delta_s$.
Then with probability at least $1-\alpha$, at every $t$,
\begin{equation}\label{eq:momentum-bias}
2\sum_{s\le t}\ip{p_s}{\bar\xi_s} - \tfrac12\sum_{s\le t}\norm{p_s}^2 \le \frac{8\sigma^2}{b}\log\frac1\alpha + 4\sum_{s\le t}\delta_s^2
\end{equation}
So Theorems~\ref{thm:momentum} and~\ref{thm:momentum-exact} and Propositions~\ref{prop:momentum-second} and~\ref{prop:momentum-upper} hold for this oracle with $\tfrac{2\sigma^2}{b}\log\tfrac1\alpha + \sum_{s\le n}\delta_s^2$ in place of $\tfrac{\sigma^2}{b}\log\tfrac1\alpha$ at each step $n$.
\end{proposition}

Some assumption on the bias of the oracle is needed for coverage.
If a zero average gives a zero step, an oracle that returns zero at every step leaves the iterate at $x_1$.
Then $Q_t$ stays at its value for $t = 0$ and the certificate falls to zero, while $\mathcal N_t$ stays at $\norm{\nabla f(x_1)}$, which need not be zero.

\subsection{Protocol and measured values}\label{app:momentum-protocol}

Every run of Section~\ref{sec:momentum-measurements} minimizes $f(W) = \tfrac14\norm{WW^\top - \Sigma}^2$ over $W \in \R^{d\times5}$, with matrices read as vectors, so $\norm{\cdot}$ is the Frobenius norm.
A minibatch gradient replaces $\Sigma$ by the average of $XX^\top$ over $b$ draws of a random vector $X$ with $\mathbb E[XX^\top] = \Sigma$.
On forest cover, $X$ is one of the $581{,}012$ rows, drawn uniformly with replacement: the 10 quantitative columns standardized, the $44$ binary indicators as they are and a constant, scaled to unit norm, so $d = 55$.
In the synthetic problem, that of \cite{aolaritei2026muon}, $d = 100$ and $\Sigma = \sum_{i\le5}\varsigma_iv_iv_i^\top$, with orthonormal $v_i$ and $\varsigma_i = 125^{-(i-1)/4}$.
There $X = \sum_{i\le5}\sqrt{3\varsigma_i}\,U_iv_i$, with $U_i$ independent and uniform on $[-1,1]$.
A run starts from a random matrix with orthonormal columns.
The four methods of a seed share that matrix and read the same minibatches.

The weights, the stepsizes and the constants are those of the comparison of four methods in \cite{aolaritei2026muon}.
The weights are $\omega_s = 0.1\,((1+\tau)/(s+\tau))^{1/2}$ with $\tau = 8.76$.
The stepsizes are $0.1(1+s)^{-3/4}$ for both forms of Muon and $0.1(1+s)^{-1/2}$ for SGD with momentum and steepest descent.
Muon steps along the polar factor of $m_s$, with zero singular values left at zero.
Its second form replaces the polar factor by five Newton--Schulz iterations from $m_s/(\norm{m_s} + 10^{-7})$, with the coefficients $3.4445$, $-4.7750$ and $2.0315$.
Steepest descent multiplies the polar factor by the nuclear norm of $m_s$.
The set $K$ of Corollary~\ref{cor:momentum-local} is the ball $\norm{W}_{\mathrm{op}} \le 2$, on which $L = 12$ and $\sigma^2 = 4B^2$, where $B$ bounds $\norm{X}^2$: $B = 1$ on forest cover and $B = 4.27$ in the synthetic problem.
It holds $W_1$ and $W_1 - \nabla f(W_1)/L$, since $W_1$ has orthonormal columns and the eigenvalues of $\Sigma$ lie in $[0,1]$.
No run leaves the ball: at the recorded steps, the largest operator norm is below $1.05$.
The initial suboptimality $D_0 = f(x_1) - \inf f$ is exact, with $\inf f$ a quarter of the sum of the squared eigenvalues of $\Sigma$ past the fifth.
Values are recorded at $61$ steps, evenly spaced on a logarithmic scale.

The exact momentum certificate is bracketed after $10^{3}$, $10^{4}$ and $10^{5}$ steps of every run.
The search for the upper end tries 16 sets of multipliers and refines the best by $60$ updates, each of which raises the multiplier of a violated constraint and lowers that of a slack one.
The lower end is found by bisection on the segment, with every constraint checked at every step up to $t$ to a relative tolerance of $10^{-9}$.
On every run and at each of the three steps, the bracket is at most $8\%$ of its upper end wide.
Table~\ref{tab:momentum} gives every case after $10^{5}$ steps.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{In every case, the exact momentum certificate ends below the ball certificate, which ends below the published one.}
Values after $10^{5}$ steps: the truth $\mathcal N_t$ and each certificate over the truth, medians over seeds, with the exact momentum certificate as its bracket from the lower to the upper end.
The next column divides the published certificate by the exact one, again over the bracket.
The last two are the worst-case bias and the Jensen term as shares of the published certificate's gap, means over seeds.}
\label{tab:momentum}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllrrrrrrr@{}}
\toprule
 & & & & \multicolumn{3}{c}{certificate over truth} & published & \multicolumn{2}{c}{share of the gap} \\
\cmidrule(lr){5-7}\cmidrule(l){9-10}
problem & $b$ & method & $\mathcal N_t$ & published & ball & exact & over exact & worst-case bias & Jensen \\
\midrule
forest cover & $512$ & SGD with momentum & $0.0112$ & $3.5$ & $2.5$ & $1.96$--$1.96$ & $1.8$--$1.8$ & $0.30$ & $0.55$ \\
 &  & Muon & $0.00236$ & $13.3$ & $8.8$ & $5.12$--$5.33$ & $2.5$--$2.6$ & $0.27$ & $0.54$ \\
 &  & Muon, Newton--Schulz & $0.00227$ & $13.9$ & $9.1$ & $5.15$--$5.36$ & $2.6$--$2.7$ & $0.26$ & $0.56$ \\
 &  & steepest descent & $0.00121$ & $28.7$ & $17.2$ & $7.72$--$7.93$ & $3.6$--$3.7$ & $0.21$ & $0.61$ \\
\midrule
forest cover & $64$ & SGD with momentum & $0.0112$ & $5.8$ & $4.7$ & $2.03$--$2.04$ & $2.9$--$2.9$ & $0.65$ & $0.28$ \\
 &  & Muon & $0.00370$ & $15.7$ & $13.6$ & $4.89$--$5.12$ & $3.1$--$3.2$ & $0.66$ & $0.27$ \\
 &  & Muon, Newton--Schulz & $0.00357$ & $16.4$ & $14.1$ & $4.93$--$5.16$ & $3.2$--$3.3$ & $0.65$ & $0.28$ \\
 &  & steepest descent & $0.00134$ & $45.0$ & $37.4$ & $8.07$--$8.40$ & $5.3$--$5.6$ & $0.57$ & $0.33$ \\
\midrule
synthetic & $512$ & SGD with momentum & $0.00898$ & $9.5$ & $7.9$ & $2.41$--$2.43$ & $3.9$--$3.9$ & $0.75$ & $0.20$ \\
 &  & Muon & $0.00835$ & $9.6$ & $8.2$ & $2.84$--$2.95$ & $3.3$--$3.4$ & $0.76$ & $0.18$ \\
 &  & Muon, Newton--Schulz & $0.00811$ & $10.0$ & $8.5$ & $2.83$--$2.94$ & $3.4$--$3.5$ & $0.75$ & $0.19$ \\
 &  & steepest descent & $0.00219$ & $36.9$ & $30.8$ & $5.69$--$6.04$ & $6.1$--$6.5$ & $0.67$ & $0.25$ \\
\midrule
synthetic & $64$ & SGD with momentum & $0.00969$ & $22.4$ & $19.5$ & $2.93$--$2.99$ & $7.5$--$7.7$ & $0.90$ & $0.06$ \\
 &  & Muon & $0.0133$ & $16.0$ & $14.1$ & $3.14$--$3.30$ & $4.8$--$5.1$ & $0.92$ & $0.05$ \\
 &  & Muon, Newton--Schulz & $0.0123$ & $17.3$ & $15.2$ & $3.27$--$3.43$ & $5.1$--$5.3$ & $0.91$ & $0.06$ \\
 &  & steepest descent & $0.00408$ & $52.1$ & $45.8$ & $5.47$--$5.79$ & $9.0$--$9.6$ & $0.88$ & $0.08$ \\
\bottomrule
\end{tabular}

\end{table}

\subsection{Stopping times}\label{app:stopping}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/certificate-stopping-all.pdf}
\caption{\textbf{For the distance and for the average gradient norm, the gain in time exceeds the gain in width in every case.}
The gain in time grows fastest where the published certificate levels off.
Gains in time (solid) and in width (dashed) over the published rule that stops first, against the tolerance, medians over seeds with the range of the gain in time shaded.
Top: the candidate-indexed certificate of the distance and the certificate of Theorem~\ref{thm:suboptimality} (open marks) for SGD on forest cover at four minibatch sizes.
Bottom: the exact momentum certificate for the four momentum methods on the two problems of Section~\ref{sec:momentum-measurements}.
Curves cover the tolerances that the published rule reaches on every seed and after at least $50$ steps.}
\label{fig:stopping-all}
\end{figure}

The SGD runs of Section~\ref{sec:stopping} follow the protocol of Figure~\ref{fig:covertype} on all $581{,}012$ rows, with five seeds at each of $b = 1$, $32$, $256$ and $1024$ for $10^{7}$ gradient evaluations and one run at $b = 256$ for $3.2\times10^{8}$.
The worst-case bounds read no gradient, so at $b = 256$, they are also computed alone, to $2\times10^{9}$ gradient evaluations.
The source's certificates and the recipe's betting envelope are evaluated at every step.
The candidate-indexed certificate and that of Theorem~\ref{thm:suboptimality} are indexed by gradient evaluations and evaluated, with their regions updated, at every step up to $500$, then at steps $0.2\%$ apart.
Both use the bets, the weights, the shells and the rule for the regions of Appendix~\ref{app:values}, the second with $\mu/2$ in place of $\mu$.
The true suboptimality is compared with the tolerances at recorded steps only, first at every step and then at steps spaced geometrically.
At a tolerance of $10^{-3}$ on the suboptimality, the average of Theorem~\ref{thm:suboptimality} meets the tolerance no earlier than the source's average, in medians over seeds at each minibatch size, so the gains there do not come from the change of average.
The suboptimality bounds of \cite{aolaritei2025stopping} and \cite{bonnerjee2026general} for convex objectives can be computed on these runs as well.
Both contain the term $\mathrm{diam}(\mathcal X)^2/(2\sum_{s\le t}\eta_s)$, which alone stays above the tolerances on the suboptimality in Table~\ref{tab:stopping-sgd} on every run, so neither bound reaches one of them.
The momentum runs are those of Section~\ref{sec:momentum-measurements}, repeated from the same seeds, with the published and the ball certificate evaluated at every step.
The exact momentum certificate is evaluated at steps $10\%$ apart, by five updates of the multipliers that start from those of the evaluation before (30 at each of the first five evaluations).
For the gain in width, its value at the published stop is interpolated between the evaluations on either side, on logarithmic scales.
Its rule stops at the first step at which its upper end, the ball certificate or the published one is at most the tolerance, since all three bound $\bar\varepsilon_t$ from above (Theorem~\ref{thm:momentum-exact}).
A certificate evaluated at fixed steps only is still valid, but it can only stop later.
The certificates of SGD bound the squared distance, so a tolerance on the distance stops a run where its square does.
For the gain in width of SGD, the published certificate at its own stop is read as the tolerance just reached at that step.
On every run, every certificate stays above the truth at every step at which the two are compared.

The gain in time follows from the gain in width $w$ and the rate at which the smaller certificate falls.
If it fell on average like $t^{-p}$ between its own stopping step and the published one, the gain in time is $w^{1/p}$, up to the last step of each rule.
On the momentum runs, $p$ is at most $0.81$ at every tolerance up to $1$.
Tables~\ref{tab:stopping-sgd} and~\ref{tab:stopping-momentum} give the stopping steps, and Figure~\ref{fig:stopping-all} the gains in every case.
At $b = 256$, Table~\ref{tab:stopping-sgd} reads the worst-case, sub-Gaussian and envelope columns from the longer runs, since those certificates reach most of its tolerances only there.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At every minibatch size, the certificates that test each candidate stop SGD on forest cover first.}
Thousands of gradient evaluations at which each rule stops, medians over seeds with whole numbers rounded up, and the gains in time and in width over the published rule that stops first.
For the suboptimality, truth is the error of the source's average.
A dash marks a tolerance that is not reached; the betting envelope bounds the distance only.}
\label{tab:stopping-sgd}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrrrrrr@{}}
\toprule
 & & & \multicolumn{4}{c}{published} & candidate- & & \multicolumn{2}{c}{gain in} \\
\cmidrule(lr){4-7}\cmidrule(l){10-11}
$b$ & error & tolerance & worst case & sub-Gaussian & envelope & emp.\ Bernstein & indexed & truth & time & width \\
\midrule
$1$ & distance & $1$ & $3{,}299$ & $3{,}245$ & $75.9$ & $330$ & $12.0$ & $0.2$ & $6.3$ & $2.6$ \\
 & distance & $0.1$ & -- & -- & $7{,}610$ & -- & $1{,}209$ & $20.0$ & $6.3$ & $2.5$ \\
 & suboptimality & $0.1$ & $2{,}850$ & $2{,}790$ &  & $272$ & $7.9$ & $0.2$ & $34.4$ & $44.0$ \\
 & suboptimality & $10^{-3}$ & -- & -- &  & -- & $606$ & $20.2$ & -- & -- \\
\midrule
$32$ & distance & $1$ & $4{,}727$ & $3{,}114$ & $269$ & $120$ & $12.5$ & $0.3$ & $9.5$ & $3.2$ \\
 & distance & $0.1$ & -- & -- & $7{,}520$ & $8{,}373$ & $1{,}208$ & $19.0$ & $6.2$ & $2.5$ \\
 & suboptimality & $0.1$ & $4{,}598$ & $2{,}669$ &  & $97.9$ & $8.6$ & $0.4$ & $11.4$ & $15.1$ \\
 & suboptimality & $10^{-3}$ & -- & -- &  & $6{,}919$ & $608$ & $20.4$ & $11.4$ & $11.6$ \\
\midrule
$256$ & distance & $1$ & $13{,}501$ & $3{,}012$ & $1{,}959$ & $97.5$ & $17.7$ & $1.5$ & $5.5$ & $2.7$ \\
 & distance & $0.1$ & $1{,}369{,}066$ & $317{,}083$ & $22{,}081$ & $6{,}462$ & $1{,}232$ & $20.5$ & $5.2$ & $2.3$ \\
 & suboptimality & $0.1$ & $16{,}017$ & $2{,}569$ &  & $80.9$ & $13.8$ & $1.8$ & $5.9$ & $9.7$ \\
 & suboptimality & $10^{-3}$ & $1{,}615{,}388$ & $269{,}702$ &  & $5{,}363$ & $663$ & $20.5$ & $8.1$ & $8.7$ \\
\midrule
$1024$ & distance & $1$ & -- & $2{,}925$ & $7{,}631$ & $92.2$ & $35.8$ & $1.0$ & $2.6$ & $2.0$ \\
 & distance & $0.1$ & -- & -- & -- & $6{,}064$ & $1{,}360$ & $26.6$ & $4.5$ & $2.2$ \\
 & suboptimality & $0.1$ & -- & $2{,}488$ &  & $85.0$ & $29.7$ & $7.2$ & $2.9$ & $5.0$ \\
 & suboptimality & $10^{-3}$ & -- & -- &  & $5{,}045$ & $828$ & $31.7$ & $6.1$ & $7.5$ \\
\bottomrule
\end{tabular}

\end{table}

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{In all 16 cases, the exact momentum certificate gains more in time than in width.}
Steps at which each rule stops at a tolerance of $0.1$ on the average gradient norm, medians over seeds, with a dash where it is not reached, and the gains of the exact momentum certificate.
The last three columns give the strictest tolerance that the published certificate reaches on every seed and the gains there.}
\label{tab:stopping-momentum}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllrrrrrrrrr@{}}
\toprule
 & & & \multicolumn{4}{c}{stopping step at $0.1$} & \multicolumn{2}{c}{gain in} & strictest & \multicolumn{2}{c}{gain in} \\
\cmidrule(lr){4-7}\cmidrule(lr){8-9}\cmidrule(l){11-12}
problem & $b$ & method & published & ball & exact & truth & time & width & tolerance & time & width \\
\midrule
forest cover & $512$ & SGD with momentum & $13{,}392$ & $5{,}392$ & $5{,}392$ & $1{,}299$ & $2.4$ & $1.5$ & $0.042$ & $2.6$ & $1.8$ \\
 &  & Muon & $7{,}130$ & $1{,}447$ & $1{,}430$ & $367$ & $5.0$ & $2.4$ & $0.032$ & $7.6$ & $2.5$ \\
 &  & Muon, Newton--Schulz & $7{,}280$ & $1{,}310$ & $1{,}300$ & $316$ & $5.6$ & $2.6$ & $0.033$ & $8.0$ & $2.6$ \\
 &  & steepest descent & $9{,}433$ & $1{,}569$ & $1{,}568$ & $165$ & $6.1$ & $2.9$ & $0.038$ & $9.6$ & $3.5$ \\
\midrule
forest cover & $64$ & SGD with momentum & $17{,}412$ & $6{,}117$ & $5{,}971$ & $1{,}300$ & $3.0$ & $1.7$ & $0.067$ & $5.7$ & $2.7$ \\
 &  & Muon & $9{,}421$ & $2{,}144$ & $1{,}730$ & $368$ & $5.4$ & $2.2$ & $0.060$ & $14.8$ & $2.9$ \\
 &  & Muon, Newton--Schulz & $9{,}601$ & $1{,}938$ & $1{,}573$ & $316$ & $6.1$ & $2.3$ & $0.060$ & $16.6$ & $3.0$ \\
 &  & steepest descent & $12{,}431$ & $1{,}994$ & $1{,}730$ & $164$ & $7.3$ & $3.2$ & $0.063$ & $19.1$ & $4.8$ \\
\midrule
synthetic & $512$ & SGD with momentum & $38{,}583$ & $13{,}148$ & $7{,}948$ & $3{,}157$ & $4.9$ & $2.6$ & $0.089$ & $7.7$ & $3.4$ \\
 &  & Muon & $21{,}363$ & $6{,}487$ & $4{,}078$ & $1{,}467$ & $5.2$ & $2.3$ & $0.084$ & $10.9$ & $2.9$ \\
 &  & Muon, Newton--Schulz & $23{,}643$ & $7{,}666$ & $4{,}711$ & $1{,}989$ & $5.0$ & $2.4$ & $0.084$ & $10.2$ & $3.0$ \\
 &  & steepest descent & $24{,}251$ & $4{,}258$ & $2{,}302$ & $627$ & $10.6$ & $3.8$ & $0.084$ & $21.6$ & $5.3$ \\
\midrule
synthetic & $64$ & SGD with momentum & -- & -- & $10{,}098$ & $3{,}175$ & -- & -- & $0.224$ & $19.6$ & $5.3$ \\
 &  & Muon & -- & -- & $9{,}180$ & $1{,}616$ & -- & -- & $0.224$ & $14.4$ & $3.2$ \\
 &  & Muon, Newton--Schulz & -- & -- & $9{,}617$ & $2{,}167$ & -- & -- & $0.224$ & $13.4$ & $3.4$ \\
 &  & steepest descent & -- & -- & $4{,}078$ & $639$ & -- & -- & $0.224$ & $24.1$ & $5.1$ \\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier

\section{The evidence behind a stop}\label{app:evidence}

This appendix extends Section~\ref{sec:evidence} and keeps its setting: a step is one sampled gradient, except in Appendices~\ref{app:evidence-published} and~\ref{app:evidence-values}, where it is one step of SGD with its $b$ gradients.
$\mathsf P_s$ is the law of $g_s$ given $\mathcal F_{s-1}$, which holds the seed.
For a candidate $x \in \mathcal X$, let $\ell_s(x)$ attain the maximum in \eqref{eq:evidence}, with $\ell_s(x) = 0$ at $x = x_s$.

The distance certificates compared in Section~\ref{sec:evidence} are valid query by query on a bounded $\mathcal X$ when $\sigma^2 \ge G^2$, their starting bound $R_0$ is at least $\mathrm{diam}(\mathcal X)^2$ and the first region $\mathcal D_0$ contains $\mathcal X$, as on forest cover.
The source's distance certificates use strong convexity only in the inequality $Z_{s+1} \le a_sZ_s + \eta_s^2\norm{\bar g_s}^2 + X_s/A_s$ for one step of SGD, which holds under (Q2), and their noise events use the bound on the gradients and the independence within a minibatch \cite{aolaritei2026trajectory}.
The recipe states its restricted-secant case for one objective, but its proof uses (Q2) only at the iterates \cite{bonnerjee2026general}, and Theorem~\ref{thm:candidate} assumes nothing beyond Assumption~\ref{ass:query}.
A guarantee that holds only for gradients of one strongly convex objective is weaker: two mean gradients can satisfy (Q2) at a point $z$ although no strongly convex function with its minimizer at $z$ has both.
A rule with such a guarantee is not bound by Theorem~\ref{thm:evidence}.

\subsection{All directions at once}\label{app:evidence-time}

Theorem~\ref{thm:evidence} counts the evidence against one point, and a rule that stops has to exclude every candidate beyond its tolerance.
Let
\[
\mathsf L_t(x) \;=\; \prod_{s\le t}\frac{1}{1+\ell_s(x)\,\Delta_s(x)}
\]
be the likelihood ratio on the first $t$ gradients of the comparison law in the proof of Theorem~\ref{thm:evidence} to the law of the run, up to a part of the comparison law never reached by the run.

\begin{proposition}[A bound on the stopping time]\label{prop:evidence-time}
In the setting of Theorem~\ref{thm:evidence}, let $z_1, \dots, z_J \in \mathcal X$ and weights $\mathsf w_j \ge 0$ with $\sum_j\mathsf w_j = 1$ be fixed in advance, let $\hat x_t$ be $\mathcal F_t$-measurable for every $t$, and let
\[
\mathsf W_t \;=\; \sum_j\mathsf w_j\,\mathsf L_t(z_j)\,\mathbf 1\{\norm{z_j-\hat x_t} > \varepsilon\}
\]
Let $\tau$ be the first step $t$ at which every point of $\mathcal C_t$ lies within distance $\varepsilon$ of $\hat x_t$.
Then for every $T$ and every $\mathsf a > 0$
\[
\textup{Pr}(\tau \le T) \;\le\; \textup{Pr}\Bigl(\min_{t\le T}\mathsf W_t < \mathsf a\Bigr) + \frac{\alpha}{\mathsf a}
\]
\end{proposition}

For a rule that may stop only at the ends of minibatches, both the first step and the minimum run over those steps.
The points may also be drawn at random, independently of the run, since the bound can be averaged over the draw.
For a single point, it reduces to the change of measure behind lower bounds on the delay of change detection \cite{tartakovsky2019asymptotically}.

The proposition turns recorded runs into a bound.
Take $\mathsf a = 4\alpha$ and record on each of $32$ independent runs the first step at which $\mathsf W_t < 4\alpha$.
With confidence $97\%$, the fourth smallest of the $32$ is no later than the first $T$ at which $\textup{Pr}(\min_{t\le T}\mathsf W_t < 4\alpha)$ reaches $\frac14$, because a binomial count with $32$ trials and success probability $\frac14$ is at most $3$ with probability $0.0252$.
On at least half of the runs, the rule then stops at that step or later, whatever the sets $\mathcal C_t$ are.

\subsection{An account of the candidate-indexed certificate}\label{app:evidence-account}

At the edge of its set, where $K_t(x) = 1/\alpha$, the evidence held by the candidate-indexed certificate can differ from the level $\log(1/\alpha)$ by terms with an exact account.
Suppose that there are finitely many bets, and let $\hat\pi_k(x)$ be the share of bet $k$ in the mixture \eqref{eq:candidate-set}, its term divided by $K_t(x)$.

\begin{proposition}[Evidence account]\label{prop:evidence-account}
In the setting of Theorem~\ref{thm:evidence}, let $x \in \mathcal X$ lie in every region $\mathcal D_{s-1}$, $s \le t$, and let every cap $\Lambda_s$ be positive and fixed before $g_s$ is drawn.
Then on every path, with $Y_s = Y_s(x)$ and $\hat\pi_k = \hat\pi_k(x)$,
\begin{equation}\label{eq:evidence-account}
\begin{split}
\mathsf I_t(x) \;=\;& \underbrace{\log K_t(x)}_{\textup{level}}
+ \underbrace{\sum_k\hat\pi_k\log\frac{\hat\pi_k}{\pi_k}}_{\textup{code of the bet}}
+ \underbrace{\sum_k\hat\pi_k\sum_{s\le t}\bigl[\log(1+\ell_kY_s) - \ell_kY_s + \varphi(\ell_k)Y_s^2\bigr]}_{\textup{closed form}}\\
&+ \underbrace{\sum_k\hat\pi_k\sum_{s\le t}\Bigl(\mathsf i_s(x) - \mathbb E_{\mathsf P_s}\log(1+\ell_kY_s)\Bigr)}_{\textup{fixed bets}}
- \underbrace{\sum_k\hat\pi_k\sum_{s\le t}\Bigl(\log(1+\ell_kY_s) - \mathbb E_{\mathsf P_s}\log(1+\ell_kY_s)\Bigr)}_{\textup{luck}}
\end{split}
\end{equation}
The code, the closed form and the loss from the fixed bets are nonnegative.
At a point that is fixed in advance and contained in every region, the luck of each bet $k$ is a martingale in $t$.
\end{proposition}

At a point of the edge, the first term is $\log(1/\alpha)$.
The code is the relative entropy between the shares and the weights fixed in advance.
The closed form is the loss from the use of two sums in place of the product of the bets.
The loss from the fixed bets is due to the use of one fraction of the cap at every step, where the best bet in \eqref{eq:evidence} follows the law of the step.
The certificate is evaluated at its farthest point, which is chosen after the run, so there the luck need not average to zero.

\subsection{The published certificates in nats}\label{app:evidence-published}

The evidence at the edge of the sub-Gaussian certificate, the sphere of its radius, has a closed form when $t$ is large.
Let $\sigma^2 = G^2$, as in the protocol, let $\eta_s = 2/(\mu(s+1))$, and let $\mathsf N_t = \log\frac1\alpha + \log\bigl((m+1)(m+2)\bigr)$ be the level with the code of the clock's epoch $m = m(\widehat V_t)$ in \eqref{eq:stitched}.
Then $A_s\eta_s$ grows like $s^3$.
The recursion \eqref{eq:Uhat} with its boundary alone is solved by
\[
\widehat U_{t+1} \;\approx\; \frac{32}{3}\,\frac{G^2\,\mathsf N_t}{b\,\mu^2\,t}
\]
Near the optimizer, one gradient holds about $\mu^2r^2/(2v)$ nats against a point at a small distance $r$, where $v$ is the variance of the noise along the direction to that point and the mean gradient at the optimizer is zero.
After $bt$ gradients, the edge of the certificate therefore holds about
\[
\underbrace{2\cdot\frac{16}{7}\cdot\frac76}_{16/3}\;\cdot\;\frac{G^2}{v}\;\cdot\;\mathsf N_t
\]
nats.
The factor $2$ comes from one boundary for a whole epoch of the clock, $\frac{16}7$ from weights that grow like $s^3$ where equal weights would use all of the evidence, and $\frac76$ from past envelopes in place of the present one (Appendix~\ref{app:seven-sixths}).
The largest factor is $G^2/v$, the bound on the gradients in place of the variance of the noise.
The empirical-Bernstein certificate puts the measured largest second moment of a minibatch in place of $G^2$ and adds the code of its range to $\mathsf N_t$.
In the noisiest direction, that moment comes close to $v$ as $b$ grows.
These are readings of the recursions for large $t$.
No theorem of this paper rests on them.

\subsection{The comparator information as an entropy between laws of the gradients}\label{app:evidence-unit}

The comparator information of Section~\ref{sec:ledger} is half a squared distance, in units of the covariance $cI$ of a belief about the optimizer.
In one model, it is a relative entropy between two laws of the gradients.
Let the objective be the quadratic $\frac\mu2\norm{\cdot - x^\star}^2$, and let every gradient have independent Gaussian noise of variance $v > 0$ in each coordinate.
Moving the optimizer to $x$ shifts the mean of every gradient by $\mu(x^\star - x)$ at every query point.
So for any rule that chooses the query points from the past gradients and a seed, the relative entropy from the joint law of the seed and the first $n$ gradients to the same law with the optimizer moved to $x$ is
\[
\frac{n\,\mu^2\norm{x-x^\star}^2}{2v} \;=\; \frac{\norm{x-x^\star}^2}{2c}
\qquad\text{at } c = \frac{v}{n\mu^2}
\]
The unit $c$ is the variance that $n$ gradients leave on each coordinate of the optimizer, so a squared radius at a fixed number of nats is proportional to $c$ and falls like $1/n$.
The noise of this model is unbounded, so the model lies outside (Q3).
The entropy compares two quadratics, where the evidence of \eqref{eq:evidence} compares the law of the gradient at each query with the nearest law allowed by (Q2) and (Q3).

\subsection{Protocol and measured values}\label{app:evidence-values}

The runs are projected SGD on forest cover, with the problem, the stepsizes and the level $\alpha = 0.01$ of the SGD runs in Section~\ref{sec:stopping}.
Given the past, a gradient comes from a row drawn uniformly from $581{,}012$, so the maximum in \eqref{eq:evidence} is over averages of that many terms.

\paragraph{Sums along a run.}
Let $m$ and $v$ be the mean and the variance of $\Delta_s(x)$ under $\mathsf P_s$.
To second order in the bet, $\mathsf i_s(x)$ is $m^2/(2(v+m^2))$ where the best bet $m/(v+m^2)$ lies between $0$ and its bound $1/\mathsf c_s(x)$, and $0$ where $m \le 0$.
Sums over the steps of a run start from $b\max\{m,0\}^2/(2(v+m^2))$, with $m$ computed over all rows and $v$ from the covariance of the gradient at the nearest of at most $90$ steps.
They include every step of SGD up to $6{,}000$, and at later steps $t$, one step stands for a block of at most $t/3{,}000$.
At each point of Tables~\ref{tab:evidence-edges} and~\ref{tab:evidence-account}, the exact maximum at $600$ steps, drawn in proportion to the blocks, corrects the sum.
The correction moves a value by at most $1.3\%$ and leaves a standard error of at most $0.4\%$.

\paragraph{Fixed points.}
Table~\ref{tab:evidence-fixed} and the left panel of Figure~\ref{fig:evidence} use $32$ runs at $b = 256$ of $5.4\times10^{6}$ gradient evaluations each.
Intervals of the averages drawn there, at confidence $95\%$ and from the spread over the runs, reach at most $2.5\%$ to each side.
The points were fixed before the runs, at seven distances from $x^\star$: on both sides along the two leading eigenvectors of the covariance of a gradient at $x^\star$, which are the two noisiest directions, and along four directions drawn once.
A certificate of the distance rules a point out at the first step at which the point lies farther from the iterate than the certified radius.
The candidate-indexed certificate is read in this way too, and as the set \eqref{eq:candidate-set}, which rules $x$ out as soon as $K_t(x) \ge 1/\alpha$.
In the drawn directions, the noise is smaller, and every certificate takes more evidence there, in the same order.
There, at the larger distances, the best bet of many steps is its bound.
So here the second-order value is $\ell m - \tfrac12\ell^2(v+m^2)$ at the bet $\ell = \max\{m,0\}/(v+m^2)$ or at the bound if that is smaller.
This value is corrected by the maximum in \eqref{eq:evidence}, computed exactly at every step up to $300$ and at one step in every block of $t/150$ steps after that.
The correction changes a sum by at most $4\%$.
The standard error of a value is at most $0.1\%$.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At every distance and in both groups of directions, the candidate-indexed set rules out a wrong optimum on the least evidence.}
Nats held when a fixed point leaves each certified set, averaged over the runs and four points, for SGD on forest cover at $b = 256$.
A dash marks a distance at which some run ends with some point still inside; the sub-Gaussian certificate excludes none of the points.}
\label{tab:evidence-fixed}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llrrrrrrr@{}}
\toprule
 & & \multicolumn{7}{c}{distance of the point from $x^\star$} \\
\cmidrule(l){3-9}
points & certificate & $0.5$ & $0.3$ & $0.2$ & $0.15$ & $0.1$ & $0.07$ & $0.05$ \\
\midrule
two noisiest directions, both signs & candidate-indexed, set & $27.0$ & $23.5$ & $21.5$ & $21.0$ & $20.5$ & $19.9$ & $19.8$ \\
 & candidate-indexed, ball & $32.7$ & $29.3$ & $27.5$ & $27.0$ & $26.1$ & $26.1$ & -- \\
 & empirical Bernstein & $184.4$ & $166.6$ & $157.3$ & $153.3$ & -- & -- & -- \\
 & betting envelope & $2{,}348$ & -- & -- & -- & -- & -- & -- \\
\midrule
four drawn directions & candidate-indexed, set & $50.3$ & $53.0$ & $52.4$ & $51.9$ & $49.4$ & $47.1$ & $45.3$ \\
 & candidate-indexed, ball & $123.0$ & $158.1$ & $187.8$ & $205.8$ & $218.2$ & $226.4$ & $220.6$ \\
 & empirical Bernstein & $891.6$ & $1{,}205$ & $1{,}477$ & $1{,}640$ & -- & -- & -- \\
 & betting envelope & $12{,}110$ & -- & -- & -- & -- & -- & -- \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{Edges.}
Table~\ref{tab:evidence-edges} gives the least evidence on the sphere of the certified radius about the last iterate, found by descent from six directions.
The closed forms are those of Appendix~\ref{app:evidence-published} for the noisiest direction, where the empirical-Bernstein one takes the largest second moment of a minibatch, averaged over the second half of the run.
The measured values lie within $5\%$ of the closed form for the sub-Gaussian certificate and within $20\%$ for the empirical-Bernstein one.
The betting envelope tests the means of minibatches, and its evidence grows with $b$.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{The least evidence on the sphere of the certified radius is above $6{,}000$ nats for the sub-Gaussian certificate and below $24$ for the candidate-indexed one.}
In nats, for the sphere about the last iterate after $10^{7}$ gradient evaluations ($10^{6}$ at $b = 1$), one row per run, three of them at $b = 256$.}
\label{tab:evidence-edges}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
 & \multicolumn{2}{c}{sub-Gaussian} & \multicolumn{2}{c}{empirical Bernstein} & betting & candidate- \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
$b$ & measured & closed form & measured & closed form & envelope & indexed \\
\midrule
$1$ & $6{,}746$ & $6{,}971$ & $637.8$ & $597.2$ & $144.0$ & $13.5$ \\
\midrule
$32$ & $6{,}705$ & $6{,}832$ & $163.6$ & $163.8$ & $146.0$ & $15.5$ \\
\midrule
$256$ & $6{,}507$ & $6{,}633$ & $123.0$ & $123.2$ & $907.1$ & $15.7$ \\
 & $6{,}330$ & $6{,}633$ & $99.0$ & $123.2$ & $838.3$ & $13.2$ \\
 & $6{,}605$ & $6{,}633$ & $136.1$ & $123.2$ & $942.2$ & $23.8$ \\
\midrule
$1024$ & $6{,}343$ & $6{,}472$ & $114.8$ & $115.3$ & $12{,}851$ & $16.7$ \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{The account.}
Table~\ref{tab:evidence-account} and the middle panel of Figure~\ref{fig:evidence} evaluate \eqref{eq:evidence-account} on the same runs, at the point of the candidate-indexed set that lies farthest from the last iterate.
The luck is computed from the drawn gradients.
The five terms add up to the evidence.
On every run, the fixed bets are the largest term and more than half of what the certificate holds beyond the level.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{Most of the evidence that the candidate-indexed certificate holds beyond the level comes from its fixed bets.}
The terms of Proposition~\ref{prop:evidence-account} in nats, one row per run; the evidence is the sum of the first four less the luck.}
\label{tab:evidence-account}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$b$ & level & code of the bet & closed form & fixed bets & luck & evidence \\
\midrule
$1$ & $4.6$ & $3.3$ & $0.4$ & $9.9$ & $1.8$ & $16.4$ \\
\midrule
$32$ & $4.6$ & $4.0$ & $0.1$ & $13.4$ & $2.6$ & $19.5$ \\
\midrule
$256$ & $4.6$ & $4.0$ & $0.1$ & $13.6$ & $2.7$ & $19.7$ \\
 & $4.6$ & $4.0$ & $0.1$ & $16.0$ & $-8.9$ & $33.6$ \\
 & $4.6$ & $4.0$ & $0.1$ & $12.0$ & $-0.7$ & $21.4$ \\
\midrule
$1024$ & $4.6$ & $4.0$ & $0.1$ & $14.7$ & $2.9$ & $20.5$ \\
\bottomrule
\end{tabular}

\end{table}

\paragraph{The bound on the stopping time.}
Table~\ref{tab:evidence-bound}, and the bound in the right panel of Figure~\ref{fig:evidence}, use $32$ runs at $b = 256$ for each tolerance.
Every run has its own $2{,}400$ points of equal weight, drawn independently of its gradients.
Their directions from $x^\star$ are those of Gaussian vectors with covariance $\Sigma^p$, where $\Sigma$ is the covariance of a gradient at $x^\star$ and $p$ is $\frac12$, $1$, $2$ or $4$, and their distances lie in four shells between $1$ and $1.35$ times the tolerance.
$\mathsf W_t$ is read after every minibatch, with $\hat x_t$ the iterate.
On every run, its first step below $4\alpha$ lies within the steps computed.
The best bets come from the first four moments of $\Delta_s(x)$: the mean over all rows at every step, the covariance of the gradient at the nearest of at most $70$ steps and the higher two from $60{,}000$ rows.
Where a bet is large, it is solved for on $20{,}000$ rows.
On eight of the runs at the tolerance $0.1$, with $\mathsf W_t$ over $64$ of the points, bets computed from all rows move the first step below $4\alpha$ by at most $0.3\%$.
The stops of the two certificates in the table are medians over the five runs of Section~\ref{sec:stopping} (one run for the empirical-Bernstein one at $0.05$), at the nearest recorded tolerances, $0.1995$, $0.1$ and $0.0501$.

\begin{table}[h]
\centering
\setlength{\belowcaptionskip}{6pt}
\caption{\textbf{At each tolerance, the candidate-indexed certificate stops $6.6$ to $7.0$ times later than the bound on the median stop of a rule that is valid query by query and certifies the iterate between minibatches.}
Thousands of gradient evaluations for SGD on forest cover at $b = 256$, by the tolerance on the distance.
The column headed truth is the median first step at which the error itself is within the tolerance.
The next three columns give the least, the fourth smallest and the median, over the runs, of the first steps at which $\mathsf W_t < 4\alpha$.
The fourth smallest is the bound.
The last two columns are the median stops of two certificates in the runs of Section~\ref{sec:stopping}.
Whole numbers are rounded up.}
\label{tab:evidence-bound}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
tolerance & & \multicolumn{3}{c}{first step with $\mathsf W_t < 4\alpha$} & candidate- & empirical \\
\cmidrule(lr){3-5}
$\varepsilon$ & truth & least & fourth & median & indexed & Bernstein \\
\midrule
$0.2$ & $6.8$ & $38.1$ & $44.3$ & $52.6$ & $311.3$ & $1{,}712$ \\
\midrule
$0.1$ & $21.4$ & $152.8$ & $178.9$ & $205.1$ & $1{,}232$ & $6{,}462$ \\
\midrule
$0.05$ & $75.0$ & $607.5$ & $716.5$ & $841.7$ & $4{,}743$ & $25{,}119$ \\
\bottomrule
\end{tabular}

\end{table}

\FloatBarrier
\section{Proofs}\label{app:proofs}

\begin{proof}[Proof of Lemma~\ref{lem:onestep}]
Expanding the unprojected step,
$\norm{y_t - x^\star}^2 = Z_t - 2\eta_t\ip{\bar g_t}{x_t - x^\star} + \eta_t^2\norm{\bar g_t}^2$.
The definition of $P_t$ gives $Z_{t+1} = \norm{y_t-x^\star}^2 - P_t$.
The projection defect satisfies $P_t \ge 0$ because $x^\star \in \mathcal X$ and Euclidean projection onto a closed convex set does not increase the distance to any of its points.
Splitting $\bar g_t = \tilde g_t + \bar\xi_t$ and using the algebraic identity $\ip{\tilde g_t}{x_t - x^\star} = \bigl(f(x_t) - f(x^\star)\bigr) + \bigl(f(x^\star) - f(x_t) - \ip{\tilde g_t}{x^\star - x_t}\bigr) = D_t + B_t$ yields \eqref{eq:onestep}.
Inequality \eqref{eq:strong-convexity} at $(x, y) = (x_t, x^\star)$ with $g = \tilde g_t$ gives $B_t \ge \tfrac{\mu}{2}Z_t$.
First-order optimality of $x^\star$ on $\mathcal X$ supplies a subgradient $g^\star \in \partial f(x^\star)$ with $\ip{g^\star}{y - x^\star} \ge 0$ for every $y \in \mathcal X$; applying \eqref{eq:strong-convexity} at $(x, y) = (x^\star, x_t)$ with that $g^\star$ gives $D_t \ge \ip{g^\star}{x_t - x^\star} + \tfrac{\mu}{2}Z_t \ge \tfrac{\mu}{2}Z_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:telescoped}]
By Lemma~\ref{lem:onestep} and the definition of $\kappa_s$,
$Z_{s+1} = a_sZ_s + \eta_s^2\norm{\bar g_s}^2 + 2\eta_s\ip{\bar\xi_s}{x^\star - x_s} - \kappa_s - P_s$.
Multiplying by $A_s$ and using $A_sa_s = A_{s-1}$ (with $A_{t_0-1}=1$),
$A_sZ_{s+1} = A_{s-1}Z_s + A_s\eta_s^2\norm{\bar g_s}^2 + X_s - A_s(\kappa_s + P_s)$.
Summing over $s = t_0, \dots, t$ telescopes the first term to $Z_{t_0}$ and gives \eqref{eq:telescoped}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recipe}]
By \eqref{eq:recipe-boundary}, $A_t\widetilde R_{t+1} = R_0 + \sum_{s=t_0}^t A_s\eta_s^2\norm{\bar g_s}^2 + \mathfrak U_t$.
Subtracting \eqref{eq:telescoped} and dividing by $A_t$,
\[
\widetilde R_{t+1} - Z_{t+1} = \frac{R_0 - Z_{t_0}}{A_t} + \frac{1}{A_t}\sum_{s=t_0}^t A_s(\kappa_s + P_s) + \frac{\mathfrak U_t - \bar X_t}{A_t}
\]
and inserting $\pm\mathfrak U^{\mathrm{lat}}_t$ and $\pm\mathfrak U^{\mathrm{dir}}_t$ gives \eqref{eq:recipe}.
On the coverage event, $\sqrt{Z_s} \le \sqrt{\widetilde R_s}$ for $t_0 \le s \le t$, so monotonicity of $\mathcal T_t$ in its first arguments gives $\mathfrak U^{\mathrm{lat}}_t \le \mathfrak U_t$.
Monotonicity in its second arguments and $n^{\mathrm{dir}}_s \le n_s$ give $\mathfrak U^{\mathrm{dir}}_t \le \mathfrak U^{\mathrm{lat}}_t$ everywhere.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:distledger}]
The certificate \eqref{eq:Uhat} is a recursive envelope with $\mathfrak U_t = 4\mathfrak H_\alpha(\widehat V_t)$ and $\mathfrak U^{\mathrm{lat}}_t = \mathfrak U^{\mathrm{dir}}_t = 4\mathfrak H_\alpha(V_t)$.
So \eqref{eq:recipe} reads \eqref{eq:distledger}, with its directional component zero.
Nonnegativity of the first three components is Lemma~\ref{lem:onestep} plus $R_0 \ge Z_{t_0}$; on the coverage event $Z_s \le R_s$ for all $t_0 \le s \le t$, so $V_t \le \widehat V_t$ termwise, and since $\mathfrak H_\alpha$ is nondecreasing, the substitution component is nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:selfinflation}]
Divide \eqref{eq:distledger} by $Z_{t+1}$: the initialization, curvature, and projection components sum to $\gamma$, the boundary component is $\beta - \xi$ by definition of $\beta$ and $\xi$, and the substitution component is $\bigl(4\mathfrak H_\alpha(\widehat V_t) - 4\mathfrak H_\alpha(V_t)\bigr)/(A_tZ_{t+1}) = (\zeta\sqrt{\bar\rho} - 1)\beta$ by definition of $\zeta$ and $\bar\rho$.
Adding $1$ from $Z_{t+1}/Z_{t+1}$ and collecting terms gives \eqref{eq:selfinflation}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:candidate-ledger}]
The first two steps of the proof of Lemma~\ref{lem:onestep} use no property of $x^\star$, so for every $x$, $\norm{x_{s+1} - x}^2 = \norm{x_s - x}^2 - 2\eta_s\ip{\bar g_s}{x_s - x} + \eta_s^2\norm{\bar g_s}^2 - P_s(x)$.
Multiplying by $A_s$ and using $A_s - 2\mu\eta_sA_s = A_sa_s = A_{s-1}$, with $A_{t_0-1} = 1$,
\[
A_s\norm{x_{s+1} - x}^2 = A_{s-1}\norm{x_s - x}^2 + 2A_s\eta_s\Delta_s(x) + A_s\eta_s^2\norm{\bar g_s}^2 - A_sP_s(x)
\]
and summing over $s = t_0, \dots, t$ gives the identity.
At $x = x^\star$, $\ip{\tilde g_s}{x_s - x^\star} = D_s + B_s$ and $\bar g_s = \tilde g_s + \bar\xi_s$ give $2A_s\eta_s\Delta_s(x^\star) = 2A_s\eta_s(\mu Z_s - D_s - B_s) + 2A_s\eta_s\ip{\bar\xi_s}{x^\star - x_s} = -A_s\kappa_s + X_s$, and summing gives $\Phi_t(x^\star) = \bar X_t - \sum_{s=t_0}^t A_s\kappa_s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
(i) The source's validity argument for each boundary first shows that, with probability at least $1-\alpha$, the noise sum stays below the boundary at the true distances: $\bar X_t \le \mathfrak U_t(x^\star)$ for every $t \ge t_0$, by \cite[Lemma~2.1 and Proposition~2.2]{aolaritei2026trajectory} for the sub-Gaussian boundary and \cite[Theorem~3.3 and Proposition~4.1]{aolaritei2026trajectory} for the empirical-Bernstein boundary.
Its domination step, which puts the envelopes in place of the true distances and $\lambda_{\max}(\widehat\Sigma_s)$ in place of the directional second moment, comes after.
On that event, Lemma~\ref{lem:candidate-ledger} and $\kappa_s \ge 0$ give $\Phi_\tau(x^\star) = \bar X_\tau - \sum_s A_s\kappa_s \le \mathfrak U_\tau(x^\star)$ for every $\tau \ge t_0$.
Since $x^\star \in \mathcal X$ and $Z_{t_0} \le R_0$, the point $x^\star$ lies in every $E_t$.

(ii) Fix $x \in E_t$ and argue by induction on $s$.
At $s = t_0$, $\norm{x_{t_0} - x}^2 \le R_0 = \widetilde R_{t_0}$.
Suppose $\norm{x_s - x}^2 \le \widetilde R_s$ for $t_0 \le s \le \tau$, with $\tau \le t$.
Each argument of $\mathcal T_\tau$ in $\mathfrak U_\tau(x)$ is then at most the corresponding argument in $\mathfrak U_\tau$: the scales by hypothesis, and for the empirical-Bernstein boundary the factors because $(x_s - x)^\top\widehat\Sigma_s(x_s - x) \le \lambda_{\max}(\widehat\Sigma_s)\norm{x_s - x}^2$.
Monotonicity of $\mathcal T_\tau$ gives $\mathfrak U_\tau(x) \le \mathfrak U_\tau$.
Since $x \in \mathcal X$, every $P_s(x) \ge 0$, so Lemma~\ref{lem:candidate-ledger}, $\Phi_\tau(x) \le \mathfrak U_\tau(x)$ and \eqref{eq:recipe-boundary} give $A_\tau\norm{x_{\tau+1} - x}^2 \le R_0 + \sum_{s=t_0}^\tau A_s\eta_s^2\norm{\bar g_s}^2 + \mathfrak U_\tau = A_\tau\widetilde R_{\tau+1}$.

(iii) The certificate $\varepsilon_t(x_{t+1})$ is a function of the observations up to $t$.
For an instance of the class and an observation sequence with $Z_{t_0} \le R_0$ and $\bar X_\tau \le \mathfrak U_\tau(x^\star)$ for $t_0 \le \tau \le t$, the argument of (i) gives $x^\star \in E_t$, so $Z_{t+1} \le \varepsilon_t(x_{t+1})$.
Conversely, fix the observations up to $t$ and a point $x \in E_t$.
The objective $f_x(y) = \tfrac\mu2\norm{y - x}^2$ is $\mu$-strongly convex with minimizer $x \in \mathcal X$, and $\norm{x_{t_0} - x}^2 \le R_0$.
For the sub-Gaussian boundary, let its oracle return $\mu(y - x)$ plus independent noise $\mathcal N(0, \sigma^2 I)$, which is $\sigma^2$-sub-Gaussian and has every observation sequence in its support.
For the empirical-Bernstein boundary, let its oracle draw at each query point $x_s$ from a finitely supported law on the ball of radius $G$ with mean $\mu(x_s - x)$ whose support holds the observed gradients.
The law exists: a small mass on each observed gradient and the remaining mass on one point near $\mu(x_s - x)$ fix the mean.
Since $\norm{\mu(x_s - x)} \le \mu\,\mathrm{diam}(\mathcal X) < G$, that point lies in the ball.
Under $f_x$, $D_s + B_s = \mu\norm{x_s - x}^2$, so the curvature slack vanishes.
The noise sum of that objective is then $\Phi_\tau(x)$, by Lemma~\ref{lem:candidate-ledger} at its minimizer, while its boundary at the true distances is $\mathfrak U_\tau(x)$.
So $x \in E_t$ says that under $f_x$ the observation sequence meets the conditions of (iii).
Every $c_t$ of the theorem therefore satisfies $c_t \ge \norm{x_{t+1} - x}^2$.
Taking the supremum over $x \in E_t$ gives $c_t \ge \varepsilon_t(x_{t+1})$, which holds by convention when $E_t$ is empty.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exact-split}]
The nonempty set $E_t$ lies in the ball of radius $\sqrt{R_0}$ about $x_{t_0}$, so its closure is compact and $\tilde x$ exists.
By \eqref{eq:recipe-boundary}, $A_t\widetilde R_{t+1} = R_0 + \sum_s A_s\eta_s^2\norm{\bar g_s}^2 + \mathfrak U_t$, and subtracting Lemma~\ref{lem:candidate-ledger} at $x = \tilde x$ gives the first identity.
Subtracting Theorem~\ref{thm:telescoped} from Lemma~\ref{lem:candidate-ledger} at $x = \tilde x$ and inserting $\pm\,\mathfrak U^{\mathrm{dir}}_t$ gives the second.
The conditions $\norm{x - x_{t_0}}^2 \le R_0$, $x \in \mathcal X$ and, by Theorem~\ref{thm:exact}(ii), $\norm{x_s - x}^2 \le \widetilde R_s$ for $t_0 \le s \le t$ are closed in $x$, so they hold at $\tilde x$.
The first gives the sign of the first term and the second gives $P_s(\tilde x) \ge 0$.
The third gives $\mathfrak U_t(\tilde x) \le \mathfrak U_t$ by monotonicity of $\mathcal T_t$, as in the proof of Theorem~\ref{thm:exact}(ii).
On $E_t$, $\Phi_t(x) \le \mathfrak U_t(x) \le \mathfrak U_t$, and $\{x : \Phi_t(x) \le \mathfrak U_t\}$ is closed, so $\Phi_t(\tilde x) \le \mathfrak U_t$, the sign of the sum of the last two terms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:candidate}]
Let $\tau = \inf\{t \ge 1 : x^\star \notin C_t\}$, with $\inf\emptyset = \infty$.
Each $C_t$ is computed from $\mathcal F_t$-measurable quantities, so $\{\tau \ge s\} = \{x^\star \in C_1, \dots, C_{s-1}\}$ is $\mathcal F_{s-1}$-measurable.
On $\{\tau \ge s\}$, the point $x^\star$ lies in $\mathcal D_{s-1}$: for $s = 1$ by hypothesis, and for $s \ge 2$ because $x^\star \in C_{s-1} \subseteq \mathcal D_{s-1}$.
There Cauchy--Schwarz and (Q3) give $\Delta_s(x^\star) \ge -\norm{x_s - x^\star}\,\norm{g_s} \ge -\Lambda_s$, so $Y_s(x^\star) \ge -1$.
When $\Lambda_s > 0$, (Q1) and (Q2) give $\mathbb E[Y_s(x^\star) \mid \mathcal F_{s-1}] = \bigl(\mu\norm{x_s - x^\star}^2 - \ip{x_s - x^\star}{\tilde g_s}\bigr)/\Lambda_s \le 0$, since $\Lambda_s$ is $\mathcal F_{s-1}$-measurable; otherwise $Y_s(x^\star) = 0$.

The inequality of \cite{fan2015exponential} states that $\exp(\ell y - \varphi(\ell)y^2) \le 1 + \ell y$ for every $y \ge -1$ and $\ell \in [0,1)$.
Let $\widehat Y_s = Y_s(x^\star)\mathbf 1\{\tau \ge s\}$ and $N_t = \sum_k\pi_k\prod_{s=1}^t(1 + \ell_k\widehat Y_s)$.
Each factor is at least $1 - \ell_k > 0$ and has conditional mean at most one given $\mathcal F_{s-1}$.
So $N_t$ is a nonnegative supermartingale with $N_0 = \sum_k\pi_k \le 1$, by monotone convergence when the mixture has infinitely many bets.
For $t \le \tau$, the inequality of \cite{fan2015exponential}, applied to each factor, gives $K_t(x^\star) \le N_t$.
On $\{\tau < \infty\}$, the point $x^\star$ lies in $\mathcal D_{\tau-1} \setminus C_\tau$, so $K_\tau(x^\star) \ge 1/\alpha$ and $\sup_t N_t \ge 1/\alpha$.
Ville's inequality \cite{ville1939b} bounds the probability that a nonnegative supermartingale ever reaches $1/\alpha$ by $\alpha$ times its initial value, so $\text{Pr}(\tau < \infty) \le \alpha$.
On $\{\tau = \infty\}$, the point $x^\star$ lies in every $C_t$, which gives $\norm{\hat x_t - x^\star} \le \sup_{x\in C_t}\norm{\hat x_t - x}$ for every point $\hat x_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:suboptimality}]
Write $D_s = f(x_s) - f(x^\star) \ge 0$.
The inequality \eqref{eq:strong-convexity} at $x_s$ and $x^\star$, with the subgradient $\tilde g_s$, gives
\[
\mathbb E[\Delta_s(x^\star) \mid \mathcal F_{s-1}] \;=\; \frac\mu2\norm{x_s - x^\star}^2 - \ip{x_s - x^\star}{\tilde g_s} \;\le\; -D_s
\]
Let $\tau = \inf\{t \ge 1 : x^\star \notin C_t\}$.
As in the proof of Theorem~\ref{thm:candidate}, $\{\tau \ge s\}$ is $\mathcal F_{s-1}$-measurable, and on it $x^\star \in \mathcal D_{s-1}$ and $Y_s(x^\star) \ge -1$.
There, for $\ell \in [0,1)$ and $\Lambda_s > 0$, the inequality of \cite{fan2015exponential} gives
\[
\mathbb E\bigl[\exp\bigl(\ell Y_s(x^\star) - \varphi(\ell)Y_s(x^\star)^2\bigr) \mid \mathcal F_{s-1}\bigr] \;\le\; 1 + \ell\,\mathbb E[Y_s(x^\star) \mid \mathcal F_{s-1}] \;\le\; 1 - \ell\,\frac{D_s}{\Lambda_s} \;\le\; \exp\Bigl(-\ell\,\frac{D_s}{\Lambda_s}\Bigr)
\]
Let $v^\star_t$ be the sum of $D_s/\Lambda_s$ over the steps $s \le t$ with $\Lambda_s > 0$; each term is $\mathcal F_{s-1}$-measurable.
Stopped at $\tau$, the left side of \eqref{eq:suboptimality-set} at $x = x^\star$ and $v = v^\star_t$ is therefore a nonnegative supermartingale with initial value at most one, by monotone convergence when the mixture has infinitely many bets.
By Ville's inequality \cite{ville1939b}, it stays below $1/\alpha$ at every $t$ with probability at least $1-\alpha$.
On that event, $v^\star_t \ge 0$ gives $K_t(x^\star) < 1/\alpha$ at every $t \le \tau$, so $x^\star$ never leaves $C_t$ and $\tau = \infty$.
So at every $t$, the point $x^\star \in \mathcal D_{t-1}$ satisfies \eqref{eq:suboptimality-set} with $v = v^\star_t$, and $v^\star_t \le v_t$.
Convexity of $f$ gives $f(\bar x^{\Lambda}_t) - f(x^\star) \le v^\star_t/\Omega_t$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:reach}]
(a) With the natural filtration, $x_s$ is $\mathcal F_{s-1}$-measurable because $\eta_{s-1}$ is predictable, and $\bar g_s$ is $\mathcal F_s$-measurable, which is (Q1).
Since $\tilde g_s \in \partial f(x_s)$ and $\ip{\tilde g_s}{x_s - x^\star} = D_s + B_s$, Lemma~\ref{lem:onestep} gives (Q2).
The gradient bound gives $\norm{\bar g_s} \le G$, which is (Q3).

(b) Order the evaluations $(s, i)$ lexicographically, with $\mathcal F_{s,i}$ generated by $\mathcal F_{s-1}$ and $g_s^{(1)}, \dots, g_s^{(i)}$.
Both parts of (Q1) hold: $x_s$ is $\mathcal F_{s-1}$-measurable and $g_s^{(i)}$ is $\mathcal F_{s,i}$-measurable.
The gradients of a step are conditionally independent given $\mathcal F_{s-1}$ with mean $\tilde g_s$, so $\mathbb E[g_s^{(i)} \mid \mathcal F_{s,i-1}] = \tilde g_s$ and (Q2) follows as in (a) or (c).
The gradient bound gives (Q3) with $G_s = G$.
A region updated only at step boundaries is fixed before every evaluation of the step, so each evaluation has the cap $\Lambda_s$.
The proof of Theorem~\ref{thm:candidate} does not use distinct query points or a region that changes at every index.
It therefore applies to this sequence at every evaluation, every step boundary included.

(c) For heavy-ball momentum, AdaGrad and Adam, the query point is the current iterate, a function of the earlier gradients.
For Nesterov momentum, it is the look-ahead point, a function of the earlier iterates and gradients.
The current gradient enters only the step that produces the next query point, so (Q1) holds whatever the stepsizes.
At a query point $x_s \in \mathcal X$, the oracle of Section~\ref{sec:setting} returns gradients whose conditional mean $\tilde g_s$ lies in $\partial f(x_s)$.
Strong convexity and first-order optimality then give $\ip{\tilde g_s}{x_s - x^\star} \ge \mu\norm{x_s - x^\star}^2$, as in the proof of Lemma~\ref{lem:onestep}, which is (Q2).
The gradient bound gives (Q3).

(d) The parameter $x_s$ is $\mathcal F_{s-1}$-measurable and the update direction $g_s$ is $\mathcal F_s$-measurable.
With transitions sampled independently from the stationary distribution, $\tilde g_s = \Theta(x_s - x^\star)$ for the fixed matrix $\Theta$ of the mean update and its fixed point $x^\star$, as in the proof of Proposition~\ref{prop:recipe-envelopes}.
So $\ip{x_s - x^\star}{\tilde g_s} = (x_s - x^\star)^\top\tfrac12(\Theta + \Theta^\top)(x_s - x^\star) \ge \mu\norm{x_s - x^\star}^2$, which is (Q2).
(Q3) holds by the choice of $G_s$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:recipe-envelopes}]
The proof of Lemma~\ref{lem:onestep} uses the selection $\tilde g_t$ only to name the term $\ip{\tilde g_t}{x_t - x^\star} = D_t + B_t$.
So \eqref{eq:telescoped}, which involves $\tilde g_s$ only through $\kappa_s$ and $\bar\xi_s = \bar g_s - \tilde g_s$, holds for any conditional mean $\tilde g_s$ of $\bar g_s$ with $\kappa_s = 2\eta_s(\ip{\tilde g_s}{x_s - x^\star} - \mu Z_s)$.
The argument of the proof of Theorem~\ref{thm:recipe} is then unchanged.
For TD(0) with transitions sampled independently from the stationary distribution, the conditional mean of the update direction is $\Theta(x_s - x^\star)$ for a fixed matrix $\Theta$ and the fixed point $x^\star$ \cite{bonnerjee2026general}.
Then $\ip{\tilde g_s}{x_s - x^\star} = (x_s - x^\star)^\top\tfrac12(\Theta + \Theta^\top)(x_s - x^\star) \ge \mu Z_s$, the restricted secant inequality for TD(0), when $\mu$ is at most the smallest eigenvalue of $\tfrac12(\Theta + \Theta^\top)$.

For the envelopes of the proposition, with $\bar g_s$ the update direction for TD(0), write $\vartheta_s = 2A_s\eta_s\sqrt{\widetilde R_s}$ for the scale that stands in for $2A_s\eta_s\sqrt{Z_s}$.
Let $G$ bound every $\norm{\bar g_s}$; the starting value $\widetilde R_{t_0} = R_0 \ge Z_{t_0}$ holds by hypothesis.
Each of the three constructions fixes a grid of exponents $\upsilon_k > 0$ with weights $\varpi_k > 0$ and keeps the exponents admissible at $t$, those with $\upsilon_kG\max\{1, \max_{s\le t}\vartheta_s\} < 1$ \cite{bonnerjee2026general}.
For an admissible exponent, it accumulates
\[
J_k = \sum_{s=t_0}^t\frac{n_s^2}{G^2}\,\varphi(G\upsilon_k\vartheta_s),
\qquad
J_k = \sum_{s=t_0}^t\frac{n_s^2(\upsilon_k\vartheta_s)^2}{2(1 - G\upsilon_k\vartheta_s)},
\qquad
J_k = \sum_{s=t_0}^t\varphi(\upsilon_k\vartheta_sn_s)
\]
under the variance sums of the recipe's text, under sub-gamma sums and for betting, respectively.
The running-maximum form of the stitching envelope, in Section~3.1.2 of \cite{bonnerjee2026general}, replaces the sub-gamma sum $J_k$ by
\[
\sum_{s=t_0}^t\frac{n_s^2(\upsilon_k\vartheta_s)^2}{2(1 - G\upsilon_k\max_{r\le t}\vartheta_r)}
\]
which is at least as large.
The discrete-mixture boundary is the supremum of the $v$ at which $\sum_k\varpi_k\exp(\upsilon_kv - J_k) < 1/\alpha$ over the admissible exponents.
The stitching boundary is the smallest value of $\bigl(\log(1/(\alpha\varpi_k)) + J_k\bigr)/\upsilon_k$ over the admissible exponents.
The betting envelope is the largest $z \in [0, R_\star]$, with $R_\star = G^2/\mu^2$, at which
\[
\sum_k\varpi_k\exp\Bigl(\upsilon_k\Bigl(A_tz - R_0 - \sum_{s=t_0}^tA_s\eta_s^2\norm{\bar g_s}^2\Bigr) - J_k + H_k(z)\Bigr) \le 1/\alpha
\]
over the admissible exponents, or zero if no such $z$ exists, where the window bonus $H_k(z) \ge 0$ depends on $z$ and the iterates but not on the scales or the factors.
The discrete-mixture and stitching envelopes are confined to $[0, R_\star]$ in the same way.
With no admissible exponent, the weighted sums are empty.
The discrete-mixture and stitching boundaries are then infinite.
The inequality defining the betting envelope reduces to $0 \le 1/\alpha$ and holds at every $z \in [0, R_\star]$.
Each of the three envelopes therefore equals $R_\star$.
Every $J_k$ is nondecreasing in each $\vartheta_s$ and each $n_s$, because $\varphi$ and $u \mapsto u^2/(2(1-u))$ are nondecreasing on $[0,1)$.
Under the running-maximum form, each term of $J_k$ is nondecreasing in $\vartheta_s$, $n_s$ and $\max_{r\le t}\vartheta_r$, so the same holds.
A larger $\max_s\vartheta_s$ only removes admissible exponents.
The weighted sums above are therefore nonincreasing in each $\vartheta_s$ and each $n_s$, at every $v$ and every $z$.
The discrete-mixture and stitching boundaries and the betting envelope are then nondecreasing in them.
Confining them to $[0, R_\star]$ keeps them nondecreasing.
For $0 < \eta_s < 1/(2\mu)$, the factor $A_s\eta_s$ is positive, so $\vartheta_s$ increases with $\sqrt{\widetilde R_s}$.
Each $\mathcal T_t$ is therefore nondecreasing in each argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:leak}]
From \eqref{eq:onestep}, isolating $2\eta_sD_s$ and dividing by $2\eta_s$,
\[
D_s = \frac{Z_s - Z_{s+1} - P_s}{2\eta_s} - B_s + \ip{\bar\xi_s}{x^\star - x_s} + \frac{\eta_s}{2}\norm{\bar g_s}^2
\]
Substituting $B_s = \tfrac{\mu}{2}Z_s + \psi_s$, multiplying by $w_s$, and summing,
\[
\sum_s w_sD_s = \sum_s \frac{w_s(1-\mu\eta_s)}{2\eta_s}Z_s - \sum_s \frac{w_s}{2\eta_s}Z_{s+1}
+ \sum_s w_s\ip{\bar\xi_s}{x^\star-x_s} + \frac12\sum_s w_s\eta_s\norm{\bar g_s}^2 - \sum_s w_s\psi_s - \sum_s \frac{w_s}{2\eta_s}P_s
\]
Shifting the index in the second sum, $\sum_{s=t_0}^{T} \tfrac{w_s}{2\eta_s}Z_{s+1} = \sum_{s=t_0+1}^{T} \tfrac{w_{s-1}}{2\eta_{s-1}}Z_s + \tfrac{w_T}{2\eta_T}Z_{T+1}$, and combining with the first sum under the stated convention produces $\sum_s\lambda_sZ_s - \tfrac{w_T}{2\eta_T}Z_{T+1}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:zeroleak}]
$\lambda_s = 0$ rearranges to the stated recursion, which determines $w_s$ from $w_{s-1}$ since $\eta_s(1-\mu\eta_s) > 0$; uniqueness up to the scale $w_{t_0}$ follows by induction.
For $\eta_s = 2/(\mu(s+1))$, $\tfrac{1-\mu\eta_s}{2\eta_s} = \tfrac{\mu(s-1)}{4}$, so the recursion reads $w_s\tfrac{s-1}{4} = w_{s-1}\tfrac{s}{4}$, that is $w_s(s-1) = w_{s-1}s$, solved by $w_s \propto s$; direct substitution gives $\lambda_s = \tfrac{\mu s(s-1)}{4} - \tfrac{\mu(s-1)s}{4} = 0$ for $s > t_0$ and $\lambda_{t_0} = \tfrac{\mu t_0(t_0-1)}{4}$ at $w_s = s$.
Dividing \eqref{eq:leak} by $S_T$ and applying convexity of $f$ to $\bar x_T$ yields the averaged-side decomposition.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
With $w_s \equiv 1$, $\lambda_s = \tfrac{\mu(s-1)}{4} - \tfrac{\mu s}{4} = -\tfrac{\mu}{4}$ for $s > t_0$, and $\lambda_{t_0} = \tfrac{\mu(t_0-1)}{4}$; the stated identity is \eqref{eq:leak} with these values and $\tfrac{w_T}{2\eta_T} = \tfrac{\mu(T+1)}{4}$.
The energy sum is $\tfrac1\mu\sum_{s=t_0}^T \tfrac{\norm{\bar g_s}^2}{s+1}$; dividing and multiplying by $S_H$ exhibits it as $\tfrac1\mu\,S_H$ times the weighted mean, and $S_H = \log T + O(1)$ by comparison with $\int \mathrm{d}s/s$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:terminal}]
Since $x^\star$ is interior, $\nabla f(x^\star) = 0$.
The $L$-Lipschitzness of the gradient then gives $\norm{\nabla f(x_{t+1})} = \norm{\nabla f(x_{t+1}) - \nabla f(x^\star)} \le L\sqrt{Z_{t+1}}$, hence $0 \le \mathrm{LB}_t \le Z_{t+1}$.
The derivation behind $\widehat U^{\mathrm{sub}}_t$ upper-bounds $S_t^{-1}\sum_s sD_s$ after discarding $-\tfrac{\mu}{4S_t}t(t+1)Z_{t+1} \le -\tfrac{\mu}{4S_t}t(t+1)\mathrm{LB}_t$; retaining the term in $\mathrm{LB}_t$ keeps every inequality in the chain valid on the same event.
The inequality $\mathrm{LB}_t \ge 0$ makes the corrected sequence pointwise no larger.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:closure}]
Write $p = \zeta\beta$.
From \eqref{eq:selfinflation}, $p\sqrt{\bar\rho} = \rho - q$, so $p = (\rho-q)/\sqrt{\bar\rho}$.
The root satisfies $\hat\rho = \tfrac14\bigl(p + \sqrt{p^2+4q}\bigr)^2 = \tfrac{p^2}{4}\bigl(1 + \sqrt{1+u}\bigr)^2$ with $u = 4q/p^2 \ge 0$.
Expanding the square and using $\sqrt{1+u} - 1 = u/(\sqrt{1+u}+1)$,
\[
\hat\rho - p^2
= \frac{p^2}{4}\Bigl(u + 2\bigl(\sqrt{1+u}-1\bigr)\Bigr)
= \frac{p^2 u}{4}\Bigl(1 + \frac{2}{\sqrt{1+u}+1}\Bigr)
= 2q\,\theta(u),
\qquad \theta(u) = \frac12 + \frac{1}{\sqrt{1+u}+1}
\]
and $\theta(u) \in (\tfrac12, 1]$ because $\sqrt{1+u}+1 \ge 2$.
Substituting $p^2 = (\rho-q)^2/\bar\rho$,
\[
\frac{\hat\rho}{\rho\omega} = \frac{\hat\rho\,\bar\rho}{\rho^2}
= \frac{(\rho-q)^2 + 2q\,\theta(u)\,\bar\rho}{\rho^2}
= \Bigl(1 - \frac{q}{\rho}\Bigr)^{2} + 2\,\theta(u)\,\frac{q}{\rho}\,\frac{\bar\rho}{\rho}
\]
which is \eqref{eq:closure}; as $q/\rho \to 0$ with $\bar\rho/\rho$ bounded, the right side tends to $1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:recipe}]
Divide \eqref{eq:recipe} by $Z_{t+1}$.
The initialization, curvature and projection components sum to $\gamma$.
The last three components sum to $(\mathfrak U_t - \bar X_t)/(A_tZ_{t+1})$, which equals $\zeta\sqrt{\bar\rho}\,\beta - \xi$ by the definitions of $\zeta$, $\beta$ and $\xi$.
Adding $1 = Z_{t+1}/Z_{t+1}$ gives \eqref{eq:selfinflation}.
For the certificate \eqref{eq:Uhat} with $\nu_s \equiv \sigma^2/b$, $\bar\rho = \widehat V_t/V_t$, $\mathfrak U_t = 4\mathfrak H_\alpha(\widehat V_t)$ and $\mathfrak U^{\mathrm{lat}}_t = 4\mathfrak H_\alpha(V_t)$, so $\beta$ and $\zeta$ are those of Theorem~\ref{thm:selfinflation}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:greedy}]
Write $A_-$ for the held normalization.
The next-step clock is $V(\eta) = WA_-^2 + 4b\eta^2\widehat\lambda R\,A_-^2/a(\eta)^2$, whose first term is the current clock and whose second is strictly increasing on $(0, \tfrac{1}{2\mu})$ since $\eta$ increases while $a(\eta)$ decreases.
The next-step range $\max\bigl(B_wA_-,\, 2G\eta\sqrt{R}\,A_-/a(\eta)\bigr)$ equals the current range on the held branch and is strictly increasing on the new-increment branch for the same reason.
Both are therefore nondecreasing in $\eta$ and at least their current values, which exceed one by hypothesis, so neither floor in $\mathfrak B_\alpha$ is active and the normalized boundary is $\tfrac{2}{b}\sqrt{S\Gamma} + \tfrac{2}{b}B(\eta)\Gamma$ at every $\eta$, with $B(\eta)$ equal to $aB_w$ on the held branch and $2G\eta\sqrt{R}$ on the new-increment branch.
Both are bounded on $(0, \eta_{\mathrm{cap}}]$ because $a(\eta) \ge a(\eta_{\mathrm{cap}}) > 0$, so together they pass finitely many powers of two, each at a single stepsize.
The clock passes $2^n$ where $\eta/a(\eta) = \bigl((2^n - WA_-^2)/(4b\widehat\lambda R A_-^2)\bigr)^{1/2}$, the range passes $2^m$ on the new-increment branch where $\eta/a(\eta) = 2^m/(2G\sqrt{R}A_-)$, and $\eta/a(\eta) = s$ has the single solution $\eta = s/(1+2\mu s)$.

Above one, $m(\cdot) = \lceil\log_2(\cdot)\rceil$, so the stitching index of the clock stays at $k$ while the clock lies in $(2^{k-1}, 2^k]$, and likewise for the range.
Each stitching interval is therefore open on the left and closed on the right.
At each stitching endpoint, an index increases and $\Gamma$ increases with the index, so $F$ jumps upward there: its value at the endpoint equals its limit from the left and lies strictly below its limit from the right.
Away from the stitching endpoints $F$ is continuous, including at $\eta_{\mathrm{br}}$, where the range maximum switches branches continuously.

On a piece on which the branch and $\Gamma$ are fixed, the predicted envelope is $F(\eta) = a(I_0 + N_g) + \eta^2\widehat{g^2} + \tfrac{2}{b}\sqrt{S\Gamma} + \tfrac{2}{b}B(\eta)\Gamma$ with $a = 1-2\mu\eta$ and $S(\eta) = a^2W + 4b\eta^2\widehat\lambda R$.
Differentiating,
$F'(\eta) = -2\mu(I_0+N_g) + 2\eta\widehat{g^2} + \tfrac{\sqrt\Gamma}{b\sqrt S}\bigl(-4\mu aW + 8b\eta\widehat\lambda R\bigr) + \tfrac{2\Gamma}{b}B'(\eta)$ with $B'(\eta) = -2\mu B_w$ on the held branch and $2G\sqrt R$ on the new-increment branch.
Setting $F'(\eta) = 0$ and collecting the $\eta$ terms on the left gives \eqref{eq:foc}.

The first piece lies on the held branch, and there $F'(\eta) \to -2\mu(I_0+N_g) - 4\mu\sqrt{\Gamma W}/b - 4\mu B_w\Gamma/b < 0$ as $\eta \to 0$, so $F$ decreases on some interval $(0, \delta]$.
On $[\delta, \eta_{\mathrm{cap}}]$, the function $F$ is lower semicontinuous, since its only discontinuities are the upward jumps just described, so it attains its minimum there, and that minimum is its minimum over $(0, \eta_{\mathrm{cap}}]$.
A minimizer $\eta^\ast$ lies in some piece $(\eta_-, \eta_+]$.
If $\eta^\ast < \eta_+$, it is an interior local minimum of a differentiable function, so $F'(\eta^\ast) = 0$ and $\eta^\ast$ satisfies \eqref{eq:foc}.
Otherwise $\eta^\ast = \eta_+$ is the branch point, a stitching endpoint, or the cap.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:radius}]
Terms with $\Lambda_s = 0$ vanish, so every sum runs over $\mathcal I_t$.
Expanding, $\Delta_s(x) = \Delta_s(0) + \ip{g_s - 2\mu x_s}{x} + \mu\norm{x}^2$.
So $\sum_s Y_s(x) = \sum_s\Lambda_s^{-1}\Delta_s(0) + \ip{\sum_s\Lambda_s^{-1}(g_s - 2\mu x_s)}{x} + \mu\Omega_t\norm{x}^2$.
This is an isotropic quadratic with minimizer $x^\circ_t$ and Hessian $2\mu\Omega_t$ times the identity, which gives the identity of the lemma.
For $x = x^\circ_t + v$ with $\norm{v} = r$, expanding gives $\Delta_s(x) = e_s + \mu r^2 + \ip{\chi_s}{v}$, so
\[
\sum_s Y_s(x)^2 = Q^{(0)}_t(r) + 2\Bigl\langle\sum_s\frac{(e_s + \mu r^2)\chi_s}{\Lambda_s^2}, v\Bigr\rangle + v^\top\Bigl(\sum_s\frac{\chi_s\chi_s^\top}{\Lambda_s^2}\Bigr)v
\]
and the Cauchy--Schwarz and Rayleigh bounds give the inequality of the lemma.

For the inclusion, take $x \in \mathcal D_{t-1}$.
Its radius $r = \norm{x - x^\circ_t}$ is at most $r_n$, so it lies in some shell, $r_j \le r \le r_{j+1}$.
The identity gives $\sum_sY_s(x) \ge \mathrm{lo}_j$.
As functions of $r^2$ on $[r_j^2, r_{j+1}^2]$, $Q^{(0)}_t$ is a convex quadratic and $Q^{(1)}_t$ is the norm of an affine map, so each is at most its larger value at the two ends.
With $2r \le 2r_{j+1}$ and $Q^{(2)}_t \ge 0$, the inequality gives $\sum_sY_s(x)^2 \le \mathrm{hi}_j$.
Since $\ell_k \ge 0$ and $\varphi(\ell_k) \ge 0$, every exponent in $K_t(x)$ is at least the matching exponent in $\underline K_j$, so $K_t(x) \ge \underline K_j$.
If $r > r_{J+1}$, the shell can be taken with $j > J$, so $\underline K_j \ge 1/\alpha$ and $x \notin C_t$.
If no $j$ has $\underline K_j < 1/\alpha$, the same argument excludes every $x \in \mathcal D_{t-1}$, and $C_t \subseteq \mathcal D_{t-1}$ is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:momentum}]
In the notation of Appendix~\ref{app:momentum}, $\bar\xi_s = p_s + h_s$ and $e_s = p_s + \omega_sh_s$, so
\begin{equation}\label{eq:momentum-square}
\norm{e_s}^2 = 2\ip{p_s}{\bar\xi_s} - \tfrac12\norm{p_s}^2 + \bigl(\omega_s^2 + 2(1-\omega_s)^2\bigr)\norm{h_s}^2 - \tfrac12\norm{p_s + 2(1-\omega_s)h_s}^2
\end{equation}
since both sides equal $\norm{p_s}^2 + 2\omega_s\ip{p_s}{h_s} + \omega_s^2\norm{h_s}^2$.
From $\nabla f(x_s) - \hat g_s = L\eta_sd_s - e_s$,
\begin{equation}\label{eq:momentum-N}
\sum_{s\le t}\norm{\nabla f(x_s) - \hat g_s}^2 = \sum_{s\le t}\norm{e_s}^2 + \sum_{s\le t}\bigl(2L^2\eta_s^2\norm{d_s}^2 - 2L\eta_s\ip{m_s}{d_s}\bigr) + 2LD_0 - \mathcal S_t
\end{equation}
Summing \eqref{eq:momentum-square} over $s$, inserting it into \eqref{eq:momentum-N} and subtracting the result from \eqref{eq:momentum-certificate} gives \eqref{eq:momentum-ledger}.
No step reads the distribution of $\bar g_s$.

For the signs, an $L$-Lipschitz gradient gives $f(x_{s+1}) \le f(x_s) - \eta_s\ip{\nabla f(x_s)}{d_s} + \tfrac L2\eta_s^2\norm{d_s}^2$ at every step.
Summing over $s \le t$ and using $f(x_1) - f(x_{t+1}) \le D_0$ gives $\mathcal S_t \ge 0$.
The second component is a sum of squares.
For the third, write $\sigma_b^2 = \sigma^2/b$ and suppose $\sigma_b > 0$.
Since $p_s$ is fixed by the past, $\exp\bigl(\tfrac{1}{2\sigma_b^2}\sum_{s\le t}\ip{p_s}{\bar\xi_s} - \tfrac{1}{8\sigma_b^2}\sum_{s\le t}\norm{p_s}^2\bigr)$ is a nonnegative supermartingale that starts at one.
By Ville's inequality \cite{ville1939b}, it stays below $1/\alpha$ at every $t$ with probability at least $1-\alpha$, and then $\mathcal B_t \ge 0$ at every $t$.
If $\sigma_b = 0$, the noise vanishes and $\mathcal B_t \ge 0$ on every run.
\end{proof}

On this event, $Q_t \ge Q^\star_t$, and $Q'_t \ge Q^\star_t$ by Proposition~\ref{prop:momentum-second}, so the triangle and Cauchy--Schwarz inequalities give $\mathcal N_t \le \widehat{\mathcal N}_t$, the guarantee of \cite{aolaritei2026muon}.

\begin{proof}[Proof of Proposition~\ref{prop:momentum-second}]
From $e_s = p_s + \omega_sh_s$ and $\bar\xi_s = p_s + h_s$,
\[
\frac{1}{\omega_s}\norm{e_s}^2 = \Bigl(\frac{1}{\omega_s} - \frac32\Bigr)\norm{p_s}^2 + \bigl(2\ip{p_s}{\bar\xi_s} - \tfrac12\norm{p_s}^2\bigr) + \omega_s\norm{h_s}^2
\]
Since $p_s = e_{s-1} + q_s$, completing the square gives
\[
\Bigl(\frac{1}{\omega_s} - \frac32\Bigr)\norm{p_s}^2 = \Bigl(\frac{1}{\omega_s} - 1\Bigr)\norm{e_{s-1}}^2 + \frac{2}{\omega_s^2}\norm{q_s}^2 - \tfrac12\Bigl\lVert e_{s-1} - \Bigl(\frac{2}{\omega_s} - 3\Bigr)q_s\Bigr\rVert^2 - \Bigl(\frac{5}{\omega_s} - 3\Bigr)\norm{q_s}^2
\]
Summing twice the first display over $s$ and inserting the second leaves $\sum_{s\le t}(k_s + 1)\norm{e_s}^2 - 2(1/\omega_1 - 1)\norm{\nabla f(x_1)}^2$ on the side of the errors.
Inserting the sum into \eqref{eq:momentum-N} and subtracting the result from \eqref{eq:momentum-second} gives \eqref{eq:momentum-second-ledger}.

For the signs, $\norm{\nabla f(x_1)}^2 \le 2L(f(x_1) - \inf f) \le 2LD_0$, the gradient is $L$-Lipschitz, and $10/\omega_s \ge 20$.
The condition on the weights gives $k_s \ge 0$ for $s < t$, and $k_t = 2/\omega_t - 1 \ge 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:momentum-exact}]
Since $\nabla f(x_s) - g^\circ_s = -(p_s + \tfrac23h_s)$ and $\bar\xi_s = p_s + h_s$,
\begin{equation}\label{eq:momentum-ball-identity}
2\ip{p_s}{\bar\xi_s} - \tfrac12\norm{p_s}^2 = \tfrac32\norm{\nabla f(x_s) - g^\circ_s}^2 - \tfrac23\norm{h_s}^2
\end{equation}
So $\mathcal B_n = \tfrac32\bigl(\varrho_n^2 - \sum_{s\le n}\norm{\nabla f(x_s) - g^\circ_s}^2\bigr)$, and \eqref{eq:momentum-ball} holds for every $n$ exactly when $\mathcal B_n \ge 0$ for every $n$.

For (i), the descent bound and the smoothness bounds hold for the true gradients on every run: the first is $\mathcal S_n \ge 0$, and $\norm{\nabla f(x_1)}^2 \le 2LD_0$.
By Theorem~\ref{thm:momentum}, the ball holds for every $n$ with probability at least $1-\alpha$, and then the true sequence lies in $\mathcal G_t$ for every $t$.

For (ii), the two ledgers are identities in the sequence of true gradients with the run held fixed.
Put $u_s$ in place of $\nabla f(x_s)$ for a sequence in $\mathcal G_t$.
The descent bound at $n = t$ is $\mathcal S_t \ge 0$, the ball at $n = t$ is $\mathcal B_t \ge 0$, and the smoothness bounds and the condition on the weights give the signs of the remaining terms of \eqref{eq:momentum-second-ledger}.
So $\sum_{s\le t}\norm{u_s - \hat g_s}^2 \le \min\{Q_t, Q'_t\}$, and the triangle and Cauchy--Schwarz inequalities bound the average norm of $u$ by $\widehat{\mathcal N}_t$.

For (iii), the same two inequalities about the centers $g^\circ_s$ use the ball at $n = t$ alone.
\end{proof}

The ball holds with $m_{s-1}$ replaced by any vector fixed by the past, with $h_s$, $g^\circ_s$ and $\varrho_n$ formed from it, since its proof uses no other property of $m_{s-1}$.
Needing only smoothness and $D_0$, the other three inequalities hold along any sequence of points, with $x_s - x_{s+1}$ in place of $\eta_sd_s$.
So parts (i) and (iii) hold for every method whose points $x_s$ are fixed by the past.

\begin{proof}[Proof of Proposition~\ref{prop:momentum-boundaries}]
Write $\sigma_b^2 = \sigma^2/b$, suppose $\sigma_b > 0$, and let $c = 1 - \tfrac1{2\theta} \in (0,1)$.
Since $\nabla f(x_s) - m_{s-1} - \theta h_s = -(1-\theta)p_s - \theta\bar\xi_s$ and $h_s = \bar\xi_s - p_s$,
\begin{equation}\label{eq:momentum-family-identity}
\norm{\nabla f(x_s) - (m_{s-1} + \theta h_s)}^2 = \theta^2\norm{h_s}^2 + 2\theta\bigl(\ip{p_s}{\bar\xi_s} - c\norm{p_s}^2\bigr)
\end{equation}
The process $\exp\bigl(\tfrac{2c}{\sigma_b^2}\sum_{s\le n}(\ip{p_s}{\bar\xi_s} - c\norm{p_s}^2)\bigr)$ is a nonnegative supermartingale that starts at one.
By Ville's inequality \cite{ville1939b}, with probability at least $1-\alpha$, $\sum_{s\le n}(\ip{p_s}{\bar\xi_s} - c\norm{p_s}^2) \le \tfrac{\sigma_b^2}{2c}\log\tfrac1\alpha$ for every $n$.
Summing \eqref{eq:momentum-family-identity} over $s \le n$ gives \eqref{eq:momentum-family}, since $\theta/c = 2\theta^2/(2\theta-1)$.
If $\sigma_b = 0$, then $\bar\xi_s = 0$ and the claim holds on every run.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:momentum-upper}]
Add $\tfrac32$ times the ball at $n = t$, $\lambda_0$ times the descent bound at $n = t$, $\lambda_1$ times the bound on $\norm{u_1}^2$ and $\lambda_s$ times the square of the smoothness bound at each $s \ge 2$.
With $y_s = u_s - \bar u_s$, completing the square gives $\sum_{s,s'}H_{ss'}\ip{y_s}{y_{s'}} \le \varrho_\lambda^2$.
The matrix $H$ is positive definite, so $\varrho_\lambda^2 \ge 0$, and its off-diagonal entries are nonpositive, so $H^{-1}$ has nonnegative entries.
For unit vectors $z_s$ with $\ip{z_s}{y_s} = \norm{y_s}$, the Cauchy--Schwarz inequality for $H$ gives
\[
\sum_{s\le t}\norm{y_s} = \sum_{s\le t}\ip{z_s}{y_s} \le \varrho_\lambda\Bigl(\sum_{s,s'}(H^{-1})_{ss'}\ip{z_s}{z_{s'}}\Bigr)^{1/2} \le \varrho_\lambda\bigl(\mathbf 1^\top H^{-1}\mathbf 1\bigr)^{1/2}
\]
and the triangle inequality gives the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:momentum-local}]
The identities hold for any vectors, so only the signs of the components need the assumptions.
For $t < \tau$, the points $x_1, \dots, x_{t+1}$ lie in $K$, and so do the segments between consecutive points.
The descent bound uses the gradient on these segments alone, and the bounds on $\norm{\nabla f(x_s) - \nabla f(x_{s-1})}$ use it at the points alone.
The bound $\norm{\nabla f(x_1)}^2 \le 2LD_0$ uses it on the segment from $x_1$ to $x_1 - \nabla f(x_1)/L$, which lies in $K$.
For the noise, $x_s$ is fixed by the past, so the event $\{s \le \tau\}$, on which $x_1, \dots, x_s$ all lie in $K$, is fixed by the past as well.
Each supermartingale of the proofs above therefore remains one when it is stopped at $\tau$.
Ville's inequality for the stopped process then gives its event at every $t \le \tau$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:momentum-bias}]
Write $\sigma_b^2 = \sigma^2/b$ and suppose $\sigma_b > 0$.
The process
\[
\exp\Bigl(\frac{1}{4\sigma_b^2}\sum_{s\le t}\ip{p_s}{\bar g_s - \tilde g_s} - \frac{1}{32\sigma_b^2}\sum_{s\le t}\norm{p_s}^2\Bigr)
\]
is a nonnegative supermartingale that starts at one.
By Ville's inequality \cite{ville1939b}, with probability at least $1-\alpha$, at every $t$,
\[
2\sum_{s\le t}\ip{p_s}{\bar g_s - \tilde g_s} \le \tfrac14\sum_{s\le t}\norm{p_s}^2 + 8\sigma_b^2\log\tfrac1\alpha
\]
If $\sigma_b = 0$, the left side is zero.
Also $2\ip{p_s}{\tilde g_s - \nabla f(x_s)} \le \tfrac14\norm{p_s}^2 + 4\delta_s^2$.
Adding the two gives \eqref{eq:momentum-bias}, which is $\mathcal B_t \ge 0$ with the stated replacement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:evidence}]
We first prove \eqref{eq:evidence}.
Fix the past, write $r = \norm{x_s-x}$, $\mathsf P = \mathsf P_s$, $\mathsf c = \mathsf c_s(x)$ and $\Delta = \Delta_s(x)$, and let $\mathsf Q$ range over the laws on the ball of radius $G$ with $\mathbb E_{\mathsf Q}\Delta \le 0$.
If $r = 0$, then $\Delta = 0$ and $\mathsf Q = \mathsf P$ gives zero.
If $r > 0$, then $\mathsf c = r(G-\mu r) > 0$, because $\mu r \le \mu\,\mathrm{diam}(\mathcal X) < G$, and Cauchy--Schwarz gives $\Delta \ge -\mathsf c$ on the ball, with equality only at $g^\circ = G(x_s-x)/r$.
For $0 \le \ell \le 1/\mathsf c$ and a law $\mathsf Q$ with $\mathrm{KL}(\mathsf P\,\|\,\mathsf Q) < \infty$, Jensen's inequality gives
\[
\mathbb E_{\mathsf P}\log(1+\ell\Delta) - \mathrm{KL}(\mathsf P\,\|\,\mathsf Q)
\;=\; \mathbb E_{\mathsf P}\log\Bigl((1+\ell\Delta)\,\frac{d\mathsf Q}{d\mathsf P}\Bigr)
\;\le\; \log\mathbb E_{\mathsf Q}(1+\ell\Delta) \;\le\; 0
\]
with $d\mathsf Q/d\mathsf P$ the density of the part of $\mathsf Q$ dominated by $\mathsf P$.
So the maximum in \eqref{eq:evidence} is at most the minimum.
The function $\ell \mapsto \mathbb E_{\mathsf P}\log(1+\ell\Delta)$ is concave, upper semicontinuous and zero at $\ell = 0$; let $\ell^\star$ be its smallest maximizer and $e = \mathbb E_{\mathsf P}[\Delta/(1+\ell^\star\Delta)]$.
Its one-sided derivatives at $\ell^\star$ give $e \le 0$ if $\ell^\star = 0$, $e = 0$ if $0 < \ell^\star < 1/\mathsf c$ and $e \ge 0$ if $\ell^\star = 1/\mathsf c$.
In the last case, the maximum is finite, so $\mathsf P$ has no atom at $g^\circ$.
Let $\mathsf Q^\star$ have density $1/(1+\ell^\star\Delta)$ with respect to $\mathsf P$ and the remaining mass $1 - \mathbb E_{\mathsf P}[1/(1+\ell^\star\Delta)] = \ell^\star e \ge 0$ at $g^\circ$.
Then $\mathbb E_{\mathsf Q^\star}\Delta = e - \mathsf c\,\ell^\star e \le 0$ in each case, and $\mathrm{KL}(\mathsf P\,\|\,\mathsf Q^\star) = \mathbb E_{\mathsf P}\log(1+\ell^\star\Delta)$, so the minimum is attained and equals the maximum.

Now let the run draw each gradient from the law $\mathsf Q^\star$ built from $\mathsf P_s$, with the same seed, the same rule for the query points and independent draws within a minibatch.
After earlier minibatches excluded by the run's own law, let it draw the vector $\mu(x_s-x)$, of norm below $G$, at which $\Delta_s(x) = 0$.
Under this comparison law, written $\mathsf Q^x$, Assumption~\ref{ass:query} holds with $x$ in place of $x^\star$, so $\mathsf Q^x(x \notin \mathcal C_t\text{ for some }t) \le \alpha$.
For $n \ge 1$, let $\mathcal E_n = \{\tau \le n,\ x \notin \mathcal C_\tau\}$, an event of the gradients up to $\min\{\tau,n\}$.
By the chain rule, the relative entropy from the law of the run to $\mathsf Q^x$ on these gradients and the seed is $\mathbb E\,\mathsf I_{\min\{\tau,n\}}(x) \le \mathbb E\,\mathsf I_\tau(x)$, and by the data-processing inequality, it is at least $\mathrm{kl}\bigl(\textup{Pr}(\mathcal E_n), \mathsf Q^x(\mathcal E_n)\bigr)$.
If $p = \alpha$, the claim is trivial.
If $p > \alpha$, then $\textup{Pr}(\mathcal E_n) \to p$, since $\tau$ is finite with probability one, so $\textup{Pr}(\mathcal E_n) > \alpha \ge \mathsf Q^x(\mathcal E_n)$ for every large $n$.
There $\mathrm{kl}(p',q)$ decreases in $q < p'$, so $\mathrm{kl}(\textup{Pr}(\mathcal E_n),\alpha) \le \mathbb E\,\mathsf I_\tau(x)$, and $n \to \infty$ gives (i).

For (ii), $x^\star$ is the optimizer under the law of the run, so $x^\star \in \mathcal C_\tau$ with probability at least $1-\alpha$.
On that event, the output point is within $\varepsilon$ of $x^\star$ and so at a distance above $\varepsilon$ from $x$, and therefore $x \notin \mathcal C_\tau$.
Hence $p \ge 1-\alpha \ge \alpha$, and (ii) follows from (i), because $\mathrm{kl}(\cdot,\alpha)$ increases on $[\alpha,1]$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:evidence-time}]
Let $\mathsf Q^{z}$ be the comparison law of the proof of Theorem~\ref{thm:evidence} for the point $z = z_j$.
Each of its conditional laws is, as a measure, at least the one with density $1/(1+\ell_s(z)\Delta_s(z))$ with respect to $\mathsf P_s$, so $\mathbb E[\mathsf L_t(z)\mathbf 1_{\mathcal E}] \le \mathsf Q^z(\mathcal E)$ for every event $\mathcal E \in \mathcal F_t$.
At step $\tau$, every point of $\mathcal C_\tau$ lies within $\varepsilon$ of $\hat x_\tau$, so $\norm{z-\hat x_\tau} > \varepsilon$ implies $z \notin \mathcal C_\tau$.
Summing over the events $\{\tau = t,\ z \notin \mathcal C_t\}$ with $t \le T$ gives
\[
\mathbb E\bigl[\mathsf L_\tau(z)\,\mathbf 1\{\norm{z-\hat x_\tau} > \varepsilon\}\,\mathbf 1\{\tau \le T\}\bigr] \;\le\; \mathsf Q^z(z \notin \mathcal C_t\text{ for some }t) \;\le\; \alpha
\]
Averaged over $j$ with the weights $\mathsf w_j$, this reads $\mathbb E[\mathsf W_\tau\mathbf 1\{\tau \le T\}] \le \alpha$, so by Markov's inequality $\tau \le T$ and $\mathsf W_\tau \ge \mathsf a$ hold together with probability at most $\alpha/\mathsf a$.
If $\tau \le T$ and $\mathsf W_\tau < \mathsf a$, then $\min_{t\le T}\mathsf W_t < \mathsf a$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:evidence-account}]
For every $k$, let $E_k = \ell_k\sum_{s\le t}Y_s - \varphi(\ell_k)\sum_{s\le t}Y_s^2$, so $\hat\pi_k = \pi_ke^{E_k}/K_t(x)$ and $\log K_t(x) + \log(\hat\pi_k/\pi_k) = E_k$.
Averaged with the shares $\hat\pi_k$, which sum to one, this turns the first two terms of \eqref{eq:evidence-account} into $\sum_k\hat\pi_kE_k$.
The closed form raises that sum to $\sum_k\hat\pi_k\sum_{s\le t}\log(1+\ell_kY_s)$, the luck replaces each logarithm by its conditional mean, and the loss from the fixed bets replaces the conditional means by $\mathsf i_s(x)$, whose sum is $\mathsf I_t(x)$.
Every logarithm is finite, since $Y_s \ge -1$ and $\ell_k < 1$.

The code is nonnegative by Jensen's inequality and $\sum_k\pi_k \le 1$, and the closed form by $\exp(\ell y - \varphi(\ell)y^2) \le 1 + \ell y$ for $y \ge -1$ \cite{fan2015exponential}.
Since $x$ lies in the region, $\Lambda_s \ge G\norm{x_s-x} \ge \mathsf c_s(x)$, so $\ell_k/\Lambda_s$ is one of the bets in \eqref{eq:evidence} and $\mathbb E_{\mathsf P_s}\log(1+\ell_kY_s) \le \mathsf i_s(x)$.
At a point fixed in advance, the cap $\Lambda_s$ and the query $x_s$ are fixed before $g_s$ is drawn, so the increments of the luck have conditional mean zero, and they are bounded.
\end{proof}

\section{Constants of the runs and a second preprocessing}\label{app:values}

Both synthetic problems take $\mu = 0.1$, a projection ball of radius $\sqrt{2/\mu}$, $\sigma^2 = G^2$, $R_0 = G^2/\mu^2$ unless stated otherwise, and level $\alpha = 0.01$.
The quadratic has dimension $20$, gradient noise of norm at most $1$ and $G = L(\sqrt{2/\mu} + \norm{x^\star}) + 1$ for its largest curvature $L$.
Its optimizer $x^\star$ is fixed by construction inside the projection ball.
The logistic pool has $2{,}000$ examples in dimension $15$ and $G = \sqrt{2\mu} + M$ for its maximum example norm $M$.
In the runs of both synthetic problems, of the support-vector protocol and of ridge logistic on the forest-cover pool, the stepsize $2/(\mu(t+1))$ is capped at $0.499/\mu$.
The cap binds at the first three steps only.
Each minibatch of the logistic pool, of the support-vector protocol and of ridge logistic on the forest-cover pool draws its examples with replacement.
Each hinge-loss pool's optimizer is computed by a log-barrier Newton method on the dual box problem, whose curvature has rank $d$ and so admits Woodbury inner solves; the certified duality gaps lie between $1.9\times10^{-12}$ and $7.4\times10^{-12}$, placing the error in the computed optimizer orders below every plotted quantity.
The ridge-logistic pools are solved by Newton's method on the primal objective, where the final gradient norm divided by $\mu$ bounds the distance to the optimum; on the forest-cover pool of Section~\ref{sec:terminalmap}, that norm is $1.1\times10^{-15}$.

\paragraph{The preprocessing of forest cover.}
Under the preprocessing of Appendix~\ref{sec:sourcerepro}, the maximum example norm is $M = 13.93$ on the full pool and $M = 10.72$ on the $50{,}000$-example pool of the $b = 1$ run of Figure~\ref{fig:covertype}.

\paragraph{With the binary indicators standardized as well.}
On both pools, the maximum example norm $M$ rises to $440.1$.
The value $440.1$ is set by one indicator feature that is nonzero on three of the $581{,}012$ examples.
The runs of Section~\ref{sec:candidate-measurements} and Appendix~\ref{sec:adaptive-measurements} leave those indicators as they are.
The worst-case bound rises with $M$.
In the configurations of Figure~\ref{fig:covertype}, the distance-side empirical-Bernstein certificate then ends $2.4$, $4.4$, and $5.1$ orders of magnitude below that bound at $b = 1$, $256$, and $1024$.
The envelope substitution then accounts for $95$--$99\%$ of the certificate-to-truth gap.
The directional component then stays below the boundary component in all three configurations.

One run at each of $b = 1$, $32$, and $1024$ then gives log-gap shares of $0.495$, $0.564$, and $0.656$ after $10^{7}$ gradient evaluations, each more than $0.11$ above the source's value.
One run at $b = 256$ then leaves the averaged-side empirical-Bernstein certificate at $5.1\times10^{-3}$ after $6.14\times10^{6}$ gradient evaluations, above the $10^{-3}$ that defines a stopping count.
Its stopping count then lies more than $20\%$ above the source's, outside the margin of $10\%$.
The same run then leaves the averaged-side sub-Gaussian certificate at $41$, against $0.042$ after as many gradient evaluations with the indicators left as they are.
It is too short to give that certificate's stopping count.

On the nine forest-cover runs of Section~\ref{sec:relationrun}, the closure with fitted drift is then ahead on two at the $20\%$ prefix, with median error $0.29$ decades against $0.28$ for persistence.
At the shorter prefixes, it trails persistence as well.
The closure's median error over the $59$ runs at the $10\%$ prefix is then $0.51$ decades, so both failure conditions are met.

On forest cover, the finer evaluation of Section~\ref{sec:greedyevaluation} then ends level with $1/(\mu t)$ in realized error and $4.3\%$ below the grid rule.
Its final certificate is then $8.9\%$ tighter than the grid rule's.
The floor-extended grid's forest-cover certificate then lies below the grid rule's on every seed, by $0.6\%$ in geometric mean.
Every fitted forest-cover exponent then lies between $-1.08$ and $-0.99$.
Sections~\ref{sec:sourcerepro} and~\ref{sec:covtypebench} give the worst-case bound at the source's count and the fresh-seed comparison under the same standardization.

\paragraph{The candidate-indexed certificate and the recipe's envelopes.}
In every run of Sections~\ref{sec:candidate-measurements} and~\ref{sec:adaptive-measurements}, the mixture~\eqref{eq:candidate-set} has the $60$ bets $\ell_k = 0.99\cdot2^{-k/2}$ with weights $\pi_k = 1/((k+1)(k+2))$, for $k = 0, \dots, 59$.
The weights sum to $60/61$.
Each region $\mathcal D_t$ is a ball.
On the ridge problem and on forest cover, $\mathcal D_0$ is the projection ball $\mathcal X$ about the origin, of radius $10$ and $\sqrt{2/\mu}$ respectively.
On TD(0), $\mathcal D_0$ is the ball of radius $\sqrt{11}$ about the origin, which contains $x^\star$ because the $11$ entries of $x^\star$ are state values in $[0,1]$.
The region changes only at checkpoints fixed before the run.
These are $23$ to $35$ steps from $t = 10$ to the horizon, including every step at which a value is reported.
On the three forest-cover runs of Table~\ref{tab:recipe-forest}, they are $32$ steps from $t = 4$ to the horizon.
At a checkpoint $t$ at which $\bar r_t$ is smaller than the radius of $\mathcal D_{t-1}$, the region is replaced by the ball $\{x : \norm{x - x^\circ_t} \le \bar r_t\}$, which contains $C_t$.
Otherwise, and at every step that is not a checkpoint, $\mathcal D_t = \mathcal D_{t-1}$.
The radius $\bar r_t$ is computed by Lemma~\ref{lem:radius} with $n = 4000$ shells and with $r_1, \dots, r_n$ spaced evenly in $\log r$ from $10^{-7}$ to $\sup_{x\in\mathcal D_{t-1}}\norm{x - x^\circ_t} + 10^{-9}$.
On the ridge problem, the Hessian of the objective is $\mu$ times the identity, with $\mu = 1.788$.
There $G_s$ is the constant $G = 118.6$, the bound on $\norm{g_s}$ over $\mathcal X$ under which the envelopes of Section~\ref{sec:recipe-measurements} are computed.
No unprojected step of the ridge runs of Section~\ref{sec:recipe-measurements} leaves $\mathcal X$.
On TD(0), $\mu = 0.003$, the constant in the TD(0) stepsize $\eta_t = 2/(\mu(t+1024))$.
This value lies below $0.003017$, the smallest eigenvalue of the symmetric part of the mean update matrix, and the transitions are drawn independently from the stationary distribution, so case~(d) of Corollary~\ref{cor:reach} applies.
On TD(0), the predictable bound is $G_s = (1 + 0.9)\norm{x_s}_\infty + 1$, from the discount factor $0.9$.
It bounds $\norm{g_s}$ because each update direction has at most one nonzero entry, equal up to sign to the temporal-difference error of one transition with reward in $\{0, 1\}$.
The recipe's mixture constant is $21.9 = (1 + 0.9)\cdot 11 + 1$, from the discount factor $0.9$ and the $11$ nonterminal states.
Every TD(0) update direction has norm at most $1$.
It moves at most one state value toward the reward plus $0.9$ times the next state's value, with a stepsize below $1$.
The reward is $1$ on entering the goal, a terminal state, and $0$ otherwise.
A terminal state's value is $0$.
Starting from $0$, every value therefore stays in $[0, 1]$, and so does the size of every update direction.
The first entry into the goal attains the bound.
Every $Z_s$ is at most $11$, since the entries of $x_s$ and of $x^\star$ lie in $[0, 1]$.
The TD(0) envelopes start from the recipe's $R_0 = 11$.
Their boundaries read $\min\{\widetilde R_s, 11\}$ in place of each past value $\widetilde R_s$.
On the coverage event, this value still bounds $Z_s$, so the recipe's coverage argument goes through.
With this cap, the envelopes are still recursive envelopes with $\mathcal T_t$ nondecreasing in each argument.
The cap can only lower them.
They are not confined at $11$ (Table~\ref{tab:recipe-td}).
On forest cover, $\mu$ and $G_s = G$ are those of the protocol of Section~\ref{sec:substrates}, under both indexings.
At a checkpoint $t$, the certified point is the last iterate $\hat x_t = x_{t+1}$, reached after $t$ steps.
Its reported certificate is the smaller of the shell bound $(\norm{\hat x_t - x^\circ_t} + \bar r_t)^2$ of Section~\ref{sec:candidate} and $\sup_{x\in\mathcal D_{t-1}}\norm{\hat x_t - x}^2$, a bound as well because $C_t \subseteq \mathcal D_{t-1}$.
Every run on the ridge problem and on TD(0) has level $\alpha = 0.05$.
Every forest-cover run has level $\alpha = 0.01$.
Every run of Sections~\ref{sec:recipe-measurements}, \ref{sec:candidate-measurements} and~\ref{sec:adaptive-measurements} starts from $x_1 = 0$.
The five methods of Section~\ref{sec:adaptive-measurements} project each update onto $\mathcal X$.
Write $g_t$ for the stochastic gradient drawn at step $t$, which on forest cover is the minibatch mean $\bar g_t$.
The SGD step is $x_{t+1} = \proj_{\mathcal X}(x_t - \eta_tg_t)$, with $\eta_t = 2.2/(\mu(t+32))$ on the ridge problem, as in Section~\ref{sec:recipe-measurements}.
On forest cover $\eta_t = \min\{0.499/\mu,\, 2/(\mu(t+1))\}$, the stepsize of the protocol of Section~\ref{sec:substrates} with the cap stated at the head of this appendix.
On the ridge problem, the AdaGrad-norm step is $x_{t+1} = \proj_{\mathcal X}\bigl(x_t - 2\,g_t\big/\bigl(\sum_{s=1}^t\norm{g_s}^2\bigr)^{1/2}\bigr)$.
On forest cover, the factor $2$ is replaced by $\sqrt{2/\mu}$, the radius of $\mathcal X$.
Unlike the square-root stepsize of Section~\ref{sec:schedulebench}, the sum includes the current gradient, so the stepsize reads $g_t$.
In Adam, the first and second moment estimates are exponential averages with decay rates $0.9$ and $0.999$, corrected for bias.
The Adam step divides each coordinate of the first estimate by $10^{-8}$ plus the square root of the second.
The base stepsize of Adam is $0.5/\sqrt t$ on the ridge problem and $0.05\sqrt{2/\mu}/\sqrt t$ on forest cover.
The heavy-ball step is $v_{t+1} = 0.9\,v_t - (\eta_t/10)\,g_t$ and $x_{t+1} = \proj_{\mathcal X}(x_t + v_{t+1})$, from $v_1 = 0$ and with $\eta_t$ the SGD stepsize.
Nesterov momentum runs the same recursion with $g_t$ drawn at the look-ahead point $\proj_{\mathcal X}(x_t + 0.9\,v_t)$.

\section{Related work}\label{app:related}

A run of stochastic gradient descent (SGD) is usually analyzed before it happens: with a stepsize schedule and a horizon fixed, a worst-case guarantee is attached to the horizon.
A worst-case bound can also hold simultaneously over all iterations, in which case it remains valid at data-dependent stopping times.
For the last iterate of unconstrained SGD on smooth convex objectives with sub-Gaussian gradient noise and a deterministic stepsize schedule fixed before the run, the rates such bounds can attain approach order $\sqrt{\log t/t}$ arbitrarily closely but never reach that order \cite{li2026exact}.
Anytime-valid confidence sequences replace worst-case bounds with certificates evaluated along the realized run \cite{aolaritei2025stopping,aolaritei2026trajectory}.

Four papers build such certificates for gradient methods.
Stopping rules for projected SGD are built from anytime-valid bounds, on a weighted average suboptimality for convex objectives over a compact set and on a weighted average squared gradient norm for smooth nonconvex ones \cite{aolaritei2025stopping}.
For strongly convex objectives, the source \cite{aolaritei2026trajectory} bounds the last iterate's squared distance to the optimizer and the suboptimality of a weighted average, at the $1/t$ rate, optimal in the worst case, up to iterated-logarithmic factors.
Its recursive use of the certificate's own past values gives that rate, since a shrinking certified envelope shrinks the variance scale of later deviations.
Envelopes for SGD, momentum, TD(0), Oja's algorithm and other methods are derived from one recursion, with boundaries obtained by mixing, stitching and betting \cite{bonnerjee2026general}.
The average gradient norm on smooth nonconvex objectives is bounded for methods whose update is a fixed map of the momentum, SGD with momentum and Muon among them \cite{aolaritei2026muon}.
The same work also treats noise that has only a bounded conditional variance, the average nuclear norm of the gradient, and a lower confidence bound.
Each paper proves that its certificates hold.
None of them splits the distance from a certificate to the truth.

We take the strongly convex certificates, the recipe's restricted-secant and TD(0) envelopes and the momentum certificate as given.
Along a run whose optimizer and true gradients are known, we write each one minus the realized error as a sum of named components with no remainder.
We also compute the smallest certificate allowed by the inequalities behind a published certificate, for the two boundaries of the strongly convex construction and for the momentum certificate for sub-Gaussian noise.
It is the largest error that the run and these inequalities leave possible, as the local worst-case error of optimal recovery is the largest error over the problems that agree with the data \cite{foucart2022learning}.
Performance estimation finds a method's worst-case error before any run, by maximizing the error over the quantities that satisfy chosen inequalities \cite{drori2014performance,taylor2017smooth}.
For smooth convex functions and exact gradients, a method can also be made optimal over all such functions that agree with the values and gradients observed so far \cite{grimmer2024beyond}.
The certificates that test every candidate optimum with bounded tests are new.
The ball for momentum methods is an instance of a known confidence set, the tempered likelihood ratio \cite{kirschner2025mixing}; its use on the true gradients of a run and the certificate of the average gradient norm that follows from it are new.

On strongly convex objectives with bounded, unbiased gradients, the candidate-indexed certificate holds for every method whose query points are feasible and fixed before each draw.
The distance certificates of \cite{aolaritei2026trajectory} already allow predictable data-adaptive stepsizes below $1/(2\mu)$ from step $t_0$ on, AdaGrad-type stepsizes formed from past gradients among them.
The recipe covers one momentum scheme through its own recursion \cite{bonnerjee2026general}.
It names stepsizes that read the current gradient, as in AdaGrad \cite{DuchiHazanSinger2011} and Adam \cite{diederik2014adam}, as an open direction \cite{bonnerjee2026general}.

Candidate-indexed tests for elicitable functionals \cite{casgrain2024sequential} and for risk minimizers \cite{dey2025generalized} read a score, an identification function or a loss at each candidate on the observed data.
Concurrent work on Riemannian SGD, for noise with a known sub-Gaussian variance proxy, chooses the slopes of its test so that the unknown distances cancel, and it also tests candidate minimizers on the run's own gradients \cite{chang2026sequential}.
For gradients known only to be bounded by $G$, that proxy is $G^2$, and its certificate still incurs the factor $G^2/v$ of Appendix~\ref{app:evidence-published}.
Certificates of the optimal value computed from an oracle's answers at the search points of an arbitrary algorithm are classical for exact oracles \cite{nemirovski2010accuracy}.
For mirror-descent stochastic approximation, online bounds on the optimal value at a fixed horizon are computed in the same way \cite{lan2012validation}.
The realized regret of an online algorithm, with a deviation term, also bounds the suboptimality of its average, with high probability after a number of steps fixed in advance \cite{kakade2008}.

Theorem~\ref{thm:evidence} bounds from below the average evidence held by a run when stopped by a rule.
Its argument, a change of measure and the relative entropy of one event, also gives the bounds on the samples taken by best-arm identification \cite{kaufmann2016journal,garivier2016optimal} and on the logged episodes taken by a certificate of a policy's improvement \cite{wang2026certification}.
For two simple hypotheses, the same inequality is Wald's bound on the expected length of a sequential test \cite{wald1945sequential}.
With one fixed query point and independent draws, part (i) at $p = 1$ is the known lower bound on the expected sample size of a test of power one against a composite null of bounded observations with one constraint on their mean \cite{agrawal2025stopping}.
For independent draws from one law, the expected time at which a confidence sequence for the mean reaches a given width is bounded from below through the entropy that \eqref{eq:evidence} takes at one query \cite{shekhar2024nearoptimality}.
For laws supported strictly inside the unit interval, a betting confidence sequence was shown to attain this bound up to a constant factor and logarithmic terms \cite{shekhar2024nearoptimality}.
With bets mixed under a suitable prior, an iterated logarithm has since taken the place of those terms, as $\alpha \to 0$ at small widths and for any law on $[0,1]$ of positive variance \cite{orabona2026optimal}.
For such bets and independent draws of a bounded payoff from one law, the expected time to rejection is known to leading order as $\alpha \to 0$, uniformly over the alternatives: $\log(1/\alpha)$ plus a cost of the prior, divided by the growth rate of the best bet \cite{orabona2026optimal}.
Proposition~\ref{prop:evidence-account} gives the costs of a mixture exactly, on each path and for laws that change from query to query.
Its first two terms come from the exact split of a mixture's logarithm \cite{balsubramani2026multiply}.
Lower bounds on oracle complexity concern the method itself: they count the queries that every method needs to minimize all functions of a class \cite{agarwal2012information}, or the information about the objective that has to be gathered first \cite{raginsky2011information}.
For exact values of a Lipschitz function, the number of evaluations that it takes to find and certify a near maximizer is characterized function by function \cite{bachoc2021instance}.
Here the method and its run are given, so the count is of the evidence that the run must hold before a rule may stop the run.

Boundaries that read only observable processes exist for observed increments.
Asymptotic confidence sequences run on such a boundary: their width is set by the realized variance of the observed increments \cite{waudby2024timeasympCLTcausal}, with validity holding in the large-sample limit.
A boundary of this kind that is valid at every sample size exists for the mean of conditionally sub-Gaussian observations with a known proxy~\cite{ramdas2026variance}.
The increments of the noise sum $\bar X_t$ contain the optimizer and the true gradient, so they are not observed.
The increment \eqref{eq:candidate-increment} at a given candidate is observed, and the candidate-indexed certificate tests every candidate through its increment.

Unlike early stopping by a fixed-time test, certificate-based stopping keeps its guarantee at every step of the training run.
A fixed-time score test, for example, repeated at every boosting iteration on validation data, stops gradient boosting once it no longer rejects that the current predictor minimizes the risk.
Its threshold is calibrated by an asymptotic null distribution but chosen as a regularization parameter, with no error control claimed across iterations \cite{hines2026scorestop}.
For a recursive envelope, the ledger's substitution, directional and boundary components sum to $(\mathfrak U_t - \bar X_t)/A_t$: the concentration boundary behind the guarantee of certificate-based stopping, net of the realized noise.

The ledger extends an exact information accounting of unprojected SGD \cite{balsubramani2026accounting}, which names part of the slack retained by the source's certificates.
That accounting also keeps the predictable bias of an averaged gradient as a term of its own.
Here the same bias enters a certificate.
One component of the gap arises because the certificate does not know the bias (Theorem~\ref{thm:momentum}).
The present paper develops the ledger for projected SGD on strongly convex objectives and for momentum methods on smooth ones.
Its measured objects are published certificates.
An accounting of the same restore-every-relaxed-term kind exists for the regret of exponential weights under any predictable learning-rate schedule \cite{balsubramani2026adaptive}; at a fixed rate, it names the slack of the classical regret bound.
The accounted object there is a regret, here an anytime coverage certificate.

\end{document}